\documentclass[11pt]{amsart}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={},pdfcreator={},pdfproducer={},
  pdftitle={Generic Morse property of Bloch bands and simple nondegenerate spectral edges for periodic elliptic operators with bounded measurable coefficients},
  pdfsubject={},pdfkeywords={}]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{maintheorem}{Theorem A}
\newtheorem*{maintheoremB}{Theorem B}
\newtheorem*{maintheoremC}{Theorem C}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{maintheorem}{Theorem A}{Theorem A}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\T}{\mathbb{T}^d}

\newcommand{\TTR}{\mathcal{T}_{\mathrm{TR}}}
\newcommand{\SymR}{\mathrm{Sym}_d(\R)}
\newcommand{\SymC}{\mathrm{Sym}_d(\C)}
\newcommand{\X}{\mathcal{X}}
\newcommand{\XC}{\mathcal{X}_{\C}}
\newcommand{\E}{\mathcal{E}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\bip}[2]{(#1,#2)}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\Ran}{Ran}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\diag}{diag}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\fint}{\mathop{\mathchoice{\rlap{\kern0.1em$\displaystyle-$}\int}{\rlap{\kern0.05em$\textstyle-$}\int}{\rlap{$\scriptstyle-$}\int}{\rlap{$\scriptscriptstyle-$}\int}}\nolimits}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\begin{document}

\title[Generic spectral edges for bounded measurable coefficients]{Generic Morse property of Bloch bands and simple nondegenerate spectral edges for periodic elliptic operators with bounded measurable coefficients}

\begin{abstract}
Let $L_A=-\operatorname{div}(A\nabla)$ act in $L^2(\R^d)$, $d\ge2$, where $A$ is periodic, real symmetric, uniformly positive definite and merely bounded measurable. We prove that for $A$ in a dense $G_\delta$ subset of this coefficient space, in the $L^\infty$ topology, every critical point of a band at which the eigenvalue is simple is nondegenerate. Moreover, every edge of every bounded spectral gap is attained by a single band on a single orbit $\{k_0,-k_0\}$, with a simple fiber eigenvalue and a definite Hessian. For the same generic coefficients and every complex quasimomentum, a finite linear combination of generalized eigenfunctions of the fiber operator that vanishes on a nonempty open set vanishes identically. We deduce spectral inequalities for functions and their gradients on periodic observation sets; in dimension two these inequalities hold for every coefficient. The proof addresses the failure of unique continuation for rough coefficients by modifying the coefficient on a connected dense open set of arbitrarily small measure. A transfer principle combining Baire category, spectral stability and Remmert's proper mapping theorem reduces genericity questions to properties of the modified coefficients.
\end{abstract}

\subjclass[2020]{Primary 35P05; Secondary 35J15, 35B10, 47A55, 32B15}
\keywords{Periodic elliptic operators, Bloch bands, spectral gap edges, generic properties, nondegenerate extrema, rough coefficients}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Background}

A self-adjoint elliptic operator with periodic coefficients is unitarily equivalent, through the Floquet--Bloch transform, to a direct integral over the Brillouin torus of operators with compact resolvent. Its spectrum is therefore the union of the ranges of the \emph{band functions}, the ordered eigenvalues of these fiber operators \cite[\S XIII.16]{RS78}, \cite{Kuc16}. The bounded components of the complement of the spectrum are the \emph{spectral gaps}, and their endpoints are the \emph{spectral edges}. The behaviour of the band functions near the edges governs effective masses, the asymptotics of Green's functions near the edges \cite{KR12}, and homogenization at internal edges \cite{Bir04,SGT20}. Many of these results assume that each edge is attained by a single band, at isolated quasimomenta, and that the band function has a nondegenerate Hessian there. That this holds for generic periodic operators is a well-known conjecture \cite{Kuc16}, \cite[Conjecture~8.5]{Kuc23}; see also \cite{DKS20}.

In dimension one the conjecture holds for every operator \cite{Eas73,BES13}. For divergence-form operators the Hessian of the first band at the origin is twice the homogenized matrix and is therefore always definite \cite{CV97,BS04}. For internal edges, Klopp and Ralston proved that edges of periodic Schr\"odinger operators are generically attained by a single band \cite{KR00}, and Sivaji Ganesh and Tewary adapted their method to divergence-form operators: they showed that a multiple edge can be made simple by a small perturbation for coefficients in $W^{1,\infty}$, and, for bounded measurable coefficients, under the additional assumption that the edge is attained at finitely many quasimomenta \cite{SGT20}. In dimension two Filonov and Kachkovskiy proved that the extrema of a band function are attained at finitely many quasimomenta for a wide class of operators \cite{FK18}; nondegeneracy has been studied perturbatively \cite{PS17}, and Colin de Verdi\`ere proved in dimension two that, for each $N$, the first $N$ bands are Morse functions for generic potentials in a sufficiently small neighbourhood of zero depending on $N$ \cite{CdV91}. Tao and Yang proved the full conjecture for periodic Schr\"odinger operators $-\Delta+V$ under perturbations of a bounded potential \cite{TY26}: generically, each edge is attained by a single band at finitely many quasimomenta, with a nondegenerate Hessian. For discrete periodic operators, whose dispersion relations are algebraic, Do, Kuchment and Sottile proved that either all parameters outside a proper algebraic set give nondegenerate critical points or degenerate critical points occur generically \cite{DKS20}. Faust and Sottile bounded the number of complex critical points of discrete periodic operators and established the conjecture for some periodic graphs \cite{FS24} (see also \cite{FS25e}), and they found two infinite families of periodic graphs for which it holds \cite{FS25}. For divergence-form operators with bounded measurable coefficients, Fu and Huang proved that flat bands are generically absent \cite{FH26}. The research notes \cite[Class~185]{NFB26} also consider simplicity and separation of spectra at prescribed real quasimomenta under smooth scalar changes of a smooth tensor; the quasimomenta attaining a gap edge in our problem are not prescribed in advance. At low energies, absence of eigenvalues holds for every such coefficient: Armstrong, Kuusi and Smart derived it from large-scale analyticity \cite{AKS23}, and Duerinckx and Gloria gave a short proof that the lower spectrum is purely absolutely continuous \cite{DG25}. For coefficients with Lipschitz entries, where unique continuation is available, the conclusions of Theorem~A below, with genericity under small smooth perturbations, are the subject of the preprint \cite{Tew26}.

This paper concerns divergence-form operators
\begin{equation}\label{eq:LA}
L_A=-\operatorname{div}(A(x)\nabla)\quad\text{in }L^2(\R^d),
\end{equation}
with a periodic, real symmetric, uniformly positive definite coefficient $A$ whose entries are merely bounded and measurable, under perturbations of $A$ in the $L^\infty$ topology. This regularity class is natural for divergence-form equations, and it contains the piecewise constant coefficients of composite materials. It also removes the tool on which arguments for regular coefficients rely: unique continuation. For Lipschitz coefficients a solution that vanishes on an open set vanishes identically, and this is used to pass from local rigidity statements about Bloch functions to global ones. For H\"older continuous coefficients unique continuation fails when $d\ge3$ \cite{Pli63,Mil74}, even in divergence form \cite{Fil01}; for bounded measurable coefficients no such tool is available in any dimension $d\ge3$. In dimension two, solutions of a single equation with bounded measurable coefficients do enjoy unique continuation \cite{Ale12}; there the obstacle is rather the lack of pointwise regularity of gradients, on which the rigidity arguments for regular coefficients also rely.

\subsection{Main result}

We work with the lattice $\Z^d$; general lattices are reduced to this case by a linear change of variables (\cref{rem:lattice}). Let $\T=\R^d/\Z^d$, and let $\E$ be the set of real symmetric matrix fields $A\in L^\infty(\T;\SymR)$ for which there is $\alpha>0$ with $A(x)\ge\alpha I$ for almost every $x$. With the $L^\infty$ norm, $\E$ is an open subset of a Banach space, hence a Baire space. For $k\in\R^d$ the fiber operator
\[
L_A(k)=-(\nabla+ik)\cdot A(\nabla+ik)
\]
acts in $L^2(\T)$ and has compact resolvent; its eigenvalues, counted with multiplicity, are $0\le\lambda_1(A,k)\le\lambda_2(A,k)\le\cdots$. The band functions $\lambda_n(A,\cdot)$ are continuous and periodic with respect to the dual lattice $2\pi\Z^d$, and, because $A$ is real, they are even: $\lambda_n(A,-k)=\lambda_n(A,k)$. The quasimomenta fixed by $k\mapsto-k$ modulo $2\pi\Z^d$ form the set $\TTR$ of $2^d$ \emph{time-reversal-invariant} points. A \emph{bounded spectral gap} is an interval $(a,b)$ with $a=\max_k\lambda_m(A,k)<b=\min_k\lambda_{m+1}(A,k)$ for some $m$; its edges are $a$ and $b$. The upper edge $b$ is \emph{simple} if no band other than $\lambda_{m+1}$ attains the value $b$, and the lower edge is simple in the analogous sense.

\begin{maintheorem}
Let $d\ge2$. There is a dense $G_\delta$ subset $\cG$ of $\E$ such that every $A\in\cG$ has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:A-morse} \emph{Morse property.} If $\lambda_n(A,k_0)$ is a simple eigenvalue of $L_A(k_0)$ and $\nabla_k\lambda_n(A,k_0)=0$, then the Hessian $D_k^2\lambda_n(A,k_0)$ is invertible.
\item\label{it:A-simple} \emph{Simple edges.} Every edge of every bounded spectral gap of $L_A$ is simple; in particular the fiber eigenvalue is simple at every quasimomentum where the edge is attained.
\item\label{it:A-definite} \emph{Definite Hessians.} At every quasimomentum where an upper edge is attained, the Hessian of the attaining band is positive definite; at lower edges it is negative definite.
\item\label{it:A-orbit} \emph{Single orbit.} Every edge of every bounded spectral gap is attained on exactly one orbit $\{k_0,-k_0\}$ modulo $2\pi\Z^d$; this orbit consists of one point if $k_0\in\TTR$ and of two points otherwise.
\item\label{it:A-TR} \emph{Time-reversal-invariant points.} For every $k_*\in\TTR$, all eigenvalues of $L_A(k_*)$ are simple.
\end{enumerate}
\end{maintheorem}

Since band functions are even, attainment on a single orbit is the strongest possible form of uniqueness. By the Floquet--Bloch theory \cite[\S XIII.16]{RS78}, the bounded spectral gaps defined above are exactly the bounded components of $\R\setminus\spec L_A$, so conclusions \ref{it:A-simple}--\ref{it:A-orbit} describe the edges of the spectrum of the operator \eqref{eq:LA} in $L^2(\R^d)$. Compared with the result of Tao and Yang for Schr\"odinger operators \cite{TY26}, Theorem~A concerns divergence-form operators, for which unique continuation fails, and it adds the Morse property at every critical point where the band is simple and attainment of each edge on a single orbit. Compared with the Lipschitz case \cite{Tew26}, the new point is the removal of all regularity: the coefficient is only bounded and measurable, and genericity holds in the $L^\infty$ topology.

\begin{remark}\label{rem:scope}
Three features of the statement deserve comment. First, the topology is that of $L^\infty$, and the perturbations constructed in the proof are in general not smooth; the theorem does not assert density under smooth perturbations. Second, the assumption $d\ge2$ is used only in \cref{sec:smoothing}, to construct connected dense open sets of small measure; in dimension one the conclusions are classical. Third, the theorem is a statement about generic coefficients. Individual coefficients may violate every conclusion, and for nonsmooth coefficients they may even have flat bands \cite{Fil01,FH26}.
\end{remark}

\subsection{The obstacle and the strategy}

Genericity statements of this kind are proved by a perturbation argument, in the spirit of Uhlenbeck's work on generic properties of eigenfunctions \cite{Uhl76}: one shows that the set of good coefficients is open and dense. Openness is a continuity statement and causes no difficulty in the $L^\infty$ topology. Density requires, for each bad coefficient, a small perturbation that removes the defect. The effect of a perturbation $B$ on a simple eigenvalue is given by the Hellmann--Feynman formula $\int B:\operatorname{Re}(\nabla\psi\otimes\overline{\nabla\psi})$, where $\psi$ is the Bloch wave. A defect can be removed when such integrals, or their derivatives in the quasimomentum, are sufficiently independent as $B$ varies. Proving this independence leads to pointwise identities between gradients of Bloch waves, and turning these identities into a contradiction requires two analytic facts: regularity of the gradients at some point, and unique continuation to propagate local conclusions to the whole space. For bounded measurable coefficients neither fact is available. We overcome this in three ways, one for each group of conclusions.

\emph{Simple edges: Lebesgue points that are uniform in the quasimomentum.} Klopp and Ralston \cite{KR00} established generic simplicity of spectral edges for periodic Schr\"odinger operators by means of localized perturbations of the potential. Sivaji Ganesh and Tewary \cite[\S4]{SGT20} adapted this argument to periodic divergence-form operators by perturbing the principal coefficient near a single point $x_0$. The compression of this perturbation to the spectral subspace of the bands near the edge is uniformly approximated by a positive semidefinite matrix of rank at most one, and at a suitably chosen attaining quasimomentum the limiting matrix is nonzero. This allows one eigenvalue to move at a definite rate while controlling the displacement of the neighbouring bands, which separates the attaining band from its neighbours. The approximation requires the gradients of the relevant Bloch functions to be nearly constant near $x_0$, uniformly in the quasimomentum. For regular coefficients this follows from continuity of the gradients. Here we exploit the fact that the spectral subspace associated with an isolated cluster of eigenvalues admits a local real-analytic orthonormal frame depending on the quasimomentum (\cref{lem:cluster}). Viewed as functions of $x$ with values in a Sobolev space of functions of $k$, the gradients of the elements of this frame have Lebesgue points, and Sobolev embedding in $k$ makes the resulting approximation uniform in the quasimomentum (\cref{sec:simplicity}). The uniformity in the quasimomentum removes the finite-attainment hypothesis of the bounded measurable case in \cite[Theorem~1.5]{SGT20}.

\emph{Time-reversal-invariant points: meromorphic continuation of the Hessian.} At a point $k_*\in\TTR$ the gradient of every band that is simple there vanishes, for every coefficient, by time-reversal symmetry, so the location of the critical point never moves. We join the given coefficient $A_0$ to a separable reference coefficient $A_*=\diag(c_1a(x_1),\dots,c_da(x_d))$ by the segment $A_t=(1-t)A_0+tA_*$. The eigenvalues of $L_{A_t}(k_*)$ admit a real-analytic labelling in $t$, and we show that the band Hessian, a priori defined only where the eigenvalue is simple, continues meromorphically through eigenvalue crossings. Given a sufficiently large finite energy cutoff, we construct the reference coefficient so that, at every time-reversal-invariant quasimomentum, all eigenvalues below the cutoff are simple and the corresponding Hessians are invertible. The construction uses separation of variables and a one-dimensional computation. A meromorphic function that does not vanish at $t=1$ vanishes only at isolated points, so the Hessian is invertible for arbitrarily small $t>0$ (\cref{sec:TR}).

\emph{Moving critical points and distinct orbits: smoothing on a set of small measure.} Away from $\TTR$ critical points move with the coefficient, may be degenerate along whole manifolds, and may appear or disappear; the reduction to a single orbit requires separating critical values on different orbits. For these properties we introduce a second coefficient. Given $A_0$ and $\eps>0$, let $U_\eps$ be a periodic open set that is connected and dense in $\R^d$ and whose intersection with a period cell has measure less than $\eps$; such sets exist when $d\ge2$. Put $A_\eps=I$ on $U_\eps$ and $A_\eps=A_0$ elsewhere. Every solution of $-\operatorname{div}(A_\eps\nabla f)=\lambda f$ is continuous, by the De Giorgi--Nash theorem, and real-analytic on $U_\eps$. A solution vanishing on an open set therefore vanishes on the connected set $U_\eps$, hence on its closure, which is all of $\R^d$. Thus $A_\eps$ has unique continuation, and the rigidity arguments can be carried out on balls inside $U_\eps$ (\cref{sec:rigidity}). The coefficient $A_\eps$ is not close to $A_0$ in $L^\infty$. It is, however, close in a spectral sense: because the difference is supported on a set of small measure, the resolvents of the two fiber operators are close in norm, uniformly along the whole segment from $A_0$ to $A_\eps$ (\cref{sec:smoothing}). Along this segment simple eigenvalues and nondegenerate critical points persist and depend analytically on the parameter. An identity between critical values that held on an open set of coefficients near $A_0$ would therefore persist up to $A_\eps$, where the rigidity results refute it; this proves the single-orbit property (\cref{sec:extremal}).

For the Morse property a further difficulty arises. A degenerate critical point near $A_0$ need not persist along the segment joining $A_0$ to $A_\eps$, so the implicit function theorem used for the single-orbit property is unavailable. To overcome this difficulty we pass to complex quasimomenta and establish a transfer principle for analytic defects, which we describe in the next subsection.

\subsection{The transfer principle and its antecedents}\label{sec:transfer-motivation}

The argument just outlined has two antecedents. The first is the use of analytic deformations in generic spectral problems. Hillairet and Judge \cite{HJ07,HJ11,HJ24} use analytic families of operators to study generic spectral simplicity, and, more recently, Fu and Huang \cite{FH26} use analytic perturbations of bounded periodic tensors to establish the generic absence of flat bands. A common feature of these arguments is that a spectral coincidence which persists under perturbation can be followed analytically to a parameter at which it can be excluded.

In the present problem an additional difficulty arises: the quasimomentum at which the defect occurs is itself unknown and may vary with the coefficient. Even when every coefficient in an open set has a degenerate critical point, there need not be an analytic choice of such a point along a prescribed deformation. What we continue analytically is therefore not a defect point but the existence of one.

The second antecedent addresses exactly this kind of existence statement. Do, Kuchment and Sottile \cite[Theorem~12]{DKS20} study generic nondegeneracy for discrete periodic operators by projecting onto parameter space the algebraic set that describes degenerate critical points; the algebraic structure of the dispersion relation then leads to a dichotomy for the genericity of such points. For continuum periodic operators, by contrast, dispersion relations are only locally analytic, and the projection of a complex analytic set need not be analytic. Remmert's proper mapping theorem \cite{Rem56,GR84} provides a substitute when the projection is proper, so the difficulty becomes to obtain properness uniformly along the deformation of the coefficient.

We obtain it by combining a Baire category argument with the choice of a transverse complex slice in quasimomentum space. On this slice the defect set is separated from the boundary of a fixed polydisk. Stability under modifications of the coefficient on sets of small measure preserves this separation throughout a complex neighbourhood of the deformation. The resulting projection is therefore proper, and its image is analytic. Since the image contains a real open set of parameters, it coincides with the entire connected parameter domain.

We formulate this argument abstractly in \cref{sec:transfer}. An \emph{analytic defect} is a property of pairs $(A,k)$, a complex coefficient and a complex quasimomentum, which is described by holomorphic equations along holomorphic families and admits a continuous nonnegative function measuring it, whose zero set is the defect. It is this function, not the defect itself, that is required to satisfy a uniform stability condition under modifications of the coefficient on sets of small measure (\cref{def:defect}). The transfer principle (\cref{prop:transfer}) asserts that if such a defect occurs for every coefficient in a nonempty open set, then there exist a coefficient $A_0$, a fixed complex slice and a polydisk $D$ in that slice such that every coefficient of the form
\[
A_0+t(A_0^U-A_0)+\sum_{j=1}^ms_jB_j
\]
has a defect point in $D$, for complex $t$ in a neighbourhood of $[0,1]$ and sufficiently small complex $s$. Here $U$ may be any periodic measurable set of sufficiently small measure, and the perturbation directions $B_j$ may be chosen after $U$.

This last freedom is important. It allows us first to construct a coefficient possessing unique continuation and local analyticity, and only then to choose perturbations adapted to its eigenfunctions. The principle has two applications in this paper. For the Morse property we combine it with a transversality argument and Sard's theorem (\cref{sec:morse}); for spectral unique continuation the defect is excluded directly at the modified coefficient (\cref{sec:ucp}). The single-orbit property uses a simpler continuation argument, involving the equality of two critical values (\cref{sec:extremal}). We expect the principle to apply to other generic properties of rough elliptic operators for which unique continuation fails at individual coefficients.

\subsection{Unique continuation recovered generically}

The smoothing device does more than circumvent the failure of unique continuation: it recovers unique continuation itself, generically. In \cref{sec:ucp} we prove Theorem~B: for $A$ in a dense $G_\delta$ subset of $\E$ and every $k\in\C^d$, a finite linear combination of generalized eigenfunctions of $L_A(k)$ that vanishes on a nonempty open set vanishes identically, and so does one whose twisted gradient $(\nabla+ik)u$ vanishes on a nonempty open set, provided the eigenvalue $0$ does not occur. By compactness in the quasimomentum and the Floquet--Bloch transform this yields Theorem~C, a pair of spectral inequalities for the operator \eqref{eq:LA} on $\R^d$: for every nonempty $\Z^d$-periodic open observation set $\mathcal O$ and every bounded energy window, $\norm f_{L^2(\mathcal O)}\ge c\norm f_{L^2(\R^d)}$ on the spectral subspace of $[0,E]$, and $\norm{\nabla f}_{L^2(\mathcal O)}\ge c\norm f_{L^2(\R^d)}$ on that of $[E_-,E_+]$ with $E_->0$. The proof follows the pattern of the Morse argument in a simpler form, with a single complex parameter and no transversality. In dimension two, where solutions of a single real equation with bounded measurable coefficients have the strong unique continuation property \cite{Ale12}, a finite-dimensional argument gives the conclusions at real quasimomenta, and Theorem~C, for every coefficient.

\subsection{Organization}

\Cref{sec:prelim} collects the analytic perturbation theory of the fiber operators, allowing complex coefficients and complex quasimomenta, together with the formulas for derivatives of simple eigenvalues and an abstract Baire lemma. \Cref{sec:simplicity} proves that simple edges are generic. \Cref{sec:TR} treats the time-reversal-invariant quasimomenta. \Cref{sec:smoothing} constructs the smoothed coefficient and proves its unique continuation and spectral stability, and \cref{sec:transfer} formulates and proves the transfer principle. \Cref{sec:rigidity} proves the two rigidity results at the smoothed coefficient: a transversality statement at complex critical points and the determination of the quasimomentum orbit by the energy tensor. \Cref{sec:morse} proves the Morse property, \cref{sec:extremal} treats the extremal sets of bands and the single-orbit property, \cref{sec:proof} assembles the proof of Theorem~A, and \cref{sec:ucp} proves Theorems~B and~C.

\begin{remark}\label{rem:lattice}
If $\Gamma=G\Z^d$ is a lattice with $G\in GL_d(\R)$, the substitution $x=Gy$ transforms $L_A$ into $-\operatorname{div}_y(\tilde A\nabla_y)$ with $\tilde A(y)=G^{-1}A(Gy)G^{-T}$, a $\Z^d$-periodic coefficient. The map $A\mapsto\tilde A$ is a linear homeomorphism of the corresponding coefficient spaces in the $L^\infty$ topology, preserves symmetry and uniform positivity, and conjugates the fiber operators at quasimomenta $k$ and $G^Tk$. All statements of Theorem~A are invariant under this correspondence.
\end{remark}

\section{Preliminaries}\label{sec:prelim}

This section sets up the analytic perturbation theory of the fiber operators. Two features are not standard. The coefficient is allowed to be complex symmetric and the quasimomentum complex, because the arguments of \cref{sec:morse,sec:extremal} continue eigenvalues analytically in these variables. In addition, derivatives of simple eigenvalues are expressed through right and left eigenfunctions, since for complex parameters the operators are not self-adjoint. Throughout this section $d\ge1$; the restriction $d\ge2$ is needed only from \cref{sec:smoothing} on.

\subsection{Coefficients, forms and coercivity}\label{subsec:forms}

Let $\T=\R^d/\Z^d$, identified with the unit cell $Y=[0,1)^d$, which has measure one. We write $H=L^2(\T)$ with inner product $\ip{u}{v}=\int_Yu\overline v\dd x$, and we also use the bilinear pairing $\bip uv=\int_Yuv\dd x$. The space $H^1=H^1(\T)$ carries the norm $\norm u_{H^1}^2=\norm{\nabla u}^2+\norm u^2$, and $H^{-1}$ denotes the space of bounded antilinear functionals on $H^1$; we regard $H\subset H^{-1}$ through $f\mapsto\ip f\cdot$. Both embeddings $H^1\hookrightarrow H\hookrightarrow H^{-1}$ are compact.

Let $\X=L^\infty(\T;\SymR)$ and $\XC=L^\infty(\T;\SymC)$, where $\SymC$ is the space of complex matrices $M$ with $M^T=M$; both carry the norm $\norm A=\operatorname{ess\,sup}_x\abs{A(x)}$, with $\abs\cdot$ the operator norm. Every $A\in\XC$ is $A=A'+iA''$ with $A',A''\in\X$. The set $\E\subset\X$ of the introduction consists of the $A\in\X$ with $\alpha_A:=\operatorname{ess\,inf}_x\min\spec A(x)>0$; it is open in $\X$, hence a Baire space. We also use the open set
\[
\mathfrak V=\{(A,k)\in\XC\times\C^d:\ A'\ge\alpha I\text{ a.e. for some }\alpha>0\}.
\]
For $k\in\C^d$ put $D_k=\nabla+ik$. For $(A,k)\in\XC\times\C^d$ and $u,v\in H^1$ define
\begin{equation}\label{eq:form}
a_{A,k}[u,v]=\int_YA\,D_ku\cdot\overline{D_{\bar k}v}\dd x,\qquad b_{A,k}(u,w)=a_{A,k}[u,\overline w]=\int_YA\,D_ku\cdot D_{-k}w\dd x .
\end{equation}
For fixed $u,v$ the form $a_{A,k}[u,v]$ is holomorphic in $(A,k)$, since $\overline{D_{\bar k}v}=\nabla\overline v-ik\overline v$ does not involve $\overline k$. The bilinear form satisfies
\begin{equation}\label{eq:bsym}
b_{A,k}(u,w)=b_{A,-k}(w,u),
\end{equation}
because $A$ is symmetric. If $A\in\X$ and $k\in\R^d$, then $a_{A,k}$ is Hermitian. If in addition $A\in\E$, then $a_{A,k}[u,u]=\int_YAD_ku\cdot\overline{D_ku}\ge\alpha_A\norm{D_ku}^2\ge0$, and by \cref{lem:coercive} the form is closed on $H^1$. (For $A\in\X\setminus\E$ nonnegativity can fail, as $A=-I$ shows.)

\begin{lemma}[Coercivity]\label{lem:coercive}
Let $\alpha,\beta,R,\eta>0$. There is $M>0$, depending only on these numbers, such that for all $A\in\XC$ with $A'\ge\alpha I$ and $\norm A\le\beta$, all $k\in\C^d$ with $\abs{\Re k}\le R$ and $\abs{\Im k}\le\eta$, and all $u,v\in H^1$,
\[
\Re a_{A,k}[u,u]+M\norm u^2\ge\tfrac\alpha4\norm u_{H^1}^2,\qquad\abs{a_{A,k}[u,v]}\le\beta(1+R+\eta)^2\norm u_{H^1}\norm v_{H^1}.
\]
\end{lemma}

\begin{proof}
The second estimate follows from $\norm{D_ku}\le\norm{\nabla u}+\abs k\norm u\le(1+\abs k)\norm u_{H^1}$. For the first, write $k=\kappa+i\tau$ with $\kappa,\tau\in\R^d$, so that $D_ku=D_\kappa u-\tau u$ and $D_{\bar k}u=D_\kappa u+\tau u$. For a complex vector $w$ the number $A''w\cdot\overline w$ is real, because $A''$ is real symmetric; hence $\Re(Aw\cdot\overline w)=A'w\cdot\overline w\ge\alpha\abs w^2$. Expanding $a_{A,k}[u,u]$ and estimating the three remaining terms by $\beta$ gives
\[
\Re a_{A,k}[u,u]\ge\alpha\norm{D_\kappa u}^2-2\beta\abs\tau\norm u\norm{D_\kappa u}-\beta\abs\tau^2\norm u^2\ge\tfrac\alpha2\norm{D_\kappa u}^2-\Big(\tfrac{2\beta^2\eta^2}\alpha+\beta\eta^2\Big)\norm u^2 .
\]
Finally $\norm{\nabla u}\le\norm{D_\kappa u}+R\norm u$ gives $\norm{D_\kappa u}^2\ge\frac12\norm{\nabla u}^2-R^2\norm u^2$, and the assertion follows with $M=\frac\alpha4+\frac{\alpha R^2}2+\frac{2\beta^2\eta^2}\alpha+\beta\eta^2$.
\end{proof}

For $(A,k)\in\XC\times\C^d$ let $L_A(k):H^1\to H^{-1}$ be the operator with $(L_A(k)u)(v)=a_{A,k}[u,v]$. We use the same symbol for its restriction to $\{u\in H^1:L_A(k)u\in H\}$, an operator in $H$; for $A\in\E$ and $k\in\R^d$ this is the nonnegative self-adjoint operator associated with the closed nonnegative form $a_{A,k}$.

\subsection{Resolvents, spectral projections and band functions}

The following facts are standard consequences of \cref{lem:coercive}, the Lax--Milgram lemma and the analytic Fredholm theorem; see \cite[\S\S III.6, VII.1, VII.4]{Kat95}.

\begin{lemma}\label{lem:resolvent}
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:res-a} For $(A,k)\in\mathfrak V$ the spectrum $\spec L_A(k)$ is a discrete subset of $\C$ consisting of eigenvalues of finite algebraic multiplicity, and $z\notin\spec L_A(k)$ if and only if $L_A(k)-z:H^1\to H^{-1}$ is an isomorphism. The set $\{(A,k,z):(A,k)\in\mathfrak V,\ z\notin\spec L_A(k)\}$ is open, and on it $(A,k,z)\mapsto(L_A(k)-z)^{-1}\in B(H^{-1},H^1)$ is holomorphic.
\item\label{it:res-b} Let $\Gamma\subset\C$ be a circle and let $\mathcal K\subset\mathfrak V$ be open with $\Gamma\cap\spec L_A(k)=\emptyset$ for $(A,k)\in\mathcal K$. Then
\[
P_\Gamma(A,k)=-\frac1{2\pi i}\oint_\Gamma(L_A(k)-z)^{-1}\dd z
\]
is a projection in $H$ of finite rank, with range in $H^1$, which commutes with $L_A(k)$; its range is the sum of the generalized eigenspaces of the eigenvalues inside $\Gamma$, and its rank is the sum of their algebraic multiplicities. The map $P_\Gamma:\mathcal K\to B(H,H^1)$ is holomorphic, and its rank is locally constant on $\mathcal K$.
\item\label{it:res-c} If $A\in\E$ and $k\in\R^d$, then $L_A(k)$ is self-adjoint and nonnegative, its eigenvalues $\lambda_1(A,k)\le\lambda_2(A,k)\le\cdots$ are given by the min--max principle for $a_{A,k}$, and $P_\Gamma(A,k)$ is an orthogonal projection.
\end{enumerate}
\end{lemma}

We record the elementary properties of the band functions.

\begin{lemma}\label{lem:bands}
Let $A,A'\in\E$, $k,k'\in\R^d$ and $n\ge1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:b-a} $\lambda_n(A,k+2\pi m)=\lambda_n(A,k)$ for $m\in\Z^d$, and $\lambda_n(A,-k)=\lambda_n(A,k)$.
\item\label{it:b-b} $\lambda_1(A,k)=0$ if and only if $k\in2\pi\Z^d$, and $\lambda_2(A,0)>0$. Consequently $\lambda_n(A,k)>0$ whenever $n\ge2$ or $k\notin2\pi\Z^d$.
\item\label{it:b-c} $\abs{\lambda_n(A,k)^{1/2}-\lambda_n(A,k')^{1/2}}\le\norm A^{1/2}\abs{k-k'}$.
\item\label{it:b-d} If $\norm{A'-A}\le\eps$, then $\lambda_n(A',k)\le(1+\eps/\alpha_A)\lambda_n(A,k)$.
\item\label{it:b-e} $\lambda_n$ is continuous on $\E\times\R^d$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:b-a} Multiplication by $e^{-2\pi im\cdot x}$ is unitary on $H$, maps $H^1$ onto itself, and intertwines $D_k$ with $D_{k+2\pi m}$; hence $L_A(k+2\pi m)$ and $L_A(k)$ are unitarily equivalent. For real $k$ we have $\overline{D_ku}=D_{-k}\overline u$, so $a_{A,-k}[\overline u,\overline v]=\overline{a_{A,k}[u,v]}$ for real $A$; complex conjugation therefore conjugates $L_A(k)$ to $L_A(-k)$, and the min--max values coincide.

\ref{it:b-b} Since $a_{A,k}[u,u]\ge\alpha_A\norm{D_ku}^2$, the value $0$ is an eigenvalue exactly when $D_ku=0$ for some $u\ne0$, that is, when $u=ce^{-ik\cdot x}$ is periodic, which happens if and only if $k\in2\pi\Z^d$. The kernel is then one-dimensional, so $\lambda_2(A,k)>0$. The last assertion follows because $\lambda_n\ge\lambda_1$.

\ref{it:b-c} For $u\in H^1$ we have $a_{A,k'}[u,u]^{1/2}=\norm{A^{1/2}D_{k'}u}\le a_{A,k}[u,u]^{1/2}+\norm A^{1/2}\abs{k'-k}\norm u$. Taking the maximum over unit vectors $u$ in an $n$-dimensional subspace and then the minimum over such subspaces gives $\lambda_n(A,k')^{1/2}\le\lambda_n(A,k)^{1/2}+\norm A^{1/2}\abs{k-k'}$, and the roles of $k$ and $k'$ may be exchanged.

\ref{it:b-d} Since $A'\le A+\eps I\le(1+\eps/\alpha_A)A$, the forms satisfy $a_{A',k}\le(1+\eps/\alpha_A)a_{A,k}$, and the min--max principle gives the claim.

\ref{it:b-e} If $\norm{A'-A}\le\eps\le\alpha_A/2$, then $\alpha_{A'}\ge\alpha_A/2$, and \ref{it:b-d}, applied in both directions, gives $\abs{\lambda_n(A',k)-\lambda_n(A,k)}\le(2\eps/\alpha_A)\max\{\lambda_n(A,k),\lambda_n(A',k)\}$. Together with the local Lipschitz bound \ref{it:b-c} this proves joint continuity.
\end{proof}

\subsection{Simple eigenvalues}

For complex parameters a simple eigenvalue has a right eigenfunction for $L_A(k)$ and, by \eqref{eq:bsym}, a left eigenfunction which is a right eigenfunction for $L_A(-k)$. The following lemma provides holomorphic choices of both.

\begin{lemma}\label{lem:simple}
Let $(A_0,k_0)\in\mathfrak V$, let $\lambda_0$ be an algebraically simple eigenvalue of $L_{A_0}(k_0)$, and let $\Gamma$ be a circle that does not meet $\spec L_{A_0}(k_0)$ and encloses $\lambda_0$ and no other point of it. There is an open neighbourhood $\mathcal N$ of $(A_0,k_0)$ in $\XC\times\C^d$ such that the following hold for $(A,k)\in\mathcal N$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:s-a} $\Gamma\cap\spec L_A(k)=\emptyset$, and the only point of $\spec L_A(k)$ inside $\Gamma$ is an algebraically simple eigenvalue $\lambda(A,k)$; the function $\lambda$ is holomorphic on $\mathcal N$.
\item\label{it:s-b} There are holomorphic maps $u_\pm:\mathcal N\to H^1$ such that $L_A(k)u_+=\lambda(A,k)u_+$, $L_A(-k)u_-=\lambda(A,k)u_-$ and $\bip{u_+}{u_-}=1$; moreover $\lambda(A,k)=b_{A,k}(u_+,u_-)$.
\item\label{it:s-c} If $A_0\in\E$, $k_0\in\R^d$ and $\lambda_0=\lambda_n(A_0,k_0)$, then $\lambda(A,k)=\lambda_n(A,k)$ for real $(A,k)\in\mathcal N\cap(\E\times\R^d)$.
\item\label{it:s-d} If the centre of $\Gamma$ is real and $(A,k),(\overline A,\overline k)\in\mathcal N$, then $\lambda(\overline A,\overline k)=\overline{\lambda(A,k)}$. In particular $\lambda(A,k)$ is real if $A\in\X$ and $k\in\R^d$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first relate the resolvents at $k$ and $-k$. Let $z\notin\spec L_A(k)$ and $f,g\in H$, and put $u=(L_A(k)-z)^{-1}f$. If $z\notin\spec L_A(-k)$ as well and $w=(L_A(-k)-z)^{-1}g$, then the defining identities $b_{A,k}(u,\varphi)-z\bip u\varphi=\bip f\varphi$ and $b_{A,-k}(w,\varphi)-z\bip w\varphi=\bip g\varphi$ for $\varphi\in H^1$, together with \eqref{eq:bsym}, give $\bip fw=\bip gu$. To see that the two spectra coincide, note that $L_A(k)-z=(L_A(k)+M)-(z+M)\iota$ as maps $H^1\to H^{-1}$, where $M$ is as in \cref{lem:coercive}, $L_A(k)+M$ is an isomorphism by the Lax--Milgram lemma, and $\iota:H^1\hookrightarrow H^{-1}$ is compact. Hence $L_A(k)-z$ is Fredholm of index zero, and likewise $L_A(-k)-z$. By \eqref{eq:bsym}, $L_A(-k)-z$ is the transpose of $L_A(k)-z$ with respect to the bilinear pairing of $H^1$ with the dual of $H^1$; a Fredholm operator of index zero is injective exactly when it is surjective, and it is surjective exactly when its transpose is injective. Therefore $L_A(k)-z$ is invertible exactly when $L_A(-k)-z$ is, the two spectra coincide, and
\begin{equation}\label{eq:transpose}
\bip{P_\Gamma(A,k)f}{g}=\bip f{P_\Gamma(A,-k)g}\qquad(f,g\in H).
\end{equation}

\ref{it:s-a} By \cref{lem:resolvent}, there is a neighbourhood on which $\Gamma$ avoids the spectrum and the rank of $P_\Gamma$ is constant, equal to $1$. Hence exactly one eigenvalue lies inside $\Gamma$, and it is algebraically simple; its holomorphy follows from \ref{it:s-b}.

\ref{it:s-b} Choose $f_0,g_0\in H$ with $\bip{P_\Gamma(A_0,k_0)f_0}{g_0}\ne0$, and put $v_+=P_\Gamma(A,k)f_0$ and $v_-=P_\Gamma(A,-k)g_0$. By \eqref{eq:transpose} and $P_\Gamma^2=P_\Gamma$, $\bip{v_+}{v_-}=\bip{P_\Gamma(A,k)f_0}{g_0}$, which does not vanish near $(A_0,k_0)$. Set $u_+=v_+$ and $u_-=v_-/\bip{v_+}{v_-}$. Since the ranges of the projections are the one-dimensional eigenspaces, $u_\pm$ are eigenfunctions as stated, and they are holomorphic. Finally $b_{A,k}(u_+,u_-)=(L_A(k)u_+)(\overline{u_-})=\lambda\bip{u_+}{u_-}=\lambda$.

\ref{it:s-c} By \cref{lem:bands}\ref{it:b-e}, for real $(A,k)$ close to $(A_0,k_0)$ the eigenvalue $\lambda_n(A,k)$ lies inside $\Gamma$ while $\lambda_{n+1}(A,k)$ and, if $n\ge2$, $\lambda_{n-1}(A,k)$ lie outside; after shrinking $\mathcal N$ the claim follows from \ref{it:s-a}.

\ref{it:s-d} Since $D_{-\overline k}\overline u=\overline{D_ku}$ and $D_{-k}\overline v=\overline{D_{\overline k}v}$, the definition \eqref{eq:form} gives $a_{\overline A,-\overline k}[\overline u,\overline v]=\overline{a_{A,k}[u,v]}$ for $u,v\in H^1$. Hence complex conjugation maps the eigenfunctions of $L_A(k)$ to those of $L_{\overline A}(-\overline k)$, and $\spec L_{\overline A}(-\overline k)$ is the complex conjugate of $\spec L_A(k)$. Since $\spec L_{\overline A}(-\overline k)=\spec L_{\overline A}(\overline k)$ by the first paragraph, the eigenvalue of $L_{\overline A}(\overline k)$ inside the conjugation-invariant circle $\Gamma$ is $\overline{\lambda(A,k)}$.
\end{proof}

The derivative of a simple eigenvalue with respect to the coefficient is the bilinear analogue of the Hellmann--Feynman formula.

\begin{lemma}\label{lem:HF}
In the setting of \cref{lem:simple}, for every $B\in\XC$,
\begin{equation}\label{eq:HF}
D_A\lambda(A,k)[B]=b_{B,k}(u_+,u_-)=\int_YB\,D_ku_+\cdot D_{-k}u_-\dd x .
\end{equation}
If $A\in\E$, $k\in\R^d$ and $u$ is an eigenfunction for $\lambda(A,k)$ with $\norm u=1$, then $D_A\lambda(A,k)[B]=\int_YBD_ku\cdot\overline{D_ku}\dd x$ for $B\in\X$.
\end{lemma}

\begin{proof}
Put $A(\tau)=A+\tau B$, $\lambda(\tau)=\lambda(A(\tau),k)$ and $u_+(\tau)=u_+(A(\tau),k)$, and write $u_-=u_-(A,k)$. Testing the eigenvalue equation for $u_+(\tau)$ with $u_-$ gives $b_{A(\tau),k}(u_+(\tau),u_-)=\lambda(\tau)\bip{u_+(\tau)}{u_-}$. Differentiating at $\tau=0$,
\[
b_{B,k}(u_+,u_-)+b_{A,k}(u_+',u_-)=\lambda'(0)\bip{u_+}{u_-}+\lambda(0)\bip{u_+'}{u_-}.
\]
By \eqref{eq:bsym} and the eigenvalue equation for $u_-$, $b_{A,k}(u_+',u_-)=b_{A,-k}(u_-,u_+')=\lambda(0)\bip{u_-}{u_+'}$, so the second terms cancel; since $\bip{u_+}{u_-}=1$, \eqref{eq:HF} follows. In the real case $\overline u$ is an eigenfunction of $L_A(-k)$ by the proof of \cref{lem:bands}\ref{it:b-a}, $\bip u{\overline u}=\norm u^2=1$, and $D_{-k}\overline u=\overline{D_ku}$; since the derivative does not depend on the normalization of $u_\pm$, \eqref{eq:HF} with $u_+=u$ and $u_-=\overline u$ gives the last formula.
\end{proof}

\subsection{Physical Bloch waves}

The rigidity arguments of \cref{sec:rigidity} are local in space, and for them it is convenient to pass from periodic functions to Bloch waves on $\R^d$. For $k\in\C^d$ and $u\in H^1$, extended periodically to $\R^d$, the function $\psi(x)=e^{ik\cdot x}u(x)$ is the \emph{physical Bloch wave}; it lies in $H^1_{\mathrm{loc}}(\R^d)$ and $\nabla\psi=e^{ik\cdot x}D_ku$.

\begin{lemma}\label{lem:bloch}
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:bl-a} If $(A,k)\in\mathfrak V$ and $L_A(k)u=\lambda u$, then $\psi=e^{ik\cdot x}u$ satisfies $\psi(x+\gamma)=e^{ik\cdot\gamma}\psi(x)$ for $\gamma\in\Z^d$ and is a weak solution of $-\operatorname{div}(A\nabla\psi)=\lambda\psi$ in $\R^d$, that is, $\int_{\R^d}A\nabla\psi\cdot\nabla\varphi\dd x=\lambda\int_{\R^d}\psi\varphi\dd x$ for all $\varphi\in C_c^\infty(\R^d;\C)$.
\item\label{it:bl-b} In the setting of \cref{lem:simple} put $\psi_\pm=e^{\pm ik\cdot x}u_\pm(A,k)$. Then
\[
D_A\lambda(A,k)[B]=\int_YB:(\nabla\psi_+\otimes\nabla\psi_-)\dd x .
\]
For real $A$ and $k$ and an eigenfunction $u$ with $\norm u=1$, with $\psi=e^{ik\cdot x}u$, this reads $D_A\lambda(A,k)[B]=\int_YB:\Re(\nabla\psi\otimes\overline{\nabla\psi})\dd x$ for $B\in\X$.
\item\label{it:bl-c} Fix $A$ in \cref{lem:simple}, let $\eta\in\C^d$, and put $h_\pm=\frac{\dd}{\dd\tau}\big|_{\tau=0}\psi_\pm(A,k+\tau\eta)$, the derivative being taken in $H^1(\Omega)$ for every bounded open $\Omega\subset\R^d$. Then $h_\pm\in H^1_{\mathrm{loc}}(\R^d)$,
\begin{gather}
-\operatorname{div}(A\nabla h_\pm)=\lambda h_\pm+(\partial_\eta\lambda)\psi_\pm\quad\text{weakly in }\R^d,\label{eq:heq}\\
h_\pm(x+\gamma)=e^{\pm ik\cdot\gamma}\big(h_\pm(x)\pm i(\eta\cdot\gamma)\psi_\pm(x)\big)\qquad(\gamma\in\Z^d),\label{eq:hfloquet}
\end{gather}
where $\partial_\eta\lambda=\eta\cdot\nabla_k\lambda(A,k)$. Moreover the matrix field $\nabla h_+\otimes\nabla\psi_-+\nabla\psi_+\otimes\nabla h_-$ is $\Z^d$-periodic, and for every $B\in\XC$
\begin{equation}\label{eq:mixed}
D_A(\partial_\eta\lambda)(A,k)[B]=\int_YB:\big(\nabla h_+\otimes\nabla\psi_-+\nabla\psi_+\otimes\nabla h_-\big)\dd x .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:bl-a} The quasi-periodicity is immediate. Given $\varphi\in C_c^\infty(\R^d;\C)$, the function $w(x)=\sum_{\gamma\in\Z^d}e^{ik\cdot(x+\gamma)}\varphi(x+\gamma)$ is a finite sum on bounded sets, is $\Z^d$-periodic and smooth, and satisfies $D_{-k}w=\sum_\gamma e^{ik\cdot(x+\gamma)}(\nabla\varphi)(x+\gamma)$. Since $AD_ku=e^{-ik\cdot x}A\nabla\psi$ and $\nabla\psi(x+\gamma)=e^{ik\cdot\gamma}\nabla\psi(x)$,
\[
b_{A,k}(u,w)=\sum_\gamma\int_YA(x+\gamma)\nabla\psi(x+\gamma)\cdot\nabla\varphi(x+\gamma)\dd x=\int_{\R^d}A\nabla\psi\cdot\nabla\varphi\dd x,
\]
and in the same way $\bip uw=\int_{\R^d}\psi\varphi\dd x$. The eigenvalue equation $b_{A,k}(u,w)=\lambda\bip uw$ gives the claim.

\ref{it:bl-b} Since $\nabla\psi_+=e^{ik\cdot x}D_ku_+$ and $\nabla\psi_-=e^{-ik\cdot x}D_{-k}u_-$, the phases cancel in the tensor product:
\[
\nabla\psi_+\otimes\nabla\psi_-=D_ku_+\otimes D_{-k}u_- .
\]
For every symmetric $B$ we have $B:(a\otimes b)=Ba\cdot b$, so \cref{lem:HF} gives the first formula. The second follows in the same way from the last assertion of \cref{lem:HF}, after taking real parts, which is allowed because $B$ and $D_A\lambda[B]$ are real.

\ref{it:bl-c} Multiplication by $e^{\pm ik\cdot x}$ is an entire family of bounded operators on $H^1(\Omega)$, and $k\mapsto u_\pm(A,k)$ is holomorphic; hence $k\mapsto\psi_\pm(A,k)|_\Omega\in H^1(\Omega)$ is holomorphic. Differentiating the weak equation of \ref{it:bl-a}, which is a family of continuous linear identities in $\psi_\pm|_\Omega$ for $\supp\varphi\subset\Omega$, gives \eqref{eq:heq}; differentiating the quasi-periodicity relation, which holds in $H^1(\Omega)$ after translation, gives \eqref{eq:hfloquet}. For the periodicity, \eqref{eq:hfloquet} yields
\[
(\nabla h_+\otimes\nabla\psi_-)(x+\gamma)=(\nabla h_+\otimes\nabla\psi_-)(x)+i(\eta\cdot\gamma)(\nabla\psi_+\otimes\nabla\psi_-)(x),
\]
and the same computation for the second term produces $-i(\eta\cdot\gamma)(\nabla\psi_+\otimes\nabla\psi_-)(x)$, so the two corrections cancel. Finally, $\lambda$ is holomorphic on $\mathcal N$, so $D_A$ and $\partial_\eta$ commute; applying $\partial_\eta$ to the formula in \ref{it:bl-b} and differentiating under the integral sign gives \eqref{eq:mixed}.
\end{proof}

\subsection{Nondegenerate critical points under perturbation}

We shall continue nondegenerate critical points of holomorphic functions along families of coefficients. The following quantitative form of the implicit function theorem provides the uniformity that we need.

\begin{lemma}\label{lem:IFT}
Let $k_0\in\C^d$, $r>0$, and let $f_0$ be holomorphic on a neighbourhood of the closed ball $\overline{B}(k_0,r)\subset\C^d$ with $\nabla f_0(k_0)=0$, $H_0=D^2f_0(k_0)$ invertible, and $\norm{D^2f_0(k)-H_0}\le(4\norm{H_0^{-1}})^{-1}$ for $\abs{k-k_0}\le r$. Let $W$ be an open subset of some $\C^m$, and let $f$ be holomorphic on a neighbourhood of $W\times\overline B(k_0,r)$ with
\[
\sup_{w\in W,\ \abs{k-k_0}\le r}\Big(\abs{\nabla_kf(w,k)-\nabla f_0(k)}+\norm{D_k^2f(w,k)-D^2f_0(k)}\Big)\le\tau:=\frac{\min\{1,r\}}{4\norm{H_0^{-1}}}.
\]
Then for each $w\in W$ the gradient $\nabla_kf(w,\cdot)$ has exactly one zero $\kappa(w)$ in $\overline B(k_0,r)$, the Hessian $D_k^2f(w,\kappa(w))$ is invertible, and $\kappa:W\to\C^d$ is holomorphic. If moreover $k_0\in\R^d$, $W$ is invariant under conjugation and $f(\overline w,\overline k)=\overline{f(w,k)}$, then $\kappa(w)\in\R^d$ for $w\in W\cap\R^m$.
\end{lemma}

\begin{proof}
Put $N_w(k)=k-H_0^{-1}\nabla_kf(w,k)$, whose fixed points in $\overline B(k_0,r)$ are the zeros of $\nabla_kf(w,\cdot)$ there. Since $DN_w=H_0^{-1}(H_0-D_k^2f)$, the hypotheses give $\norm{DN_w}\le\frac14+\frac14=\frac12$ on the ball; and $\abs{N_w(k_0)-k_0}=\abs{H_0^{-1}\nabla_kf(w,k_0)}\le\norm{H_0^{-1}}\tau\le r/4$, because $\nabla f_0(k_0)=0$. Hence $N_w$ maps $\overline B(k_0,r)$ into $\overline B(k_0,3r/4)$ and is a contraction with constant $\frac12$, so it has exactly one fixed point $\kappa(w)$. At this point $\norm{H_0^{-1}(D_k^2f-H_0)}\le\frac12$, so $D_k^2f(w,\kappa(w))$ is invertible. The iterates $N_w^j(k_0)$ are holomorphic in $w$ and converge uniformly to $\kappa(w)$, so $\kappa$ is holomorphic. For the reality assertion we do not use $N_w$, since $H_0$ need not be real (for instance $f_0(z)=\frac{1+i/10}2z^2$ and $f(z)=\frac12z^2$ satisfy the hypotheses for $d=1$). Instead, let $w\in W\cap\R^m$. Then $f(w,\overline k)=\overline{f(w,k)}$, and since $f(w,\cdot)$ is holomorphic, $\nabla_kf(w,\overline k)=\overline{\nabla_kf(w,k)}$. Consequently $\nabla_kf(w,\overline{\kappa(w)})=\overline{\nabla_kf(w,\kappa(w))}=0$. Since $k_0$ is real, the ball $\overline B(k_0,r)$ is invariant under conjugation, so $\overline{\kappa(w)}$ is a zero of $\nabla_kf(w,\cdot)$ in it, and uniqueness gives $\overline{\kappa(w)}=\kappa(w)$.
\end{proof}

\subsection{Two Baire category lemmas}

The genericity statements will be assembled with the following lemma, which converts ``open and dense near every point where a property is relevant'' into a residual statement.

\begin{lemma}\label{lem:baire}
Let $\mathfrak B$ be a Baire space and $J$ a countable set. For $j\in J$ let $\cS_j\subset\mathfrak B$ be open and let $\cN_j\subset\cS_j$ be open and dense in $\cS_j$. Then the set of $A\in\mathfrak B$ such that $A\in\cN_j$ for every $j$ with $A\in\cS_j$ contains a dense $G_\delta$ subset of $\mathfrak B$.
\end{lemma}

\begin{proof}
For $j\in J$ the set $\cO_j=\cN_j\cup(\mathfrak B\setminus\overline{\cS_j})$ is open. It is also dense: a nonempty open set that meets $\cS_j$ meets $\cN_j$, and one that does not meet $\cS_j$ lies in $\mathfrak B\setminus\overline{\cS_j}$. Hence $\bigcap_j\cO_j$ is a dense $G_\delta$ set. If $A$ lies in this intersection and in $\cS_j$, then $A\notin\mathfrak B\setminus\overline{\cS_j}$, so $A\in\cN_j$.
\end{proof}

The second lemma is used in arguments by contradiction, to extract from a countable cover a piece with interior.

\begin{lemma}\label{lem:locclosed}
Let $\mathfrak B$ be a Baire space, let $\cO\subset\mathfrak B$ be nonempty and open, and suppose that $\cO=\bigcup_{j\in J}\cC_j$ with $J$ countable, where each $\cC_j=\cO_j\cap F_j$ with $\cO_j$ open and $F_j$ closed. Then some $\cC_j$ has nonempty interior.
\end{lemma}

\begin{proof}
The open set $\cO$ is a Baire space and is covered by the countably many closed subsets $\overline{\cC_j}\cap\cO$, so one of them contains a nonempty open set $V$. Since $V\subset\overline{\cC_j}\subset\overline{\cO_j}$ and $V$ is open, $V\cap\cO_j\ne\emptyset$. Moreover $\overline{\cC_j}\subset F_j$, so $V\cap\cO_j\subset F_j\cap\cO_j=\cC_j$.
\end{proof}

\section{Generic simplicity of spectral edges}\label{sec:simplicity}

In this section we prove that the edges of bounded spectral gaps are generically simple. The perturbation is the one of Klopp and Ralston \cite{KR00}, adapted to divergence-form operators by Sivaji Ganesh and Tewary \cite{SGT20}: a nonnegative bump concentrated near a point $x_0$ is subtracted from one diagonal entry of the coefficient. At a fixed quasimomentum the corresponding statement goes back to Albert's theorem that simple eigenvalues are generic under perturbations of the potential \cite{Alb75}, which \cite{SGT20} adapts to the coefficient. The compression of this perturbation to the spectral subspace of the bands that meet the edge is uniformly approximated by a positive semidefinite matrix of rank at most one, and at a suitably chosen attaining quasimomentum the limiting matrix is nonzero. This allows one eigenvalue to move at a definite rate while controlling the displacement of the neighbouring bands. To make this approximation uniform in the quasimomentum one needs the gradients of the Bloch functions at $x_0$ to be well defined uniformly in $k$. For regular coefficients the gradients are continuous; here we replace continuity by \cref{lem:unifLeb}, which exploits analyticity in $k$ instead of regularity in $x$.

\subsection{Lebesgue points uniform in a parameter}

\begin{lemma}\label{lem:unifLeb}
Let $Q\subset\R^d$ be a closed cube, $O\supset Q$ an open set, $s>d/2$ an integer, and $g:O\to H=L^2(\T)$ a map of class $C^s$. There are a measurable function $G:Q\times\T\to\C$ and a set $X_g\subset\T$ of full measure with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:ul-a} For every $k\in Q$, $G(k,\cdot)=g(k)$ almost everywhere.
\item\label{it:ul-b} For every $x_0\in X_g$, the function $G(\cdot,x_0)$ is continuous on $Q$ and
\[
\lim_{r\to0}\ \sup_{k\in Q}\ \frac1{\abs{B_r(x_0)}}\int_{B_r(x_0)}\abs{G(k,x)-G(k,x_0)}^2\dd x=0 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathfrak h=H^s(Q^\circ)$, a separable Hilbert space; by the Sobolev embedding theorem \cite[Theorem~7.26]{GT01} there is a continuous embedding $\iota:\mathfrak h\to C(Q)$, with norm $C_S$ say. Let $(e_j)$ be an orthonormal basis of $H$ and put $c_j(k)=\ip{g(k)}{e_j}$. Each $c_j$ is of class $C^s$ on $O$, with $\partial^\nu c_j=\ip{\partial^\nu g}{e_j}$, so by Parseval's identity
\[
\sum_j\norm{c_j}_{\mathfrak h}^2=\sum_{\abs\nu\le s}\int_Q\sum_j\abs{\ip{\partial^\nu g(k)}{e_j}}^2\dd k=\sum_{\abs\nu\le s}\int_Q\norm{\partial^\nu g(k)}^2\dd k<\infty .
\]
Since the $e_j$ are orthonormal, $\norm{\sum_{j\in F}e_jc_j}_{L^2(\T;\mathfrak h)}^2=\sum_{j\in F}\norm{c_j}_{\mathfrak h}^2$ for finite $F$, so the series $\hat G=\sum_je_jc_j$ converges in the Bochner space $L^2(\T;\mathfrak h)$. Fix a strongly measurable representative of $\hat G$ and put $G(k,x)=(\iota\hat G(x))(k)$. Since $x\mapsto\iota\hat G(x)\in C(Q)$ is strongly measurable, $G$ is measurable.

For fixed $k$, evaluation at $k$ composed with $\iota$ is a bounded functional on $\mathfrak h$; it therefore induces a bounded map $L^2(\T;\mathfrak h)\to L^2(\T)$, which sends the partial sums of $\hat G$ to the partial sums of $\sum_jc_j(k)e_j=g(k)$. This proves \ref{it:ul-a}.

For \ref{it:ul-b}, let $(f_i)$ be an orthonormal basis of $\mathfrak h$, and let $X_g$ be the set of common Lebesgue points of the integrable functions $\norm{\hat G(\cdot)}_{\mathfrak h}^2$ and $\ip{\hat G(\cdot)}{f_i}_{\mathfrak h}$, $i\ge1$; it has full measure by the Lebesgue differentiation theorem. Fix $x_0\in X_g$ and write $\fint$ for averages over $B_r(x_0)$. The averages $m_r=\fint\hat G\dd x\in\mathfrak h$ are bounded as $r\to0$, because $\norm{m_r}^2\le\fint\norm{\hat G}^2$, and $\ip{m_r}{f_i}\to\ip{\hat G(x_0)}{f_i}$ for every $i$; hence $m_r\rightharpoonup\hat G(x_0)$ weakly. Consequently
\[
\fint\norm{\hat G(x)-\hat G(x_0)}_{\mathfrak h}^2\dd x=\fint\norm{\hat G}^2\dd x-2\Re\ip{m_r}{\hat G(x_0)}+\norm{\hat G(x_0)}^2\longrightarrow0 .
\]
Since $\sup_{k\in Q}\abs{G(k,x)-G(k,x_0)}\le C_S\norm{\hat G(x)-\hat G(x_0)}_{\mathfrak h}$, the supremum over $k$ of the averages in \ref{it:ul-b} is bounded by $C_S^2$ times the left-hand side, which tends to zero. Continuity of $G(\cdot,x_0)=\iota\hat G(x_0)$ is clear.
\end{proof}

\subsection{Compression to an eigenvalue cluster}

Near an edge several bands may meet. The next lemma provides real-analytic orthonormal frames for a group of consecutive bands that is separated from the rest of the spectrum, and computes the first-order effect of a coefficient perturbation on this group.

\begin{lemma}\label{lem:cluster}
Let $A\in\E$, $k_c\in\R^d$ and $n,N\ge1$ be such that $\lambda_{n-1}(A,k_c)<\lambda_n(A,k_c)$ and $\lambda_{n+N-1}(A,k_c)<\lambda_{n+N}(A,k_c)$, where $\lambda_0:=-\infty$. Choose $p,q$ with $\lambda_{n-1}(A,k_c)<p<\lambda_n(A,k_c)$ and $\lambda_{n+N-1}(A,k_c)<q<\lambda_{n+N}(A,k_c)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:cl-a} There are a closed cube $Q$ centred at $k_c$, an open set $O\supset Q$, and real-analytic maps $\varphi_1,\dots,\varphi_N$ from $O$ to $H^1$ such that, for every $k\in O$, $\lambda_{n-1}(A,k)<p<\lambda_n(A,k)$, $\lambda_{n+N-1}(A,k)<q<\lambda_{n+N}(A,k)$, and $\varphi_1(k),\dots,\varphi_N(k)$ is an orthonormal basis of the sum of the eigenspaces of $L_A(k)$ for the eigenvalues $\lambda_n(A,k),\dots,\lambda_{n+N-1}(A,k)$.
\item\label{it:cl-b} Let $B\in\X$. There are $t_1>0$ and $C_*>0$ such that, for $\abs t\le t_1$ and $k\in Q$, the eigenvalues $\lambda_n(A+tB,k),\dots,\lambda_{n+N-1}(A+tB,k)$ are the eigenvalues of a Hermitian $N\times N$ matrix $M(t,k)$ with
\[
M(t,k)=\Lambda(k)+tC(k)+R(t,k),\qquad\norm{R(t,k)}\le C_*t^2,
\]
where $\Lambda(k)_{ij}=a_{A,k}[\varphi_j(k),\varphi_i(k)]$ and $C(k)_{ij}=a_{B,k}[\varphi_j(k),\varphi_i(k)]$. The eigenvalues of $\Lambda(k)$ are $\lambda_n(A,k),\dots,\lambda_{n+N-1}(A,k)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{lem:bands}\ref{it:b-c}--\ref{it:b-e} there are a neighbourhood $O_1$ of $k_c$ and $t_2>0$ such that the separation conditions hold for $A+tB$ in place of $A$ whenever $k\in O_1$ and $\abs t<t_2$; for \ref{it:cl-a} we only need $t=0$. Let $\Gamma$ be the circle with diameter $[p,q]$, and let $P(t,k)=P_\Gamma(A+tB,k)$. By \cref{lem:resolvent}, $P$ is the orthogonal projection onto the sum of the eigenspaces for $\lambda_n,\dots,\lambda_{n+N-1}$, and it is real-analytic in $(t,k)\in(-t_2,t_2)\times O_1$ as a map into $B(H,H^1)$.

\ref{it:cl-a} Fix an orthonormal basis $e_1,\dots,e_N$ of $\Ran P(0,k_c)$ and choose an open neighbourhood $O\subset O_1$ of $k_c$ on which $\norm{P(0,k)-P(0,k_c)}<\frac12$. Then the Gram matrix $\Gamma(k)_{ij}=\ip{P(0,k)e_j}{P(0,k)e_i}=\delta_{ij}+\ip{(P(0,k)-P(0,k_c))e_j}{e_i}$ satisfies $\norm{\Gamma(k)-I}<\frac12$, so the vectors $P(0,k)e_j$ form a basis of $\Ran P(0,k)$, and $\varphi_j(k)=\sum_iP(0,k)e_i\,(\Gamma(k)^{-1/2})_{ij}$ is an orthonormal basis depending real-analytically on $k$. Any closed cube $Q\subset O$ centred at $k_c$ will do.

\ref{it:cl-b} To obtain a frame whose first variation in $t$ is orthogonal to $\Ran P(0,k)$, we transport $\varphi_j(k)$ rather than $e_j$. Put $w_j(t,k)=P(t,k)\varphi_j(k)$ and $G(t,k)_{ij}=\ip{w_j}{w_i}=\ip{P(t,k)\varphi_j(k)}{\varphi_i(k)}$. Since $G(0,k)=I$ and $Q$ is compact, there is $t_1\in(0,t_2)$ with $\norm{G(t,k)-I}<\frac12$ on $[-t_1,t_1]\times Q$ (indeed on a neighbourhood of it), and $\Psi_j=\sum_iw_i(G^{-1/2})_{ij}$ is an orthonormal basis of $\Ran P(t,k)$ depending real-analytically on $(t,k)$. Let $M(t,k)_{ij}=a_{A+tB,k}[\Psi_j,\Psi_i]$. This is the matrix of the restriction of $L_{A+tB}(k)$ to its invariant subspace $\Ran P(t,k)$ in an orthonormal basis, so it is Hermitian and its eigenvalues are $\lambda_n(A+tB,k),\dots,\lambda_{n+N-1}(A+tB,k)$. It is real-analytic on a neighbourhood of the compact set $[-t_1,t_1]\times Q$, so Taylor's formula gives the remainder bound with $C_*=\frac12\sup\norm{\partial_t^2M}$, and $M(0,k)=\Lambda(k)$.

It remains to compute $\partial_tM(0,k)$. Differentiating $P^2=P$ gives $P(\partial_tP)P=0$. Hence $\partial_tG(0,k)_{ij}=\ip{P(\partial_tP)P\varphi_j}{\varphi_i}=0$ and $P(0,k)\partial_tw_j(0,k)=P(\partial_tP)P\varphi_j=0$, so $\partial_t\Psi_j(0,k)=\partial_tw_j(0,k)$ is orthogonal to $\Ran P(0,k)$. For $v\perp\Ran P(0,k)$ we have $a_{A,k}[\varphi_j,v]=\ip{L_A(k)\varphi_j}{v}=0$, because $L_A(k)\varphi_j\in\Ran P(0,k)$, and $a_{A,k}[v,\varphi_i]=\overline{a_{A,k}[\varphi_i,v]}=0$. Therefore
\[
\partial_tM(0,k)_{ij}=a_{B,k}[\varphi_j,\varphi_i]+a_{A,k}[\partial_t\Psi_j,\varphi_i]+a_{A,k}[\varphi_j,\partial_t\Psi_i]=C(k)_{ij}.\qedhere
\]
\end{proof}

\subsection{Splitting a multiple edge}

We now show how to make one edge simple by a small smooth perturbation. Recall that a bounded spectral gap $(a,b)$ has $a=\max_k\lambda_m(A,k)$ and $b=\min_k\lambda_{m+1}(A,k)$ for some $m$. Its upper edge is simple if and only if $\min_k\lambda_{m+2}(A,k)>b$, and its lower edge is simple if and only if $m=1$ or $\max_k\lambda_{m-1}(A,k)<a$.

\begin{theorem}\label{thm:split}
Let $A\in\E$, and let $(a,b)$ be a bounded spectral gap of $A$ between the bands $\lambda_m$ and $\lambda_{m+1}$. There are nonnegative $B_+,B_-\in C^\infty(\T;\SymR)$ and $t_0>0$ such that, for $0<t<t_0$, the coefficients $A-tB_+$ and $A+tB_-$ belong to $\E$, both have a bounded spectral gap between the bands $\lambda_m$ and $\lambda_{m+1}$, the upper edge of this gap is simple for $A-tB_+$, and the lower edge is simple for $A+tB_-$.
\end{theorem}

\begin{proof}
We treat the upper edge and construct $B_+$, which we denote by $B$ during the proof; the construction of $B_-$ for the lower edge, which may use a different point $x_0$ and coordinate $l$, is described at the end. Put $n=m+1$ and $E=b$. Then $E>a\ge0$. Since the band functions are $2\pi\Z^d$-periodic, it suffices to consider quasimomenta in the closed cell $\overline{Y^*}=[-\pi,\pi]^d$, and we let $K=\{k\in\overline{Y^*}:\lambda_n(A,k)=E\}$, a nonempty compact set that may be infinite.

\emph{Step 1: frames near the attaining set.} Let $k_c\in K$, and let $N$ be the multiplicity of $E$ as an eigenvalue of $L_A(k_c)$. Since $\lambda_{n-1}(A,k_c)\le a<E$, the eigenvalues equal to $E$ are $\lambda_n,\dots,\lambda_{n+N-1}$. \Cref{lem:cluster}\ref{it:cl-a}, applied with $p\in(a,E)$ and $q\in(E,\lambda_{n+N}(A,k_c))$, gives a cube centred at $k_c$ and a real-analytic frame. By compactness, $K$ is covered by the interiors of finitely many such cubes $Q_1,\dots,Q_J$, with frames $\varphi_1^{(j)},\dots,\varphi_{N_j}^{(j)}$ defined on open sets $O_j\supset Q_j$ and numbers $q_j>E$ such that $\lambda_{n+N_j}(A,k)>q_j$ for $k\in Q_j$.

\emph{Step 2: a common Lebesgue point.} Fix $\hat k\in K$ and an eigenfunction $\hat u$ of $L_A(\hat k)$ for $E$ with $\norm{\hat u}=1$, and choose $j_0$ with $\hat k\in Q_{j_0}^\circ$. Since $a_{A,\hat k}[\hat u,\hat u]=E>0$, the vector field $D_{\hat k}\hat u$ is not zero, and we may fix a coordinate $l$ such that the component $(D_{\hat k}\hat u)_l$ is nonzero on a set of positive measure. Write $\hat u=\sum_iv_i\varphi_i^{(j_0)}(\hat k)$ with $v\in\C^{N_{j_0}}$, $\abs v=1$. For each $j$ and $i$ the map $g_i^{(j)}(k)=(D_k\varphi_i^{(j)}(k))_l$ is real-analytic from $O_j$ to $H$, so \cref{lem:unifLeb} provides functions $G_i^{(j)}$ and full-measure sets $X_i^{(j)}$. By \cref{lem:unifLeb}\ref{it:ul-a}, $\sum_iv_iG_i^{(j_0)}(\hat k,\cdot)=(D_{\hat k}\hat u)_l$ almost everywhere, and the right-hand side is nonzero on a set of positive measure. We may therefore choose $x_0\in\bigcap_{i,j}X_i^{(j)}$ with
\[
\theta:=\Big\lvert\sum_iv_iG_i^{(j_0)}(\hat k,x_0)\Big\rvert^2>0 .
\]

\emph{Step 3: the perturbation.} Fix $\beta\in C_c^\infty(\R^d)$ with $\beta\ge0$, $\supp\beta\subset B_1(0)$ and $\int\beta=1$, and for $0<r<\frac14$ let $b_r$ be the periodization of $x\mapsto r^{-d}\beta((x-x_0)/r)$. Define Hermitian matrices on $Q_j$ by
\[
C_r^{(j)}(k)_{ip}=\int_Yb_r\,\overline{G_i^{(j)}(k,x)}\,G_p^{(j)}(k,x)\dd x,\qquad C_0^{(j)}(k)_{ip}=\overline{G_i^{(j)}(k,x_0)}\,G_p^{(j)}(k,x_0).
\]
The matrix $C_0^{(j)}(k)$ is positive semidefinite of rank at most one: $w^*C_0^{(j)}(k)w=\abs{\sum_pG_p^{(j)}(k,x_0)w_p}^2$. We claim that $C_r^{(j)}\to C_0^{(j)}$ uniformly on $Q_j$ as $r\to0$. Indeed, write $G_p=G_p(k,x_0)+R_p(k,x)$. Since $0\le b_r\le\norm\beta_\infty r^{-d}\mathbf 1_{B_r(x_0)}$, \cref{lem:unifLeb}\ref{it:ul-b} gives $\sup_{k\in Q_j}\int b_r\abs{R_p}^2\to0$, while $\int b_r=1$ and $G_p(\cdot,x_0)$ is bounded on $Q_j$. Expanding the entries of $C_r^{(j)}-C_0^{(j)}$ and applying the Cauchy--Schwarz inequality proves the claim. We fix $r$ so small that
\begin{equation}\label{eq:rankone}
\sup_{k\in Q_j}\norm{C_r^{(j)}(k)-C_0^{(j)}(k)}\le\theta/8\qquad(1\le j\le J),
\end{equation}
and put $B=b_r\,e_l\otimes e_l$. This is a smooth nonnegative matrix field, and by \cref{lem:unifLeb}\ref{it:ul-a},
\[
a_{B,k}[\varphi_p^{(j)}(k),\varphi_i^{(j)}(k)]=\int_Yb_r\,g_p^{(j)}(k)\,\overline{g_i^{(j)}(k)}\dd x=C_r^{(j)}(k)_{ip}.
\]

\emph{Step 4: the perturbed bands.} Apply \cref{lem:cluster}\ref{it:cl-b} on each cube with the perturbation $-B$. With $\Lambda^{(j)}(k)$ as there, the eigenvalues $\lambda_n(A-tB,k),\dots,\lambda_{n+N_j-1}(A-tB,k)$ for $k\in Q_j$ are those of
\[
M^{(j)}(t,k)=\Lambda^{(j)}(k)-tC_r^{(j)}(k)+R^{(j)}(t,k),\qquad\norm{R^{(j)}(t,k)}\le C_*t^2,
\]
for $\abs t\le t_1$, with constants uniform in $j$. We compare the bands $\lambda_n$ and $\lambda_{n+1}$ of $A-tB$ for $0<t\le\min\{t_1,\theta/(8C_*)\}$.

First, $\lambda_n$ drops at $\hat k$ at a definite rate. The vector $v$ satisfies $\Lambda^{(j_0)}(\hat k)v=Ev$, since $\hat u$ is an eigenfunction, and $v^*C_0^{(j_0)}(\hat k)v=\theta$ by the choice of $x_0$. By \eqref{eq:rankone},
\begin{equation}\label{eq:drop}
\min_k\lambda_n(A-tB,k)\le\lambda_n(A-tB,\hat k)\le v^*M^{(j_0)}(t,\hat k)v\le E-\tfrac78\theta t+C_*t^2\le E-\tfrac34\theta t .
\end{equation}

Second, $\lambda_{n+1}$ drops much less on the cubes. Let $k\in Q_j$ with $N_j\ge2$, and let $V=\{w:\sum_pG_p^{(j)}(k,x_0)w_p=0\}$, the kernel of $C_0^{(j)}(k)$, which has codimension at most one. Since $\Lambda^{(j)}(k)\ge\lambda_n(A,k)I\ge EI$, every unit vector $w\in V$ satisfies, by \eqref{eq:rankone},
\[
w^*M^{(j)}(t,k)w\ge E-t\,w^*C_r^{(j)}(k)w-C_*t^2\ge E-\tfrac18\theta t-C_*t^2\ge E-\tfrac14\theta t,
\]
and the min--max principle gives $\lambda_{n+1}(A-tB,k)\ge E-\frac14\theta t$. If $N_j=1$, then $\lambda_{n+1}(A,k)>q_j>E$ on $Q_j$, and \cref{lem:bands}\ref{it:b-d} gives $\lambda_{n+1}(A-tB,k)>E$ for small $t$.

Third, away from the cubes nothing changes much. On the compact set $\overline{Y^*}\setminus\bigcup_jQ_j^\circ$, which is disjoint from $K$, we have $\lambda_n(A,k)\ge E+\delta_0$ for some $\delta_0>0$, and \cref{lem:bands}\ref{it:b-d} gives $\lambda_{n+1}(A-tB,k)\ge\lambda_n(A-tB,k)>E$ for small $t$.

Combining the three observations with \eqref{eq:drop}, for all sufficiently small $t>0$,
\[
\min_k\lambda_{n+1}(A-tB,k)\ge E-\tfrac14\theta t>E-\tfrac34\theta t\ge\min_k\lambda_n(A-tB,k).
\]
Finally, since $B\ge0$, the min--max principle gives $\lambda_{n-1}(A-tB,k)\le\lambda_{n-1}(A,k)\le a$, whereas $\min_k\lambda_n(A-tB,k)\to E>a$ as $t\to0$ by \cref{lem:bands}\ref{it:b-d}. Hence for small $t>0$ the coefficient $A-tB$ has a bounded gap between $\lambda_m$ and $\lambda_{m+1}$, and its upper edge is simple.

\emph{The lower edge.} If $m=1$ there is nothing to prove. Otherwise put $n=m$ and $E=a>0$ (positive by \cref{lem:bands}\ref{it:b-b}), let $K$ be the set of maximizers of $\lambda_m$, and at $k_c\in K$ use the cluster of eigenvalues equal to $a$, namely $\lambda_{m-N+1},\dots,\lambda_m$. Now $\Lambda^{(j)}(k)\le aI$. Steps~1--3, carried out for this cluster, produce a point $x_0$, a coordinate $l$ and a perturbation $B_-=b_r\,e_l\otimes e_l$, possibly different from $B_+$, and we use $+tB_-$. The same steps, with all inequalities reversed and the min--max principle replaced by the max--min principle, show that $\max_k\lambda_m(A+tB_-,k)\ge a+\frac34\theta t$ while $\max_k\lambda_{m-1}(A+tB_-,k)\le a+\frac14\theta t$, and that the gap persists because $\lambda_{m+1}(A+tB_-,k)\ge\lambda_{m+1}(A,k)\ge b$.
\end{proof}

\subsection{Genericity}

For rational numbers $0<p<q$ let $\cV_{p,q}$ be the set of $A\in\E$ such that $\lambda_n(A,k)\notin[p,q]$ for all $n$ and $k$.

\begin{lemma}\label{lem:Vpq}
Let $A\in\cV_{p,q}$. There is $m=m(A)\ge1$ with $\lambda_m(A,k)<p$ and $\lambda_{m+1}(A,k)>q$ for all $k$, so that $(a,b)=(\max\lambda_m(A,\cdot),\min\lambda_{m+1}(A,\cdot))$ is a bounded spectral gap containing $[p,q]$. The set $\cV_{p,q}$ is open in $\E$, and $m$ is locally constant on it.
\end{lemma}

\begin{proof}
For each $n$ the set $\{k:\lambda_n(A,k)<p\}$ coincides with $\{k:\lambda_n(A,k)\le q\}$, so it is open and closed in $\R^d$, hence empty or everything. The number $m$ of indices for which it is everything is finite, because it is bounded by the number of eigenvalues of $L_A(0)$ below $p$, and positive, because $\lambda_1(A,0)=0$. Since the band functions are periodic and continuous, $\max_k\lambda_m(A,k)<p$ and $\min_k\lambda_{m+1}(A,k)>q$. By \cref{lem:bands}\ref{it:b-d} these strict inequalities persist for $A'$ close to $A$, and then $\lambda_j(A',k)\le\lambda_m(A',k)<p$ for $j\le m$ and $\lambda_j(A',k)\ge\lambda_{m+1}(A',k)>q$ for $j>m$.
\end{proof}

Let $\cS_{p,q}\subset\cV_{p,q}$ be the set of coefficients for which both edges of the gap of \cref{lem:Vpq} are simple.

\begin{proposition}\label{prop:simple-generic}
The set $\cS_{p,q}$ is open in $\E$ and dense in $\cV_{p,q}$. Consequently the set $\cG_1$ of $A\in\E$ such that every edge of every bounded spectral gap of $A$ is simple contains a dense $G_\delta$ subset of $\E$.
\end{proposition}

\begin{proof}
On $\cV_{p,q}$ the index $m$ is locally constant, and simplicity of the edges means $\min_k\lambda_{m+2}>\min_k\lambda_{m+1}$ and, if $m\ge2$, $\max_k\lambda_{m-1}<\max_k\lambda_m$. These are strict inequalities between functions of $A$ that are continuous by \cref{lem:bands}\ref{it:b-d}, so $\cS_{p,q}$ is open. Given $A\in\cV_{p,q}$ and a neighbourhood of $A$, \cref{thm:split} first makes the upper edge simple by a perturbation within the neighbourhood and within $\cV_{p,q}$; since simplicity of the upper edge is an open condition, a second, smaller perturbation then makes the lower edge simple as well. This proves density. Every bounded gap $(a,b)$ of $A$ contains an interval $[p,q]$ with rational $0<p<q$, and then $A\in\cV_{p,q}$ with $(a,b)$ the gap of \cref{lem:Vpq}. Hence $\cG_1$ contains the set of \cref{lem:baire} for the countable family $(\cV_{p,q},\cS_{p,q})$.
\end{proof}

\section{Time-reversal-invariant quasimomenta}\label{sec:TR}

At a point $k_*\in\TTR$ every band that is simple at $k_*$ has a critical point, for every coefficient, because band functions are even and $-k_*\equiv k_*$ modulo $2\pi\Z^d$. The location of the critical point therefore does not move, and only two things can go wrong: the eigenvalue at $k_*$ may be multiple, and the Hessian may be singular. Both defects are expressed by analytic conditions in a single real parameter once the coefficient is restricted to a segment. We choose the segment so that its endpoint is a coefficient for which no defect occurs; the defects then occur only at isolated points of the segment, and in particular not at small positive parameters.

Throughout this section, $\TTR=\{k\in\R^d:2k\in2\pi\Z^d\}/2\pi\Z^d$, and we identify its elements with points of $\{0,\pi\}^d$. For $N\ge1$ let $\cT_N$ be the set of $A\in\E$ such that, for every $k_*\in\TTR$,
\[
\lambda_1(A,k_*)<\lambda_2(A,k_*)<\cdots<\lambda_{N+1}(A,k_*)\quad\text{and}\quad\det D_k^2\lambda_n(A,k_*)\ne0\ \ (1\le n\le N).
\]
The Hessians are well defined because the eigenvalues in question are simple, so that \cref{lem:simple} applies.

\subsection{A separable reference coefficient}

The reference coefficient is a diagonal matrix whose entries depend on one variable each. Its fiber operators are sums of one-dimensional operators acting in different variables, and the needed facts reduce to the one-dimensional theory, where the Bloch condition is expressed by the discriminant. For a positive $a\in C^\infty(\R/\Z)$ and $\kappa\in\R$ let $\ell_a(\kappa)=-(\partial_x+i\kappa)a(\partial_x+i\kappa)$ act in $L^2(\R/\Z)$; this is the case $d=1$ of the operators of \cref{sec:prelim}, and we write $\mu_1(a,\kappa)\le\mu_2(a,\kappa)\le\cdots$ for its eigenvalues.

\begin{lemma}\label{lem:1D}
Let $a\in C^\infty(\R/\Z)$ be positive.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:1d-a} The spectra of $\ell_a(0)$ and $\ell_a(\pi)$ are disjoint.
\item\label{it:1d-b} If $\kappa_*\in\{0,\pi\}$ and $\mu_j(a,\kappa_*)$ is a simple eigenvalue of $\ell_a(\kappa_*)$, then $\frac{\dd^2}{\dd\kappa^2}\mu_j(a,\kappa)\big|_{\kappa=\kappa_*}\ne0$.
\item\label{it:1d-c} For every $\Lambda>0$ there are $P\in\N$ and $\eps_0>0$ such that, for $0<\eps<\eps_0$ and $a=1+\eps\sum_{p=1}^P\cos(2\pi px)$, we have $\frac12\le a\le\frac32$ and all eigenvalues of $\ell_a(0)$ and of $\ell_a(\pi)$ in $[0,\Lambda]$ are simple.
\end{enumerate}
\end{lemma}

\begin{proof}
For $E\in\C$ let $\Phi(x,E)$ be the fundamental matrix of the system $y'=a^{-1}p$, $p'=-Ey$, with $\Phi(0,E)=I$, and let $\Delta(E)=\tr\Phi(1,E)$. The entries of $\Phi(1,E)$ are entire functions of $E$, and $\det\Phi(1,E)=1$ because the coefficient matrix of the system has trace zero. A function $u\in H^1(\R/\Z)$ satisfies $\ell_a(\kappa)u=Eu$ if and only if $\psi=e^{i\kappa x}u$ solves $-(a\psi')'=E\psi$ with $\psi(x+1)=e^{i\kappa}\psi(x)$, that is, if and only if $(\psi(0),a\psi'(0))$ is an eigenvector of $\Phi(1,E)$ for the eigenvalue $e^{i\kappa}$. Since the eigenvalues $\rho,\rho^{-1}$ of $\Phi(1,E)$ satisfy $\rho+\rho^{-1}=\Delta(E)$, the number $E$ is an eigenvalue of $\ell_a(\kappa)$ if and only if $\Delta(E)=2\cos\kappa$.

\ref{it:1d-a} At $\kappa=0$ this condition reads $\Delta(E)=2$, and at $\kappa=\pi$ it reads $\Delta(E)=-2$.

\ref{it:1d-b} By \cref{lem:simple} the eigenvalue extends to a real-analytic function $\mu(\kappa)$ near $\kappa_*$, and $\Delta(\mu(\kappa))=2\cos\kappa$ there. The function $\mu$ is even about $\kappa_*$ by \cref{lem:bands}\ref{it:b-a}, so $\mu'(\kappa_*)=0$. Differentiating twice at $\kappa_*$ gives $\Delta'(\mu(\kappa_*))\mu''(\kappa_*)=-2\cos\kappa_*=\mp2\ne0$, so $\mu''(\kappa_*)\ne0$.

\ref{it:1d-c} For $a=1$ the functions $e^{2\pi imx}$, $m\in\Z$, are eigenfunctions of $\ell_1(\kappa)$ with eigenvalues $(2\pi m+\kappa)^2$. At $\kappa_*\in\{0,\pi\}$ the eigenvalue $0$ of $\ell_1(0)$ is simple, and every other eigenvalue has multiplicity two: it equals $q^2$ with $q=2\pi m+\kappa_*>0$, and the partner of $m$ is $-m-\kappa_*/\pi$. Choose $P\ge\sqrt{\Lambda+1}/\pi$ and put $b=\sum_{p=1}^P\cos(2\pi px)$, so that $\int_0^1b=0$ and $\int_0^1b(x)e^{-2\pi ip_0x}\dd x=\frac12$ for $1\le p_0\le P$. Fix a double eigenvalue $q^2\le\Lambda+1$ of $\ell_1(\kappa_*)$ and apply \cref{lem:cluster}\ref{it:cl-b} (with $d=1$, $A=1$, $B=b$) to the cluster formed by it, with the orthonormal basis $\varphi_1=e^{i(q-\kappa_*)x}$, $\varphi_2=e^{-i(q+\kappa_*)x}$ at $\kappa_*$. Since $(\partial_x+i\kappa_*)\varphi_1=iq\varphi_1$ and $(\partial_x+i\kappa_*)\varphi_2=-iq\varphi_2$,
\[
C(\kappa_*)=\begin{pmatrix}q^2\int b&-q^2\hat b\\-q^2\overline{\hat b}&q^2\int b\end{pmatrix}=-\frac{q^2}2\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad\hat b=\int_0^1b(x)e^{-2iqx}\dd x=\tfrac12,
\]
because $2q=2\pi p_0$ with $p_0=2m+\kappa_*/\pi\in\{1,\dots,P\}$. The two eigenvalues of $q^2I+\eps C(\kappa_*)+O(\eps^2)$ differ by at least $\eps q^2-O(\eps^2)$, so the double eigenvalue splits for small $\eps>0$. Simple eigenvalues of $\ell_1(\kappa_*)$ remain simple and separated from the others for small $\eps$, and no eigenvalue above $\Lambda+1$ can move below $\Lambda$, by \cref{lem:bands}\ref{it:b-d}. Since only finitely many eigenvalues of $\ell_1(0)$ and $\ell_1(\pi)$ lie below $\Lambda+1$, the claim follows for small $\eps$; the bounds $\frac12\le a\le\frac32$ hold once $\eps P\le\frac12$.
\end{proof}

\begin{lemma}\label{lem:reference}
For every $\Lambda>0$ there is $A_*\in\E\cap C^\infty(\T;\SymR)$ with $\frac12I\le A_*\le3I$ such that, for every $k_*\in\TTR$, every eigenvalue of $L_{A_*}(k_*)$ in $[0,\Lambda]$ is simple, and the Hessian at $k_*$ of the band through it is invertible.
\end{lemma}

\begin{proof}
Let $a$ be given by \cref{lem:1D}\ref{it:1d-c} with $\Lambda$ replaced by $2\Lambda$, and for $c\in[1,2]^d$ let $A_c=\diag(c_1a(x_1),\dots,c_da(x_d))$, so that $\frac12I\le A_c\le3I$. The fiber operator splits as $L_{A_c}(k)=\sum_jc_j\ell_a^{(j)}(k_j)$, where $\ell_a^{(j)}(k_j)$ acts in the variable $x_j$. If $(e_i(\kappa;\cdot))_i$ is an orthonormal eigenbasis of $\ell_a(\kappa)$ with eigenvalues $\mu_i(\kappa)=\mu_i(a,\kappa)$, then the products $\prod_je_{n_j}(k_j;x_j)$, $n\in\N^d$, form an orthonormal basis of $L^2(\T)$ consisting of eigenfunctions of $L_{A_c}(k)$, with eigenvalues $\sum_jc_j\mu_{n_j}(k_j)$. Hence the multiplicity of an eigenvalue $E$ of $L_{A_c}(k)$ is the number of $n\in\N^d$ with $\sum_jc_j\mu_{n_j}(k_j)=E$.

Fix $k_*\in\{0,\pi\}^d$. If $\sum_jc_j\mu_{n_j}(k_{*,j})\le\Lambda$, then $\mu_{n_j}(k_{*,j})\le\Lambda$ for each $j$, since $c_j\ge1$ and $\mu\ge0$. Consider two distinct multi-indices $n\ne n'$ with this property. For some $j$ we have $n_j\ne n_j'$, and then $\mu_{n_j}(k_{*,j})\ne\mu_{n'_j}(k_{*,j})$ by the simplicity in \cref{lem:1D}\ref{it:1d-c}. Hence the set of $c$ with $\sum_jc_j(\mu_{n_j}(k_{*,j})-\mu_{n'_j}(k_{*,j}))=0$ is a proper hyperplane. There are finitely many such pairs and finitely many $k_*$, so we may choose $c\in[1,2]^d$ outside all these hyperplanes, and put $A_*=A_c$. Then every eigenvalue $E=\sum_jc_j\mu_{n_j}(k_{*,j})\le\Lambda$ of $L_{A_*}(k_*)$ is simple. In particular each $\mu_{n_j}(\cdot)$ is simple at $k_{*,j}$, and for $k$ near $k_*$ the band through $E$ is $\sum_jc_j\mu_{n_j}(k_j)$, with the analytic one-dimensional branches. Its Hessian at $k_*$ is $\diag(c_j\mu_{n_j}''(k_{*,j}))$, which is invertible by \cref{lem:1D}\ref{it:1d-b}.
\end{proof}

\subsection{Meromorphic continuation of the Hessian}

Along a segment of coefficients the eigenvalues at a fixed quasimomentum admit a real-analytic labelling in the parameter, by the theorem of Rellich and Kato; the ordered eigenvalues themselves need not be analytic through crossings. The band Hessian is a priori defined only where the eigenvalue is simple; the next lemma shows that it extends meromorphically through crossings. Following eigenbranches analytically to a parameter at which a coincidence is impossible is a familiar strategy; compare Hillairet and Judge \cite{HJ07,HJ11,HJ24} and, for bounded periodic tensors, Fu and Huang \cite{FH26}. Here the quasimomentum is fixed, which is what allows the continuation along a whole segment.

\begin{lemma}\label{lem:Hmero}
Let $A_0,A_1\in\E$, $A_t=(1-t)A_0+tA_1$, and let $I\subset\R$ be an open interval such that $A_t\ge\alpha I$ for $t\in I$ and some $\alpha>0$. Fix $k_*\in\TTR$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:hm-a} There are real-analytic functions $\mu_j:I\to[0,\infty)$ and $\phi_j:I\to H^1$, $j\in\N$, such that for every $t\in I$ the numbers $\mu_j(t)$ are the eigenvalues of $L_{A_t}(k_*)$ repeated according to multiplicity and $(\phi_j(t))_j$ is an orthonormal basis of corresponding eigenfunctions. Moreover $\abs{\mu_j'(t)}\le C\mu_j(t)$ with $C=\norm{A_1-A_0}/\alpha$.
\item\label{it:hm-b} Let $j\in\N$ and let $F\subset I$ be a closed discrete set such that $\mu_j(t)$ is a simple eigenvalue of $L_{A_t}(k_*)$ for $t\in I\setminus F$. For such $t$ let $H_j(t)$ be the Hessian at $k_*$ of the band through $\mu_j(t)$. Then the function $t\mapsto\det H_j(t)$ on $I\setminus F$ extends to a meromorphic function on a complex neighbourhood of $I$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:hm-a} For $t$ in a complex neighbourhood of $I$ the forms $a_{A_t,k_*}$ form a holomorphic family of type (a) in the sense of Kato, with the common domain $H^1$, by \cref{lem:coercive}; the associated operators form a self-adjoint holomorphic family of type (B) with compact resolvent \cite[Theorem~VII.4.2]{Kat95}. Kato's theorem \cite[Theorem~VII.3.9 and Remark~VII.4.22]{Kat95} gives eigenvalues $\mu_j$ and orthonormal eigenfunctions $\phi_j$ that are real-analytic with values in $H$. They are also real-analytic with values in $H^1$. Indeed, locally in $t$ we may choose $M>0$ as in \cref{lem:coercive}, so that $t\mapsto(L_{A_t}(k_*)+M)^{-1}\in B(H,H^1)$ is holomorphic by \cref{lem:resolvent}\ref{it:res-a}. Since
\[
\phi_j(t)=(\mu_j(t)+M)(L_{A_t}(k_*)+M)^{-1}\phi_j(t),
\]
the right-hand side is a product of real-analytic maps, so $\phi_j$ is real-analytic in $H^1$. This justifies differentiating the form below. Differentiating $\mu_j=a_{A_t,k_*}[\phi_j,\phi_j]$ and using $\Re\ip{\phi_j'}{\phi_j}=0$ and the eigenvalue equation gives $\mu_j'=a_{A_1-A_0,k_*}[\phi_j,\phi_j]$, whence $\abs{\mu_j'}\le\norm{A_1-A_0}\norm{D_{k_*}\phi_j}^2\le C\mu_j$.

\ref{it:hm-b} Fix $t_0\in I$, let $m$ be the multiplicity of $\mu_j(t_0)$, and let $\Gamma$ be a circle around $\mu_j(t_0)$ enclosing no other eigenvalue of $L_{A_{t_0}}(k_*)$. By \cref{lem:resolvent}, $P(t,k)=P_\Gamma(A_t,k)$ is holomorphic for $(t,k)$ in a complex neighbourhood $\mathcal K$ of $(t_0,k_*)$ and has rank $m$. Fix a basis $e_1,\dots,e_m$ of $\Ran P(t_0,k_*)$ and put $w_i=P(t,k)e_i$; shrinking $\mathcal K$, the matrix $\Gamma_{li}=\ip{w_i}{e_l}$ is invertible, so the $w_i$ form a basis of $\Ran P(t,k)$. Since this space is invariant, $L_{A_t}(k)w_i=\sum_lM_{li}w_l$ for a unique matrix $M(t,k)$, namely $M=\Gamma^{-1}K$ with $K_{li}=a_{A_t,k}[w_i,e_l]$; thus $M$ is holomorphic on $\mathcal K$, and its eigenvalues, with algebraic multiplicity, are the eigenvalues of $L_{A_t}(k)$ inside $\Gamma$. Let $p(t,k,z)=\det(zI-M(t,k))$.

Let $t$ be real and close to $t_0$ with $t\notin F$. Then $\mu_j(t)$ is a simple root of $p(t,k_*,\cdot)$, and the band through it near $k_*$ is the simple root $\lambda(k)$ of $p(t,k,\cdot)$ near $\mu_j(t)$. Differentiating $p(t,k,\lambda(k))=0$ twice at $k_*$ and using $\nabla\lambda(k_*)=0$, which holds because the band is even about $k_*$, we obtain
\[
H_j(t)_{ab}=-\frac{\partial_{k_a}\partial_{k_b}p(t,k_*,\mu_j(t))}{\partial_zp(t,k_*,\mu_j(t))}.
\]
The numerator and the denominator are real-analytic functions of $t$ near $t_0$, and the denominator does not vanish identically, since it is nonzero for $t\notin F$. Hence $\det H_j$ coincides near $t_0$, off $F$, with a quotient of analytic functions. Since $t_0\in I$ was arbitrary and $\det H_j$ is real-analytic on $I\setminus F$, these local quotients define a meromorphic function on a complex neighbourhood of $I$.
\end{proof}

\subsection{Genericity at time-reversal-invariant points}

\begin{proposition}\label{prop:TR}
For every $N\ge1$ the set $\cT_N$ is open and dense in $\E$. Consequently $\cG_2=\bigcap_N\cT_N$ is a dense $G_\delta$ subset of $\E$, and for $A\in\cG_2$ and $k_*\in\TTR$ every eigenvalue of $L_A(k_*)$ is simple and every band has an invertible Hessian at $k_*$.
\end{proposition}

\begin{proof}
\emph{Openness.} The conditions defining $\cT_N$ are finitely many strict inequalities between eigenvalues, which are continuous in $A$ by \cref{lem:bands}, and the nonvanishing of finitely many Hessian determinants, which are continuous in $A$ by \cref{lem:simple}\ref{it:s-a},\ref{it:s-c} and the Cauchy estimates.

\emph{Density: the segment.} Let $A_0\in\E$, and put $\alpha_0=\alpha_{A_0}$, $\beta_0=\norm{A_0}$, $\alpha=\frac12\min\{\alpha_0,\frac12\}$ and $C=(\beta_0+3)/\alpha$. Whatever reference coefficient $A_*$ with $\frac12I\le A_*\le3I$ we choose below, the segment $A_t=(1-t)A_0+tA_*$ satisfies $A_t\ge\alpha I$ for $t$ in the interval $I=(-\delta,1+\delta)$, $\delta=\alpha/(4(\beta_0+3))$, and $\norm{A_*-A_0}\le\beta_0+3$. The constants $\alpha$, $\delta$ and $C$ therefore do not depend on $A_*$, which is what allows us to choose $A_*$ adapted to an energy level that depends on $C$. Let
\[
\Lambda_N=\max_{k_*\in\TTR}\lambda_{N+1}(A_0,k_*),\qquad\Lambda=e^{4C}(\Lambda_N+1),
\]
and let $A_*$ be the reference coefficient of \cref{lem:reference} for this $\Lambda$.

\emph{Density: simplicity along the segment.} Fix $k_*\in\TTR$ and let $\mu_j,\phi_j$ be as in \cref{lem:Hmero}\ref{it:hm-a}. By the differential inequality, $e^{-C\abs{t-t'}}\mu_j(t')\le\mu_j(t)\le e^{C\abs{t-t'}}\mu_j(t')$ for $t,t'\in I$. Let $S_0=\{j:\mu_j(0)\le\Lambda_N\}$ and $S_1=\{j:\mu_j(0)\le e^{3C}\Lambda_N\}$; both are finite, and $S_0$ has at least $N+1$ elements. Note that $\abs t\le\frac32$ on $I$. If $j\in S_0$, $t\in I$ and $\mu_i(t)=\mu_j(t)$, then $\mu_i(0)\le e^{C\abs t}\mu_j(t)\le e^{2C\abs t}\mu_j(0)\le e^{3C}\Lambda_N$, so $i\in S_1$. For distinct $i,j\in S_1$ the values $\mu_i(1),\mu_j(1)$ are eigenvalues of $L_{A_*}(k_*)$ in $[0,e^{4C}\Lambda_N]\subset[0,\Lambda]$, hence simple, so $\mu_i(1)\ne\mu_j(1)$; the analytic function $\mu_i-\mu_j$ is then not identically zero, and its zeros form a closed discrete subset of $I$. Let $F\subset I$ be the union of these zero sets over all pairs of distinct indices in $S_1$; it is closed and discrete, and $1\notin F$. By what was just shown, for $j\in S_0$ and $t\in I\setminus F$ the eigenvalue $\mu_j(t)$ of $L_{A_t}(k_*)$ is simple. Put $F_1=F\cap[0,1]$, a finite set.

\emph{Density: Hessians along the segment.} For $j\in S_0$, \cref{lem:Hmero}\ref{it:hm-b} applies with this set $F$ and shows that $\det H_j$ extends meromorphically to a neighbourhood of $I$. At $t=1$ the eigenvalue $\mu_j(1)\le e^C\Lambda_N\le\Lambda$ is simple and the band through it has an invertible Hessian, by the choice of $A_*$. Hence the meromorphic extension is not identically zero, and its zeros and poles in $[0,1]$ form a finite set. Let $F_2$ be the union of these sets over all $j\in S_0$, and let $F_1$ and $F_2$ also include the corresponding sets for all $2^d$ points $k_*$.

\emph{Density: conclusion.} Let $\nu=\min\{\mu_i(0):i\notin S_0\}>\Lambda_N$, minimized also over $k_*$. For $0<t<\frac1{2C}\log(\nu/\Lambda_N)$ the branches outside $S_0$ satisfy $\mu_i(t)\ge e^{-Ct}\nu>e^{Ct}\Lambda_N$, whereas at least $N+1$ branches in $S_0$ satisfy $\mu_j(t)\le e^{Ct}\Lambda_N$. Hence the eigenvalues $\lambda_1(A_t,k_*),\dots,\lambda_{N+1}(A_t,k_*)$ are values of branches in $S_0$. If in addition $t\notin F_1\cup F_2$, these eigenvalues are simple, hence distinct, and the Hessians of $\lambda_1,\dots,\lambda_N$ at $k_*$ are invertible. Therefore $A_t\in\cT_N$ for all sufficiently small $t>0$ outside a finite set, and $\norm{A_t-A_0}\le t(\beta_0+3)$. This proves density.

The last assertions follow from the Baire category theorem, since every eigenvalue of $L_A(k_*)$ is among $\lambda_1,\dots,\lambda_{N+1}$ for some $N$.
\end{proof}

\begin{remark}
At $k_*=0$ the first band needs no perturbation: its Hessian equals twice the homogenized matrix of $A$ and is positive definite for every $A\in\E$ \cite{CV97}. The argument above treats it together with the other bands.
\end{remark}

\section{Smoothing on a set of small measure}\label{sec:smoothing}

This section introduces the device that replaces unique continuation in the remaining arguments. Given $A_0\in\E$, we modify $A_0$ on a periodic open set $U$ which is connected and dense in $\R^d$ but has small measure, by setting the coefficient equal to the identity there. The modified coefficient has the unique continuation property (\cref{lem:UCPsmooth}), and its fiber operators are close to those of $A_0$ in the norm resolvent sense, uniformly along the segment joining the two coefficients (\cref{lem:stability,cor:persist}). The modification is not small in $L^\infty$; what makes it spectrally small is that it is supported on a set of small measure. From now on $d\ge2$.

\subsection{Connected dense open sets of small measure}

\begin{lemma}\label{lem:Ueps}
For every $\eps>0$ there is a $\Z^d$-invariant open set $U\subset\R^d$ which is connected and dense in $\R^d$ and satisfies $\abs{U\cap Y}<\eps$.
\end{lemma}

\begin{proof}
Let $(p_i)_{i\ge1}$ be a dense sequence in $Y$, and let $\Sigma_0$ be the union of the segments $[0,e_j]$, $1\le j\le d$, and $[0,p_i]$, $i\ge1$. The set $\Sigma=\bigcup_{\gamma\in\Z^d}(\gamma+\Sigma_0)$ is connected, since each translate is star-shaped about $\gamma$ and the segments $\gamma+[0,e_j]$ join $\gamma$ to $\gamma+e_j$; it is dense, since it contains $\gamma+p_i$ for all $\gamma$ and $i$. Enumerate the segments of $\Sigma_0$ as $s_1,s_2,\dots$; each has length at most $\sqrt d$. For $\rho>0$ the open $\rho$-neighbourhood $N_\rho(s)$ of a segment $s$ of length at most $\sqrt d$ has measure at most $c_d\rho^{d-1}(\sqrt d+2\rho)$, which tends to zero as $\rho\to0$ because $d\ge2$. Choose $\rho_l>0$ with $\sum_l\abs{N_{\rho_l}(s_l)}<\eps$, and put $U=\bigcup_{\gamma\in\Z^d}\bigcup_l(\gamma+N_{\rho_l}(s_l))$. Then $U$ is open, $\Z^d$-invariant and contains $\Sigma$, hence is dense. It is connected, being a union of connected sets each of which meets the connected set $\Sigma\subset U$. Finally, the image of $U$ in $\T$ is covered by the images of the sets $N_{\rho_l}(s_l)$, so $\abs{U\cap Y}<\eps$.
\end{proof}

For $A\in\E$ and a $\Z^d$-invariant measurable set $U$ we put
\begin{equation}\label{eq:AU}
A^U=\mathbf 1_UI+\mathbf 1_{\R^d\setminus U}A .
\end{equation}
Then $A^U\in\E$, with $\alpha_{A^U}\ge\min\{\alpha_A,1\}$ and $\norm{A^U}\le\max\{\norm A,1\}$.

\subsection{Unique continuation for the smoothed coefficient}

\begin{lemma}\label{lem:UCPsmooth}
Let $A\in L^\infty(\R^d;\SymR)$ be uniformly positive definite, let $U\subset\R^d$ be open, connected and dense, and suppose that $A=I$ almost everywhere on $U$. Let $\lambda\in\C$ and let $f\in H^1_{\mathrm{loc}}(\R^d;\C)$ be a weak solution of $-\operatorname{div}(A\nabla f)=\lambda f$ in $\R^d$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:uc-a} $f$ has a continuous representative;
\item\label{it:uc-b} $f$ is real-analytic on $U$, and $-\Delta f=\lambda f$ there;
\item\label{it:uc-c} if $f$ vanishes on a nonempty open set, then $f\equiv0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $\mu\in\C$ with $\mu^2=\lambda$ and put $F(x,y)=e^{\mu y}f(x)$ for $(x,y)\in\R^{d+1}$, and $\tilde A=\diag(A,1)$. Then $F\in H^1_{\mathrm{loc}}(\R^{d+1})$, and for $\varphi\in C_c^\infty(\R^{d+1})$, by the equation for $f$ at each fixed $y$ and an integration by parts in $y$,
\[
\int_{\R^{d+1}}\tilde A\nabla F\cdot\nabla\varphi=\int_\R e^{\mu y}\Big(\lambda\int_{\R^d}f\varphi\dd x\Big)\dd y-\mu^2\int_{\R^{d+1}}e^{\mu y}f\varphi=0 .
\]
Thus $F$ solves the homogeneous equation $\operatorname{div}(\tilde A\nabla F)=0$, whose coefficient is real, symmetric and uniformly positive definite. Its real and imaginary parts are weak solutions of the same equation, so by the De Giorgi--Nash theorem \cite[Theorem~8.24]{GT01} $F$ has a continuous representative $\tilde F$.

\ref{it:uc-a} Since $F(x,y)=e^{\mu y}f(x)$ for almost every $(x,y)$, Fubini's theorem shows that for almost every $x$ the continuous function $y\mapsto e^{-\mu y}\tilde F(x,y)$ equals $f(x)$ for almost every $y$, hence for every $y$. Therefore $f(x)=\tilde F(x,0)$ for almost every $x$, and $x\mapsto\tilde F(x,0)$ is continuous.

\ref{it:uc-b} On $U\times\R$ the coefficient $\tilde A$ is the identity, so $F$ is weakly harmonic there. By interior regularity \cite[Theorem~8.10]{GT01} it is smooth, hence harmonic, hence real-analytic \cite[\S2.4]{GT01}; the derivative estimates of \cite[Theorem~2.10]{GT01} also give this directly. Consequently $f=\tilde F(\cdot,0)$ is real-analytic on $U$ and satisfies $-\Delta f=\lambda f$ there.

\ref{it:uc-c} If $f=0$ on a nonempty open set $V$, then, since $U$ is dense, $V\cap U$ is a nonempty open subset of $U$ on which the real-analytic function $f$ vanishes. Since $U$ is connected, $f=0$ on $U$; since $U$ is dense and $f$ is continuous, $f\equiv0$.
\end{proof}

\subsection{Spectral stability under modifications of small support}

The following estimate is the reason why a modification of large size but small support changes the fiber operators only slightly. It is a quantitative form of a standard compactness fact: uniformly bounded and elliptic coefficients that converge in measure give convergent resolvents, compare the theory of $G$-convergence \cite{JKO94}, and on the torus the convergence holds in norm. Resolvent stability under perturbations of measurable principal coefficients in $L^p$ norms was proved by Barbatis \cite{Bar98}, for higher-order operators and under different hypotheses; here the perturbation is large in $L^\infty$ but supported on a set of small measure.

\begin{lemma}\label{lem:stability}
Let $\alpha,\beta,R,\eta>0$ and let $M$ be as in \cref{lem:coercive}. Let $A_0\in\XC$ with $A_0'\ge\alpha I$ and $\norm{A_0}\le\beta$, let $\mathcal K\subset\C^d$ be compact with $\abs{\Re k}\le R$ and $\abs{\Im k}\le\eta$ on $\mathcal K$, and write $R_A(k)=(L_A(k)+M)^{-1}$. For a $\Z^d$-invariant measurable set $U$ put
\[
\omega(U)=\sup_{k\in\mathcal K}\norm{\mathbf 1_UD_kR_{A_0}(k)}_{H\to H^d}.
\]
Then $\omega(U)\to0$ as $\abs{U\cap Y}\to0$. Moreover, there is $C$ such that for all $A=A_0+G+B'$ with $A'\ge\alpha I$, $\norm A\le\beta$, $G,B'\in\XC$ and $G=0$ outside $U$, and all $k\in\mathcal K$,
\begin{equation}\label{eq:resclose}
\norm{R_A(k)-R_{A_0}(k)}_{H\to H^1}\le C\big(\omega(U)\norm G+\norm{B'}\big).
\end{equation}
\end{lemma}

\begin{proof}
By \cref{lem:coercive} and the Lax--Milgram lemma, $\norm{R_A(k)}_{H^{-1}\to H^1}\le4/\alpha$. For $f\in H$ let $v=R_{A_0}(k)f$. The resolvent identity $R_A-R_{A_0}=-R_A(L_A-L_{A_0})R_{A_0}$ holds on $H$, and $(L_A-L_{A_0})v$ is the functional $\varphi\mapsto\int_Y(G+B')D_kv\cdot\overline{D_{\bar k}\varphi}$. Since $G$ vanishes outside $U$,
\[
\Big\lvert\int_YGD_kv\cdot\overline{D_{\bar k}\varphi}\Big\rvert\le\norm G\,\norm{\mathbf 1_UD_kv}\,(1+R+\eta)\norm\varphi_{H^1}\le(1+R+\eta)\norm G\,\omega(U)\norm f\norm\varphi_{H^1},
\]
while the term with $B'$ is bounded by $(1+R+\eta)^2\norm{B'}(4/\alpha)\norm f\norm\varphi_{H^1}$. This proves \eqref{eq:resclose}.

To show that $\omega(U)\to0$, note that $T(k)=D_kR_{A_0}(k)|_H:H\to H^d$ is compact, because $H\hookrightarrow H^{-1}$ is compact and $D_kR_{A_0}(k):H^{-1}\to H^d$ is bounded, and that $k\mapsto T(k)$ is continuous in norm. Hence $\mathcal S=\{T(k)f:k\in\mathcal K,\ \norm f\le1\}$ is relatively compact in $H^d$: given a sequence $T(k_i)f_i$, pass to a subsequence with $k_i\to k$; then $T(k_i)f_i-T(k)f_i\to0$, and $(T(k)f_i)$ has a convergent subsequence. A relatively compact subset of $L^2$ is uniformly square-integrable: for $\eps>0$ choose a finite $\eps$-net $g_1,\dots,g_p$ of $\mathcal S$ and $\delta>0$ such that $\norm{\mathbf 1_Ug_i}<\eps$ for all $i$ whenever $\abs{U\cap Y}<\delta$; then $\norm{\mathbf 1_Ug}<2\eps$ for all $g\in\mathcal S$. This means $\omega(U)\le2\eps$.
\end{proof}

We now state the consequence for simple eigenvalues in the form in which it will be used.

\begin{corollary}\label{cor:persist}
Let $A_0\in\E$, let $\Omega\subset\C^d$ be a bounded open set and $\Gamma\subset\C$ a circle such that, for every $k\in\overline\Omega$, $\Gamma\cap\spec L_{A_0}(k)=\emptyset$ and the only point of $\spec L_{A_0}(k)$ inside $\Gamma$ is an algebraically simple eigenvalue $\lambda_0(k)$. Let $\alpha,\beta>0$ with $\alpha_{A_0}\ge\alpha$ and $\norm{A_0}\le\beta$, let $\Omega'$ be open with $\overline{\Omega'}\subset\Omega$, and let $\eps>0$. There is $\delta>0$ with the following property. Let $U$ be $\Z^d$-invariant and measurable with $\abs{U\cap Y}<\delta$, and let $A=A_0+G+B'$ with $G,B'\in\XC$, $G=0$ outside $U$, $\norm{B'}<\delta$, $A'\ge\alpha I$ and $\norm A\le\beta$. Then for every $k\in\overline\Omega$ the circle $\Gamma$ avoids $\spec L_A(k)$ and encloses exactly one point of it, an algebraically simple eigenvalue $\lambda_A(k)$; the function $\lambda_A$ is holomorphic on $\Omega$, and
\[
\sup_{k\in\Omega'}\sum_{\abs\nu\le2}\abs{\partial_k^\nu\lambda_A(k)-\partial_k^\nu\lambda_0(k)}<\eps .
\]
If $A$ depends holomorphically on a parameter $w$ in an open subset of some $\C^m$, as a map into $\XC$, then $\lambda_{A(w)}(k)$ is holomorphic in $(w,k)$.
\end{corollary}

\begin{proof}
Choose $R,\eta$ with $\overline\Omega\subset\{\abs{\Re k}\le R,\abs{\Im k}\le\eta\}$ and let $M$ and $R_A(k)$ be as in \cref{lem:stability}, applied with $\mathcal K=\overline\Omega$. For $z\in\C$ the operator $K_A(k,z)=(z+M)R_A(k)|_H$ is compact on $H$, and $(L_A(k)-z)R_A(k)=I-K_A(k,z)$ on $H$. Hence $z\notin\spec L_A(k)$ if and only if $I-K_A(k,z)$ is invertible on $H$, and then $(L_A(k)-z)^{-1}=R_A(k)(I-K_A(k,z))^{-1}$ as maps $H\to H^1$. For $A=A_0$, $k\in\overline\Omega$ and $z\in\Gamma$ the inverse exists and is bounded uniformly, by continuity and compactness. Since $G=A-A_0-B'$, we have $\norm G\le2\beta+\delta$, and \cref{lem:stability} shows that $K_A$ is uniformly close to $K_{A_0}$ on $\overline\Omega\times\Gamma$ when $\abs{U\cap Y}$ and $\norm{B'}$ are small. Consequently $\Gamma$ avoids $\spec L_A(k)$, and the Riesz projections $P_A(k)=P_\Gamma(A,k)$ and the operators $Q_A(k)=-(2\pi i)^{-1}\oint_\Gamma z(L_A(k)-z)^{-1}\dd z$ are uniformly close to those for $A_0$ in $B(H,H^1)$. In particular $\norm{P_A(k)-P_{A_0}(k)}<1$, so $P_A(k)$ has rank one \cite[\S I.4.6]{Kat95}, and $\Gamma$ encloses exactly one eigenvalue, which is algebraically simple. Since $Q_A=\lambda_AP_A$ and $Q_{A_0}=\lambda_0P_{A_0}$ have rank at most one (they vanish when the eigenvalue is $0$), their difference has rank at most two, and $\abs{\lambda_A(k)-\lambda_0(k)}=\abs{\tr(Q_A-Q_{A_0})}\le2\norm{Q_A-Q_{A_0}}$ is uniformly small on $\overline\Omega$. By \cref{lem:simple}, $\lambda_A$ is holomorphic on $\Omega$, and jointly holomorphic in $(w,k)$ if $A$ depends holomorphically on $w$. The Cauchy estimates on polydisks centred in $\Omega'$ and contained in $\Omega$ bound the derivatives of order at most two of $\lambda_A-\lambda_0$ on $\Omega'$ by a constant times $\sup_\Omega\abs{\lambda_A-\lambda_0}$.
\end{proof}

We shall apply \cref{cor:persist} to the complexified segment joining $A_0$ to $A_0^U$. For $A_0\in\E$ put
\begin{equation}\label{eq:segment-constants}
\alpha=\tfrac12\min\{\alpha_{A_0},1\},\qquad\delta_0=\frac{\alpha}{\norm{A_0}+1},\qquad\beta=3(\norm{A_0}+1),
\end{equation}
and let $\mathcal P=\{t\in\C:-\delta_0<\Re t<1+\delta_0,\ \abs{\Im t}<1\}$, a convex open set containing $[0,1]$.

\begin{lemma}\label{lem:segment}
Let $A_0\in\E$, let $U$ be $\Z^d$-invariant and measurable, and put $A_t=A_0+t(A_0^U-A_0)$ for $t\in\mathcal P$. Then $A_t=A_0+G_t$ with $G_t=0$ outside $U$, $\norm{G_t}\le2(\norm{A_0}+1)$, $A_t'\ge\alpha I$ and $\norm{A_t}\le\beta$. For real $t\in[0,1]$, $A_t\in\E$.
\end{lemma}

\begin{proof}
The difference $A_0^U-A_0=\mathbf 1_U(I-A_0)$ vanishes outside $U$ and has norm at most $\norm{A_0}+1$, which gives the bounds on $G_t$ and $\norm{A_t}$. The real part of $A_t$ equals $A_0$ outside $U$ and $(1-\tau)A_0+\tau I$ on $U$, where $\tau=\Re t$. For $\tau\in[0,1]$ this is at least $\min\{\alpha_{A_0},1\}=2\alpha$; for $\tau\in(-\delta_0,0)$ it is at least $\alpha_{A_0}-\delta_0(\norm{A_0}+1)\ge\alpha$; and for $\tau\in(1,1+\delta_0)$ it is at least $1-\delta_0\norm{A_0}\ge\alpha$.
\end{proof}

\section{The transfer principle}\label{sec:transfer}

This section isolates the mechanism by which information obtained at the smoothed coefficients $A_0^U$ of \cref{sec:smoothing} is transferred back to an open set of coefficients. It is used twice: for the Morse property in \cref{sec:morse}, and for spectral unique continuation in \cref{sec:ucp}. In both cases one has to exclude a \emph{defect}, a property of a pair $(A,k)$ consisting of a coefficient and a complex quasimomentum, which is expressed by the vanishing of holomorphic functions and which varies continuously under modifications of small measure. The principle states that if such a defect cannot be removed by small perturbations of the coefficient, then it persists along the whole complexified segment from some coefficient $A_0$ to $A_0^U$, even after additional small perturbations. It thereby reduces each genericity statement to a statement about coefficients that equal the identity on a connected dense open set, where unique continuation and real-analyticity are available.

\subsection{Analytic defects}

Recall the open set $\mathfrak V\subset\XC\times\C^d$ of \cref{subsec:forms}.

\begin{definition}\label{def:defect}
An \emph{analytic defect} is a triple $(\mathcal D,Z,\varrho)$ consisting of an open set $\mathcal D\subset\mathfrak V$, a continuous function $\varrho:\mathcal D\to[0,\infty)$ and its zero set $Z=\varrho^{-1}(0)$, with the following two properties.
\begin{enumerate}[label=\textup{(D\arabic*)}]
\item\label{it:D1} \emph{Analyticity.} If $W\subset\C^m$ is open and $w\mapsto A(w)\in\XC$, $w\mapsto\kappa(w)\in\C^d$ are holomorphic on $W$ with $(A(w),\kappa(w))\in\mathcal D$ for all $w\in W$, then $\{w\in W:(A(w),\kappa(w))\in Z\}$ is a complex analytic subset of $W$.
\item\label{it:D2} \emph{Stability under modifications of small measure.} Let $A_0\in\E$, let $Q\subset\C^d$ be compact with $\{A_0\}\times Q\subset\mathcal D$, let $0<\alpha\le\alpha_{A_0}$ and $\beta\ge\norm{A_0}$, and let $\eps>0$. There is $\delta>0$ with the following property. If $U$ is $\Z^d$-invariant and measurable with $\abs{U\cap Y}<\delta$, and $A=A_0+G+B'$ with $G,B'\in\XC$, $G=0$ outside $U$, $\norm{B'}<\delta$, $A'\ge\alpha I$ and $\norm A\le\beta$, then $(A,k)\in\mathcal D$ and $\abs{\varrho(A,k)-\varrho(A_0,k)}<\eps$ for all $k\in Q$.
\end{enumerate}
\end{definition}

In particular, \ref{it:D2} implies ordinary continuity at a fixed coefficient. Indeed, given $A_0\in\E$, $Q$ and $\eps$, take $\alpha=\alpha_{A_0}/2$ and $\beta=\norm{A_0}+1$ in \ref{it:D2}, let $\delta$ be the number it provides, and take $U=\emptyset$, $G=0$. Every $A=A_0+B'$ with $\norm{B'}<\min\{\delta,\alpha_{A_0}/2,1\}$ then satisfies $A'\ge\alpha I$ and $\norm A\le\beta$, so $\varrho(A,k)\to\varrho(A_0,k)$ uniformly for $k\in Q$ as $A\to A_0$ in $\E$.

The defect relevant for the Morse property is the following; the one relevant for spectral unique continuation is introduced in \cref{lem:defect-ucp}.

\begin{lemma}\label{lem:defect-morse}
Let $\Gamma$ be a circle, and let $\mathcal D_\Gamma$ be the set of $(A,k)\in\mathfrak V$ such that $\Gamma$ avoids $\spec L_A(k)$ and $P_\Gamma(A,k)$ has rank one. Let $\lambda_\Gamma(A,k)$ be the eigenvalue inside $\Gamma$, $F_\Gamma=(\nabla_k\lambda_\Gamma,\det D_k^2\lambda_\Gamma)$ and $\varrho_\Gamma=\abs{F_\Gamma}$. Then $(\mathcal D_\Gamma,F_\Gamma^{-1}(0),\varrho_\Gamma)$ is an analytic defect.
\end{lemma}

\begin{proof}
The set $\mathcal D_\Gamma$ is open by \cref{lem:resolvent}, and $\lambda_\Gamma$ is holomorphic on it by \cref{lem:simple}; hence so are its $k$-derivatives and $F_\Gamma$, and $\varrho_\Gamma$ is continuous. If $(A(w),\kappa(w))$ is as in \ref{it:D1}, then $F_\Gamma(A(w),\kappa(w))$ is holomorphic in $w$, and its zero set is analytic. Property \ref{it:D2} follows from \cref{cor:persist}, applied with a bounded open set $\Omega\supset Q$ on whose closure the hypotheses hold for $A_0$, an open set $\Omega'$ with $Q\subset\Omega'$ and $\overline{\Omega'}\subset\Omega$, and a tolerance chosen, by uniform continuity of the determinant on bounded sets, so that closeness of derivatives up to order two on $\Omega'$ gives $\abs{F_\Gamma(A,k)-F_\Gamma(A_0,k)}<\eps$ on $Q$.
\end{proof}

\subsection{The transfer proposition}

The following proposition concerns the persistence of an existential statement. Suppose that every coefficient $A$ in a nonempty open set admits a quasimomentum $k$ at which an analytic defect occurs. Neither the defect nor the point $k$ is assumed to be the same for different coefficients; in particular, no continuous selection of defect points is assumed. The conclusion provides a single defect and a fixed complex slice on which the existence of a defect point persists throughout a prescribed family of deformations of the coefficient. The argument allows singular and positive-dimensional defect sets, and it does not require the defect point to be isolated in the full quasimomentum space.

\begin{proposition}\label{prop:transfer}
Let $\{(\mathcal D_\gamma,Z_\gamma,\varrho_\gamma)\}_{\gamma\in J}$ be a countable family of analytic defects, let $N\subset\C^d$ be open, and let $\cO\subset\E$ be a nonempty open set such that, for every $A\in\cO$, there are $\gamma\in J$ and $k_0\in N$ with $(A,k_0)\in Z_\gamma$. Then there are $\gamma\in J$, $A_0\in\cO$, a compact set $Q\subset N$, an open polydisk $D$ in a complex affine coordinate subspace of $\C^d$ with $\overline D$ contained in the interior of $Q$, and $\delta>0$, with the following property.

Let $\alpha,\beta,\mathcal P$ be associated with $A_0$ by \eqref{eq:segment-constants}, let $U$ be $\Z^d$-invariant and measurable with $\abs{U\cap Y}<\delta$, let $m\ge0$ and $B_1,\dots,B_m\in\X$ with $\norm{B_j}\le1$, and for $w=(t,s)$ in the connected open set $W=\mathcal P\times\{s\in\C^m:\max_j\abs{s_j}<\delta/(2\max\{m,1\})\}$ put
\[
A(w)=A_0+t\big(A_0^U-A_0\big)+\sum_{j=1}^ms_jB_j .
\]
When $m=0$ there are no $s$-variables, $W=\mathcal P$ and $A(w)=A_0+t(A_0^U-A_0)$. Then $(A(w),k)\in\mathcal D_\gamma$ for all $w\in W$ and $k\in Q$, and for every $w\in W$ there is $k\in D$ with $(A(w),k)\in Z_\gamma$.
\end{proposition}

In particular, taking $t=1$: every coefficient $A_0^U+\sum_js_jB_j$ with small $s$ has a defect point in $D$. The point of the proposition is that $U$ and the directions $B_j$ may be chosen after $A_0$, $D$ and $\delta$; in applications $U$ is a connected dense open set as in \cref{lem:Ueps}, and the $B_j$ depend on $A_0^U$.

The distinction between continuing a defect point and continuing its existence is already visible in the elementary analytic family $z^2=t$: every complex parameter $t$ admits a solution, but no holomorphic choice of solution exists in a neighbourhood of $t=0$. A separate difficulty concerns the projection of analytic sets. For example, the analytic subset
\[
\{(t,z)\in\C\times\Delta:\ z=t\},\qquad\Delta=\{z\in\C:\abs z<1\},
\]
of $\C\times\Delta$ projects onto $\Delta$, which is not an analytic subset of $\C$: solutions escape through the boundary of the domain in the $z$ variable. The uniform boundary separation established in Steps~3 and~4 of the proof prevents precisely this phenomenon.

\begin{proof}
The proof has three parts. A Baire category argument first produces a fixed polydisk $D$ and an open set of coefficients each of which has a defect point in $D$ and none on its boundary; the boundary condition is quantitative. Property \ref{it:D2} then propagates the boundary condition along the complexified family $A(w)$. Finally, Remmert's proper mapping theorem shows that the parameters with a defect point in $D$ form an analytic set, which contains a real open set and is therefore everything.

\emph{Step 1: countable data.} A \emph{datum} is a tuple $\theta=(\gamma,I,c,e,\rho,c_\theta)$ consisting of $\gamma\in J$, a subset $I\subset\{1,\dots,d\}$ with complement $I^c$, points $c\in(\Q+i\Q)^{I^c}$ and $e\in(\Q+i\Q)^I$, and rational numbers $\rho,c_\theta>0$. It defines the open polydisk $D_\theta=\{k\in\C^d:k_{I^c}=c,\ \max_{i\in I}\abs{k_i-e_i}<\rho\}$ in the complex affine subspace $\{k_{I^c}=c\}$, its closure $\overline D_\theta$, and its relative boundary $\partial D_\theta=\overline D_\theta\setminus D_\theta$; when $I=\emptyset$, $D_\theta$ is the point $c$ and $\partial D_\theta=\emptyset$. We consider only data with $\overline D_\theta\subset N$. There are countably many data. For such a datum let $\cO_\theta$ be the set of $A\in\cO$ with $\{A\}\times\overline D_\theta\subset\mathcal D_\gamma$ and $\varrho_\gamma(A,k)>c_\theta$ for $k\in\partial D_\theta$, and let
\[
\cC_\theta=\{A\in\cO_\theta:\ (A,k)\in Z_\gamma\text{ for some }k\in\overline D_\theta\}.
\]
By the boundary condition, such a point $k$ lies in $D_\theta$.

\emph{Step 2: the sets $\cC_\theta$ are locally closed and cover $\cO$.} The set $\cO_\theta$ is open: the first condition is open because $\mathcal D_\gamma$ is open and $\overline D_\theta$ is compact, and the second because $\varrho_\gamma(A,\cdot)$ depends continuously on $A$, uniformly on $\overline D_\theta$, by the remark after \cref{def:defect}. For the same reason $\cC_\theta$ is relatively closed in $\cO_\theta$, that is, $\cC_\theta=\cO_\theta\cap\overline{\cC_\theta}$.

Let $A\in\cO$, and choose $\gamma$ and $k_0\in N$ with $(A,k_0)\in Z_\gamma$. Since $\mathcal D_\gamma$ is open, there is a connected open neighbourhood $N_0\subset N$ of $k_0$ with $\{A\}\times N_0\subset\mathcal D_\gamma$, and by \ref{it:D1}, applied with $W=N_0$, $A(w)=A$ and $\kappa(w)=w$, the set $\Sigma=\{k\in N_0:(A,k)\in Z_\gamma\}$ is a complex analytic subset of $N_0$ containing $k_0$. Its regular points are dense in it \cite{Chi89}, \cite[Chapter~II, Theorem~(5.3)]{Dem}, so we may pick a regular point $p\in\Sigma$; near $p$, $\Sigma$ is a complex submanifold of some dimension $r\in\{0,\dots,d\}$. Completing a basis of the tangent space $T_p\Sigma$ by standard basis vectors, we find $I$ with $\abs I=d-r$ and $\C^I\oplus T_p\Sigma=\C^d$, where $\C^I$ denotes the span of the $e_i$, $i\in I$. The coordinate projection $k\mapsto k_{I^c}$ restricted to $\Sigma$ then has an injective differential at $p$ between spaces of equal dimension $r$, and by the inverse function theorem there are open sets $N'\subset\C^{I^c}$ and $N''\subset\C^I$ with $p\in N'\times N''\subset N_0$ and a holomorphic map $\phi:N'\to N''$ such that $\Sigma\cap(N'\times N'')$ is the graph of $\phi$. Choose $c\in(\Q+i\Q)^{I^c}\cap N'$, and then $e\in(\Q+i\Q)^I$ and a rational $\rho>0$ such that $\phi(c)$ lies in the polydisk $\{\max_{i\in I}\abs{k_i-e_i}<\rho\}$ and its closure lies in $N''$. Then $\overline D_\theta\subset N'\times N''$ and $\Sigma\cap\overline D_\theta=\{(c,\phi(c))\}\subset D_\theta$, so the continuous function $\varrho_\gamma(A,\cdot)$ is positive on the compact set $\partial D_\theta$. Choosing a rational $c_\theta>0$ below its minimum there (any $c_\theta$ if $I=\emptyset$), we obtain $A\in\cC_\theta$.

\emph{Step 3: a datum with interior.} By \cref{lem:locclosed}, applied in the Baire space $\E$, some $\cC_\theta$ has nonempty interior $\cV$. We fix this datum, write $\gamma$, $D=D_\theta$ and $c_\theta$, and fix $A_0\in\cV$. Since $\mathcal D_\gamma$ is open, there is a compact set $Q\subset N$ whose interior contains $\overline D$ and with $\{A_0\}\times Q\subset\mathcal D_\gamma$. Let $\alpha,\delta_0,\beta,\mathcal P$ be associated with $A_0$ by \eqref{eq:segment-constants}, and let $\delta>0$ be given by \ref{it:D2} for $A_0$, $Q$, the constants $\alpha/2$ and $\beta+1$, and $\eps=c_\theta/2$; we may assume $\delta\le\alpha/2$.

\emph{Step 4: the boundary condition along the family.} Let $U$, $m$, $B_j$, $W$ and $A(w)$ be as in the statement. For $w\in W$ the perturbation $B'=\sum_js_jB_j$ has norm less than $\delta/2\le\alpha/4$, and by \cref{lem:segment} the coefficient $A(w)=A_0+G_t+B'$ satisfies $G_t=0$ outside $U$, $A(w)'\ge\frac\alpha2I$ and $\norm{A(w)}\le\beta+1$. By \ref{it:D2}, $(A(w),k)\in\mathcal D_\gamma$ for $k\in Q$, and $\varrho_\gamma(A(w),k)>c_\theta-c_\theta/2>0$ for $k\in\partial D$, because $\varrho_\gamma(A_0,k)>c_\theta$ there.

\emph{Step 5: the projection of the defect set fills parameter space.} Identify the affine subspace $\{k_{I^c}=c\}$ with $\C^I$ and $D$ with an open polydisk $D_I\subset\C^I$. By \ref{it:D1}, applied on $W\times D_I$ with $A(w,\zeta)=A(w)$ and $\kappa(w,\zeta)=(c,\zeta)$, the set
\[
\mathcal Z=\{(w,\zeta)\in W\times D_I:\ (A(w),(c,\zeta))\in Z_\gamma\}
\]
is a complex analytic subset of $W\times D_I$. The projection $\pi(w,\zeta)=w$ is proper on $\mathcal Z$: for a compact $K_1\subset W$, the set $\pi^{-1}(K_1)$ is closed in the compact set $K_1\times\overline{D_I}$, because by Step~4 and the continuity of $\varrho_\gamma$ its limit points cannot lie over $\partial D$. By Remmert's proper mapping theorem \cite{Rem56}, see also \cite{GR84} and \cite[Chapter~II, Theorem~(8.8)]{Dem}, $\pi(\mathcal Z)$ is an analytic subset of $W$. On the other hand, there is $\tau>0$ such that $A(w)\in\cV$ for all real $w=(t,s)$ with $\abs t<\tau$ and $\max_j\abs{s_j}<\tau$, because $\norm{A(w)-A_0}\le\abs t(\norm{A_0}+1)+m\max_j\abs{s_j}$. For such $w$, since $\cV\subset\cC_\theta$, there is $k\in D$ with $(A(w),k)\in Z_\gamma$, which means $w\in\pi(\mathcal Z)$. Thus the analytic set $\pi(\mathcal Z)$ contains a nonempty open subset of $\R^{1+m}$. Near such a point it is the common zero set of finitely many holomorphic functions, each of which vanishes on an open subset of $\R^{1+m}$ and hence, all its derivatives vanishing there, on a neighbourhood in $\C^{1+m}$. So $\pi(\mathcal Z)$ has interior points, and an analytic subset of a connected open set with interior points is the whole set \cite{Chi89}. Therefore $\pi(\mathcal Z)=W$.
\end{proof}

\begin{remark}\label{rem:transfer-use}
The proposition is applied as follows. Suppose that a defect is to be shown generically absent, and that at every coefficient equal to the identity on a connected dense open set one has some control over it: either the defect is excluded outright, as for spectral unique continuation in \cref{sec:ucp}, or the band gradient is transversal in the coefficient at its zeros, as for degenerate critical points in \cref{sec:morse}. Transversality here means that, at a zero of the band gradient, the vectors $D_A\nabla_k\lambda[B]$, $B\in\X$, span $\C^d$ over $\C$, or equivalently that the complexified coefficient derivative $\XC\to\C^d$ is surjective. Surjectivity of the derivative of the larger map $(\nabla_k\lambda,\det D_k^2\lambda)$ is not needed, and it can fail when the Hessian has corank at least two. If the defect could not be removed on some open set $\cO$, \cref{prop:transfer} with $U$ as in \cref{lem:Ueps} would produce defect points at $A_0^U$, contradicting exclusion in the first case, and at $A_0^U+\sum_js_jB_j$ for all small $s$, contradicting transversality and Sard's theorem in the second. The single-orbit argument of \cref{sec:extremal} uses the same continuation along the segment from $A_0$ to $A_0^U$ in a simpler form, in which an identity between two holomorphic functions, rather than an analytic set, is continued.
\end{remark}

\section{Rigidity at the smoothed coefficient}\label{sec:rigidity}

In this section $A\in\E$ is a coefficient that equals the identity almost everywhere on a $\Z^d$-invariant open set $U\subset\R^d$ which is connected and dense; the coefficient $A_0^U$ of \cref{sec:smoothing} is the example we have in mind. We prove two rigidity statements for such coefficients. The first (\cref{prop:transversal}) says that at a critical point of a simple band, possibly at a complex quasimomentum, the derivatives of the band gradient with respect to the coefficient span all directions; it is the transversality property behind the Morse property. The second (\cref{prop:energy}) says that the energy tensor $\Re(\nabla\psi\otimes\overline{\nabla\psi})$ of a Bloch wave determines its quasimomentum up to sign; it is what separates critical values on different orbits. Statements of both kinds for Lipschitz coefficients, which have the unique continuation property everywhere, appear in \cite[Theorems~3.2--3.3, Lemma~3.5 and Proposition~6.2]{Tew26}; here they are needed only at a coefficient that equals the identity on $U$, and the proofs use the real-analyticity available there. Analytic persistence in \cref{sec:transfer} also requires the transversality statement at complex quasimomenta, which is new here: the pairing of opposite Bloch phases and the reduction in Case~II of \cref{prop:transversal} allow linearly dependent complex gradients.

Both proofs follow the same pattern. A hypothetical identity between gradients of Bloch waves is examined on $U$, where all functions involved are real-analytic and satisfy the Helmholtz equation $-\Delta f=\lambda f$ by \cref{lem:UCPsmooth}. Pointwise linear algebra, combined with the fact that gradient fields are curl-free, shows that the identity forces a linear relation between two Bloch waves on an open set. By unique continuation (\cref{lem:UCPsmooth}\ref{it:uc-c}) the relation holds on $\R^d$, and the Floquet conditions then determine the quasimomenta. Throughout, $d\ge2$, and for vectors $a,b\in\C^d$ we write $a\cdot b=\sum_ja_jb_j$ for the bilinear product, $a\otimes b$ for the matrix $ab^T$, $\Sym M=\frac12(M+M^T)$, and $a\wedge b=0$ to express that $a$ and $b$ are linearly dependent.

\subsection{Algebraic and analytic tools}

\begin{lemma}\label{lem:algebra}
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:al-a} If $a,b\in\C^d$, $b\ne0$ and $\Sym(a\otimes b)=0$, then $a=0$.
\item\label{it:al-b} Let $X,W\in\C^{d\times2}$ with $\rank X=2$, and let $J=\begin{pmatrix}0&1\\1&0\end{pmatrix}$. If $WJX^T+XJW^T=0$, then $W=X\diag(\sigma,-\sigma)$ for some $\sigma\in\C$.
\item\label{it:al-c} Let $X,Y\in\R^{d\times2}$ with $\rank X=2$. If $XX^T=YY^T$, then $Y=XQ$ for a unique $Q\in O(2)$, namely $Q=(X^TX)^{-1}X^TY$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:al-a} Choose $w\in\C^d$ with $b\cdot w=1$. Then $0=2\Sym(a\otimes b)w=a+(a\cdot w)b$, so $a=-(a\cdot w)b$, and then $0=2\Sym(a\otimes b)=-2(a\cdot w)b\otimes b$ forces $a\cdot w=0$, hence $a=0$.

\ref{it:al-b} Since $X^T:\C^d\to\C^2$ is surjective, the range of $WJX^T$ equals the range of $WJ$, which is the range of $W$. By hypothesis $WJX^T=-XJW^T$ has range in the range of $X$, so $W=XS$ for some $S\in\C^{2\times2}$. Substituting gives $X(SJ+JS^T)X^T=0$, and since $X$ is injective and $X^T$ is surjective, $SJ+JS^T=0$. Writing $S=(s_{ij})$, this matrix equals $\begin{pmatrix}2s_{12}&s_{11}+s_{22}\\s_{11}+s_{22}&2s_{21}\end{pmatrix}$, so $s_{12}=s_{21}=0$ and $s_{22}=-s_{11}$.

\ref{it:al-c} The ranges of $Y$ and $YY^T=XX^T$ coincide, so $Y=XQ$ with $Q=(X^TX)^{-1}X^TY$. Then $XX^T=XQQ^TX^T$, and as in \ref{it:al-b} this gives $QQ^T=I$.
\end{proof}

The next lemma expresses functional dependence. Let $\mathbb K\in\{\R,\C\}$; ``analytic'' means real-analytic if $\mathbb K=\R$ and holomorphic if $\mathbb K=\C$, and gradients are taken with respect to the $\mathbb K$-linear structure.

\begin{lemma}\label{lem:fdep}
Let $W\subset\mathbb K^d$ be open, let $f,g:W\to\mathbb K$ be analytic with $\nabla f\wedge\nabla g=0$ on $W$, and let $x_1\in W$ with $\nabla f(x_1)\ne0$. There are a connected open neighbourhood $V\subset W$ of $x_1$ such that $f(V)$ is open and connected, and an analytic function $G$ on $f(V)$, such that $g=G\circ f$ on $V$.
\end{lemma}

\begin{proof}
After a permutation of coordinates, $\partial_1f(x_1)\ne0$. By the inverse function theorem the map $\Phi(x)=(f(x),x_2,\dots,x_d)$ is an analytic diffeomorphism of a neighbourhood of $x_1$ onto a product $I_1\times I'$ of a connected open set $I_1\subset\mathbb K$ and a convex open set $I'\subset\mathbb K^{d-1}$; let $V$ be the preimage. Put $\tilde g=g\circ\Phi^{-1}$. By the chain rule $\nabla g=(\partial_{y_1}\tilde g)\nabla f+\sum_{j\ge2}(\partial_{y_j}\tilde g)e_j$, so $\nabla f\wedge\nabla g=0$ gives $\sum_{j\ge2}(\partial_{y_j}\tilde g)\,e_j\wedge\nabla f=0$. The coefficient of $e_1\wedge e_j$ in $e_j\wedge\nabla f$ is $-\partial_1f\ne0$, and no other $e_i\wedge\nabla f$ with $i\ge2$ contains $e_1\wedge e_j$; hence $\partial_{y_j}\tilde g=0$ for $j\ge2$. Since $I'$ is convex, $\tilde g(y)=G(y_1)$ with $G(y_1)=\tilde g(y_1,y')$ for any fixed $y'\in I'$, and $f(V)=I_1$.
\end{proof}

We also record two consequences of \cref{lem:UCPsmooth} that are used repeatedly. Let $\lambda\in\C\setminus\{0\}$ and let $f\in H^1_{\mathrm{loc}}(\R^d)$ be a weak solution of $-\operatorname{div}(A\nabla f)=\lambda f$. If $f$ is constant on a nonempty open subset $V$ of $U$, then $f\equiv0$: indeed $f$ satisfies $-\Delta f=\lambda f$ on $V$, so the constant is zero, and \cref{lem:UCPsmooth}\ref{it:uc-c} applies. In particular, if $f\not\equiv0$, then $\nabla f\not\equiv0$ on every nonempty open subset of $U$. Second, if $k\in\C^d$, $u\in H^1\setminus\{0\}$ and $\psi=e^{ik\cdot x}u$, then $\psi(x+\gamma)=e^{ik\cdot\gamma}\psi(x)$; we call $e^{ik\cdot\gamma}$ the \emph{Floquet multipliers} of $\psi$. Two nonzero functions with Floquet multipliers $e^{ik\cdot\gamma}$ and $e^{ik'\cdot\gamma}$ that are proportional must have equal multipliers, which means $k-k'\in2\pi\Z^d$.

\subsection{Transversality at critical points}

\begin{proposition}\label{prop:transversal}
Let $A\in\E$ with $A=I$ almost everywhere on a $\Z^d$-invariant, connected, dense open set $U\subset\R^d$. Let $k\in\C^d\setminus\pi\Z^d$, let $\lambda\ne0$ be an algebraically simple eigenvalue of $L_A(k)$, let $\lambda(\cdot,\cdot)$ be its holomorphic continuation from \cref{lem:simple}, and suppose that $\nabla_k\lambda(A,k)=0$. Then for every $\eta\in\C^d\setminus\{0\}$ there is $B\in\X$ with $D_A(\partial_\eta\lambda)(A,k)[B]\ne0$. Consequently, the vectors $D_A\nabla_k\lambda(A,k)[B]$, $B\in\X$, span $\C^d$ over $\C$.
\end{proposition}

\begin{proof}
We first derive the second statement from the first. If the complex span $R$ of the vectors $D_A\nabla_k\lambda(A,k)[B]$ were a proper subspace of $\C^d$, there would be $\eta\ne0$ with $\eta\cdot v=0$ for all $v\in R$, because the bilinear product is nondegenerate. Since $\eta\cdot D_A\nabla_k\lambda[B]=D_A(\partial_\eta\lambda)[B]$, this contradicts the first statement.

Suppose, to the contrary, that $\eta\ne0$ and $D_A(\partial_\eta\lambda)(A,k)[B]=0$ for every $B\in\X$; by complex linearity in $B$, also for every $B\in\XC$. Let $\psi_\pm$ and $h_\pm$ be as in \cref{lem:bloch}, and let $M=\nabla h_+\otimes\nabla\psi_-+\nabla\psi_+\otimes\nabla h_-$, which is periodic and locally integrable. By \eqref{eq:mixed}, $\int_YB:M=0$ for all $B\in\XC$; choosing $B=\mathbf 1_E(e_i\otimes e_j+e_j\otimes e_i)$ for measurable $E\subset Y$ shows that $\Sym M=0$ almost everywhere. Since $\partial_\eta\lambda=0$, \eqref{eq:heq} shows that $\psi_\pm$ and $h_\pm$ are weak solutions of $-\operatorname{div}(A\nabla f)=\lambda f$. By \cref{lem:UCPsmooth} they are continuous on $\R^d$, real-analytic on $U$, and satisfy $-\Delta f=\lambda f$ there; consequently $\Sym M=0$ holds at every point of $U$.

Two facts about the Floquet multipliers will close the argument in each case below. First, $\psi_+$ and $\psi_-$ are linearly independent: both are nonzero, and their multipliers $e^{ik\cdot\gamma}$ and $e^{-ik\cdot\gamma}$ would coincide only if $2k\in2\pi\Z^d$, which is excluded. Second, by \eqref{eq:hfloquet}, $h_+$ is not a combination $c_1\psi_++c_2\psi_-$: otherwise, comparing $h_+(x+\gamma)$ computed in two ways,
\[
c_2\big(e^{ik\cdot\gamma}-e^{-ik\cdot\gamma}\big)\psi_-+i(\eta\cdot\gamma)e^{ik\cdot\gamma}\psi_+=0\qquad(\gamma\in\Z^d),
\]
so the independence of $\psi_\pm$ gives $\eta\cdot\gamma=0$ for all $\gamma\in\Z^d$, that is, $\eta=0$. We now show that $\Sym M=0$ on $U$ forces such a combination on an open subset of $U$; by \cref{lem:UCPsmooth}\ref{it:uc-c}, applied to $h_+-c_1\psi_+-c_2\psi_-$, it then holds on $\R^d$, which is the desired contradiction. The analytic function $\nabla\psi_+\wedge\nabla\psi_-$ either vanishes identically on $U$ or not, and we treat the two cases separately.

\emph{Case I: $\nabla\psi_+\wedge\nabla\psi_-\not\equiv0$ on $U$.} Let $V\subset U$ be a nonempty connected open set on which $\nabla\psi_+$ and $\nabla\psi_-$ are linearly independent. On $V$ apply \cref{lem:algebra}\ref{it:al-b} with $X=(\nabla\psi_+,\nabla\psi_-)$ and $W=(\nabla h_+,\nabla h_-)$, for which $WJX^T+XJW^T=2\Sym M=0$. It gives a function $\sigma$ with
\[
\nabla h_+=\sigma\nabla\psi_+,\qquad\nabla h_-=-\sigma\nabla\psi_-\qquad\text{on }V,
\]
and $\sigma=\nabla h_+\cdot\overline{\nabla\psi_+}/\abs{\nabla\psi_+}^2$ is real-analytic. Since gradients are curl-free, taking the exterior derivative of both identities gives $\nabla\sigma\wedge\nabla\psi_+=0$ and $\nabla\sigma\wedge\nabla\psi_-=0$. Thus $\nabla\sigma$ is a multiple of each of two independent vectors, so $\nabla\sigma=0$ and $\sigma$ is constant on $V$. Then $h_+-\sigma\psi_+$ has zero gradient on $V$, hence is constant there, and it solves $-\operatorname{div}(A\nabla f)=\lambda f$; as recorded before the proposition, $h_+=\sigma\psi_+$ on $\R^d$. This is a combination of the excluded form.

\emph{Case II: $\nabla\psi_+\wedge\nabla\psi_-\equiv0$ on $U$.} Since $\psi_+\not\equiv0$, there is $x_1\in U$ with $\nabla\psi_+(x_1)\ne0$. The functions $\psi_\pm$, $h_\pm$ are real-analytic near $x_1$, so they extend to holomorphic functions on a connected open neighbourhood $\hat U\subset\C^d$ of $x_1$, and every identity between them that holds on $\hat U\cap\R^d$ holds on $\hat U$; in particular $\Delta f=-\lambda f$ for each of them, $\nabla\psi_+\wedge\nabla\psi_-=0$ and $\Sym M=0$ on $\hat U$. By \cref{lem:fdep} with $\mathbb K=\C$, after shrinking $\hat U$, there is a holomorphic function $F$ on the connected open set $\Delta_1=\psi_+(\hat U)\subset\C$ with $\psi_-=F(\psi_+)$ on $\hat U$, and $\nabla\psi_+\ne0$ on $\hat U$. The chain rule gives, on $\hat U$,
\begin{equation}\label{eq:Feq}
\nabla\psi_-=F'(\psi_+)\nabla\psi_+,\qquad F''(\psi_+)\,g=\lambda\big(\psi_+F'(\psi_+)-F(\psi_+)\big),\quad g:=\nabla\psi_+\cdot\nabla\psi_+,
\end{equation}
where the second identity is $\Delta\psi_-=-\lambda\psi_-$ written out with $\Delta\psi_+=-\lambda\psi_+$.

Suppose first that $F''\equiv0$ on $\Delta_1$, so that $\psi_-=\mu\psi_++\nu$ on $\hat U$. Applying $\Delta$ gives $\lambda\nu=0$, so $\nu=0$ and $\psi_-=\mu\psi_+$ on $\hat U\cap\R^d$. By \cref{lem:UCPsmooth}\ref{it:uc-c} this holds on $\R^d$, contradicting the independence of $\psi_\pm$.

Suppose next that $F''\not\equiv0$. The function $\psi_+$ is an open map on $\hat U$, since its gradient does not vanish, so the set $\hat U_1=\{x\in\hat U:F''(\psi_+(x))\ne0\}$ is open and nonempty. Inserting the first identity of \eqref{eq:Feq} into $\Sym M=0$ gives $\Sym\big((F'(\psi_+)\nabla h_++\nabla h_-)\otimes\nabla\psi_+\big)=0$, so $F'(\psi_+)\nabla h_++\nabla h_-=0$ by \cref{lem:algebra}\ref{it:al-a}. Taking the exterior derivative yields $F''(\psi_+)\nabla\psi_+\wedge\nabla h_+=0$, hence $\nabla\psi_+\wedge\nabla h_+=0$ on $\hat U_1$. Fix $x_3\in\hat U_1$. By \cref{lem:fdep}, on a connected neighbourhood $V_3\subset\hat U_1$ of $x_3$ we have $h_+=G(\psi_+)$ with $G$ holomorphic on the connected open set $\Delta_3=\psi_+(V_3)$. Writing out $\Delta h_+=-\lambda h_+$ as for $\psi_-$ gives, together with the second identity of \eqref{eq:Feq},
\[
F''(\psi_+)\,g=\lambda W_F(\psi_+),\qquad G''(\psi_+)\,g=\lambda W_G(\psi_+)\qquad\text{on }V_3,
\]
where $W_F(z)=zF'(z)-F(z)$ and $W_G(z)=zG'(z)-G(z)$. We now show by an algebraic argument, without dividing by $g$ or by $F''$, that $G$ is a combination of $z$ and $F$. At a point of $V_3$ where $g\ne0$, multiplying the first identity by $W_G$ and the second by $W_F$ and subtracting gives $g\,(F''W_G-G''W_F)(\psi_+)=0$, so $(F''W_G-G''W_F)(\psi_+)=0$. At a point where $g=0$, both $W_F(\psi_+)$ and $W_G(\psi_+)$ vanish, because $\lambda\ne0$, and the same identity holds. Since $\psi_+$ maps $V_3$ onto $\Delta_3$,
\[
G''W_F-F''W_G=0\qquad\text{on }\Delta_3 .
\]
Since $W_F'=zF''$ and $W_G'=zG''$, multiplying by $z$ gives $W_G'W_F-W_F'W_G=0$ on $\Delta_3$. Moreover $W_F\not\equiv0$ on $\Delta_3$: otherwise $zF''=W_F'\equiv0$ there, whereas $F''\ne0$ on $\Delta_3$ because $V_3\subset\hat U_1$. On a disk in $\Delta_3$ where $W_F\ne0$ we obtain $(W_G/W_F)'=0$, so $W_G=c_2W_F$ there for some $c_2\in\C$, and by the identity theorem on all of the connected set $\Delta_3$. Put $H=G-c_2F$. Then $zH'-H=W_G-c_2W_F=0$, and differentiating gives $zH''=0$, so $H''=0$ on $\Delta_3$. Thus $H=c_1z+c_0$, and $zH'-H=-c_0=0$ gives $c_0=0$. Hence $G=c_1z+c_2F$, and therefore $h_+=c_1\psi_++c_2\psi_-$ on $V_3$. By the identity theorem this holds on $\hat U$, in particular on the nonempty open set $\hat U\cap\R^d$, which is a combination of the excluded form.
\end{proof}

\subsection{The energy tensor determines the quasimomentum}

For a Bloch wave $\psi$ we call the real symmetric matrix field $\Re(\nabla\psi\otimes\overline{\nabla\psi})$ its \emph{energy tensor}. For a normalized eigenfunction at a simple eigenvalue of a real fiber with real coefficient, this tensor represents the derivative of the eigenvalue with respect to the coefficient, by \cref{lem:bloch}\ref{it:bl-b}. \Cref{prop:energy} itself does not require a normalization. A related rigidity argument for real quasimomenta appears in the research notes \cite[Class~185, Step~3, (185.2)]{NFB26}. There the equality of the real gradient tensors arises from scalar perturbations of smooth principal coefficients at prescribed quasimomenta, and the argument also distinguishes the rank-two and rank-one cases. Here we use local rigidity on the open set where the coefficient equals the identity, together with \cref{lem:UCPsmooth}, to separate critical values at quasimomenta that move with the coefficient.

\begin{proposition}\label{prop:energy}
Let $A$ and $U$ be as in \cref{prop:transversal}, let $\lambda>0$ and $\kappa,\kappa'\in\R^d$, and let $\psi=e^{i\kappa\cdot x}u$ and $\varphi=e^{i\kappa'\cdot x}v$ with $u,v\in H^1\setminus\{0\}$, $L_A(\kappa)u=\lambda u$ and $L_A(\kappa')v=\lambda v$. If
\[
\Re(\nabla\psi\otimes\overline{\nabla\psi})=\Re(\nabla\varphi\otimes\overline{\nabla\varphi})\quad\text{almost everywhere},
\]
then there is $\omega\in\C$ with $\abs\omega=1$ such that either $\varphi=\omega\psi$ and $\kappa'-\kappa\in2\pi\Z^d$, or $\varphi=\omega\overline\psi$ and $\kappa'+\kappa\in2\pi\Z^d$.
\end{proposition}

\begin{proof}
Since $A$ and $\lambda$ are real, $\overline\psi$ is also a weak solution of $-\operatorname{div}(A\nabla f)=\lambda f$, with Floquet multipliers $e^{-i\kappa\cdot\gamma}$. By \cref{lem:UCPsmooth}\ref{it:uc-c} and the remark on Floquet multipliers, it therefore suffices to find a nonempty open set $V\subset U$ and $\omega$ with $\abs\omega=1$ such that $\varphi=\omega\psi$ or $\varphi=\omega\overline\psi$ on $V$.

Write $\psi=a+ib$ and $\varphi=c+id$ with real $a,b,c,d$. These are real-analytic on $U$ and satisfy $-\Delta f=\lambda f$ there, and the hypothesis reads
\begin{equation}\label{eq:energy-eq}
\nabla a\otimes\nabla a+\nabla b\otimes\nabla b=\nabla c\otimes\nabla c+\nabla d\otimes\nabla d\qquad\text{on }U.
\end{equation}
As in the previous proof we distinguish whether $\nabla a\wedge\nabla b$ vanishes identically on $U$.

\emph{Case I: $\nabla a\wedge\nabla b\not\equiv0$ on $U$.} On a ball $V\subset U$ on which $\nabla a,\nabla b$ are independent, \cref{lem:algebra}\ref{it:al-c} gives $(\nabla c,\nabla d)=(\nabla a,\nabla b)Q$ with $Q$ real-analytic and orthogonal. Its determinant is constant on $V$. If $\det Q=1$, write $Q=\begin{pmatrix}\cos\theta&-\sin\theta\\\sin\theta&\cos\theta\end{pmatrix}$ with $\theta$ real-analytic on the ball $V$; then $\nabla\varphi=e^{-i\theta}\nabla\psi$. If $\det Q=-1$, write $Q=\begin{pmatrix}\cos\theta&\sin\theta\\\sin\theta&-\cos\theta\end{pmatrix}$; then $\nabla\varphi=e^{i\theta}\nabla\overline\psi$. In the first case, taking the exterior derivative gives $\nabla\theta\wedge\nabla\psi=0$; since $\theta$ is real, this means $\nabla\theta\wedge\nabla a=\nabla\theta\wedge\nabla b=0$, so $\nabla\theta=0$. Hence $\omega=e^{-i\theta}$ is constant, and $\varphi-\omega\psi$ is constant on $V$; since it satisfies $-\Delta f=\lambda f$ with $\lambda\ne0$, the constant is zero. The second case is identical with $\overline\psi$ in place of $\psi$.

\emph{Case II: $\nabla a\wedge\nabla b\equiv0$ on $U$.} Since $\psi\not\equiv0$, $\nabla\psi\not\equiv0$ on $U$. Replacing $\psi$ by $i\psi$ if necessary, which changes neither the hypothesis nor the form of the conclusion, we may assume that $\nabla a(x_1)\ne0$ for some $x_1\in U$. Near $x_1$ the left side of \eqref{eq:energy-eq} is a nonzero multiple of $\nabla a\otimes\nabla a$. The range of the right side is spanned by $\nabla c$ and $\nabla d$, so both are multiples of $\nabla a$. By \cref{lem:fdep} with $\mathbb K=\R$ there are a connected neighbourhood $V$ of $x_1$, on which $\nabla a\ne0$, and real-analytic functions $G,C,D$ on the open interval $J=a(V)$ with $b=G(a)$, $c=C(a)$ and $d=D(a)$ on $V$. Put $\Psi(z)=z+iG(z)$ and $\Phi=C+iD$, so that $\psi=\Psi(a)$ and $\varphi=\Phi(a)$ on $V$. Then \eqref{eq:energy-eq} becomes $\abs{\Psi'(a)}^2\nabla a\otimes\nabla a=\abs{\Phi'(a)}^2\nabla a\otimes\nabla a$, so
\begin{equation}\label{eq:modulus}
\abs{\Psi'}=\abs{\Phi'}\qquad\text{on }J.
\end{equation}
For a real-analytic $\Theta$ on $J$ we have $\Delta\Theta(a)=\Theta''(a)\abs{\nabla a}^2-\lambda a\Theta'(a)$, because $\Delta a=-\lambda a$. Hence each of $\Theta=G,C,D$ satisfies
\begin{equation}\label{eq:thetaODE}
\Theta''(a)\abs{\nabla a}^2=\lambda\big(a\Theta'(a)-\Theta(a)\big)\qquad\text{on }V.
\end{equation}

Suppose first that $G$, $C$ and $D$ are affine. Then \eqref{eq:thetaODE}, or directly the Helmholtz equation, shows that they are linear, so $\Psi(z)=\alpha z$ and $\Phi(z)=\beta z$ with $\abs\alpha=\abs\beta\ne0$ by \eqref{eq:modulus}; thus $\varphi=(\beta/\alpha)\psi$ on $V$.

Suppose next that one of them, say $\Theta$, has $\Theta''\not\equiv0$, let $J_1\subset J$ be an open interval on which $\Theta''\ne0$, and put $V_1=V\cap a^{-1}(J_1)$, a nonempty open set with $a(V_1)=J_1$. For a real-analytic function $f$ on $J$ write $W_f(z)=zf'(z)-f(z)$, so that $W_f'=zf''$. We show, by the same division-free argument as in Case~II of \cref{prop:transversal}, that each $\tilde\Theta\in\{G,C,D\}$ is a real combination of $z$ and $\Theta$. By \eqref{eq:thetaODE} for $\Theta$ and for $\tilde\Theta$,
\[
\Theta''(a)\abs{\nabla a}^2=\lambda W_\Theta(a),\qquad\tilde\Theta''(a)\abs{\nabla a}^2=\lambda W_{\tilde\Theta}(a)\qquad\text{on }V_1 .
\]
Multiplying the first identity by $W_{\tilde\Theta}(a)$ and the second by $W_\Theta(a)$, subtracting, and dividing by $\abs{\nabla a}^2>0$, we obtain $\Theta''W_{\tilde\Theta}-\tilde\Theta''W_\Theta=0$ on $a(V_1)=J_1$; multiplying by $z$ gives $W_\Theta'W_{\tilde\Theta}-W_{\tilde\Theta}'W_\Theta=0$ on $J_1$. The first identity also shows that $W_\Theta\ne0$ on $J_1$, because $\Theta''\ne0$, $\abs{\nabla a}^2>0$ and $\lambda>0$. Hence $(W_{\tilde\Theta}/W_\Theta)'=0$ on the interval $J_1$, so $W_{\tilde\Theta}=cW_\Theta$ with $c\in\R$. The function $H=\tilde\Theta-c\Theta$ then satisfies $zH'-H=0$, hence $zH''=0$, so $H''=0$ on $J_1$ by continuity; thus $H=c_1z+c_0$, and $zH'-H=-c_0=0$. Therefore $\tilde\Theta=c_1z+c\,\Theta$ on $J_1$ with real constants. Consequently $\Psi=\alpha_1z+\alpha_2\Theta$ and $\Phi=\beta_1z+\beta_2\Theta$ on $J_1$ with complex constants $\alpha_j,\beta_j$. Since $w=\Theta'$ is not constant on $J_1$, \eqref{eq:modulus} is an identity between the quadratic polynomials $\abs{\alpha_1+\alpha_2w}^2$ and $\abs{\beta_1+\beta_2w}^2$ in the real variable $w$, so
\[
\abs{\alpha_1}=\abs{\beta_1},\qquad\abs{\alpha_2}=\abs{\beta_2},\qquad\Re(\alpha_1\overline{\alpha_2})=\Re(\beta_1\overline{\beta_2}).
\]
Comparing real parts in $z+iG=\alpha_1z+\alpha_2\Theta$, and using that $z$ and $\Theta$ are linearly independent functions, we find $\Re\alpha_1=1$ and $\Re\alpha_2=0$. If $\alpha_2=0$, then $\beta_2=0$ as well, and $O(z)=(\beta_1/\alpha_1)z$ is multiplication by a unimodular number with $O(\alpha_j)=\beta_j$. If $\alpha_2\ne0$, then $\alpha_1$ and $\alpha_2$ are linearly independent over $\R$, since $\Re\alpha_1\ne0=\Re\alpha_2$. Regard $\C$ as the Euclidean plane $\R^2$. The pairs $(\alpha_1,\alpha_2)$ and $(\beta_1,\beta_2)$ have the same Gram matrix, so there is a unique real linear isometry $O$ of $\R^2$ with $O(\alpha_j)=\beta_j$, and every such isometry has the form $z\mapsto\omega z$ or $z\mapsto\omega\overline z$ with $\abs\omega=1$. In all cases $\Phi=O\circ\Psi$ on $J_1$, because $z$ and $\Theta(z)$ are real; therefore $\varphi=\omega\psi$ or $\varphi=\omega\overline\psi$ on $V_1$.
\end{proof}

\section{The Morse property}\label{sec:morse}

We now prove that, generically, every critical point of a band at which the band is simple is nondegenerate. The property is local in the quasimomentum, and we formulate it on compact sets. For $n\ge1$ and a compact set $K\subset\R^d$ let
\begin{align*}
\cU_{n,K}&=\{A\in\E:\ \lambda_n(A,k)\text{ is a simple eigenvalue of }L_A(k)\text{ for every }k\in K\},\\
\cN_{n,K}&=\{A\in\cU_{n,K}:\ \text{every critical point of }\lambda_n(A,\cdot)\text{ in }K\text{ is nondegenerate}\}.
\end{align*}
For $A\in\cU_{n,K}$ the band $\lambda_n(A,\cdot)$ is real-analytic near $K$ by \cref{lem:simple}\ref{it:s-c}, so the second definition makes sense. For a holomorphic function $f$ on an open subset of $\C^d$ we write $\nabla f$ and $D^2f$ for its complex gradient and Hessian; at real points they agree with the real derivatives of the restriction of $f$ to $\R^d$.

\begin{lemma}\label{lem:UNopen}
The sets $\cU_{n,K}$ and $\cN_{n,K}$ are open in $\E$. Moreover, if $A_0\in\cU_{n,K}$, then the derivatives of order at most two of $\lambda_n(A,\cdot)$ converge to those of $\lambda_n(A_0,\cdot)$ uniformly on $K$ as $A\to A_0$ in $\E$.
\end{lemma}

\begin{proof}
For each $k_0\in K$, \cref{lem:simple} provides $r,\rho>0$ such that $\lambda(A,k)$ is holomorphic for $\norm{A-A_0}<r$, $A\in\XC$, and $\abs{k-k_0}<3\rho$, $k\in\C^d$, and coincides with $\lambda_n(A,k)$, a simple eigenvalue, for real $A$ and $k$. Finitely many of the balls $\{\abs{k-k_0}<\rho\}$ cover $K$. This proves that $\cU_{n,K}$ is open. Since $\lambda$ is continuous, it is uniformly continuous in $A$ uniformly for $k$ in the compact sets $\{\abs{k-k_0}\le2\rho\}$, and the Cauchy estimates on polydisks of radius $\rho/\sqrt d$ bound the derivatives of order at most two of $\lambda(A,\cdot)-\lambda(A_0,\cdot)$ on $\{\abs{k-k_0}<\rho\}$ by a constant times $\sup_{\abs{k-k_0}\le2\rho}\abs{\lambda(A,k)-\lambda(A_0,k)}$. This proves the uniform convergence. Finally, if $A_0\in\cN_{n,K}$, the continuous function $\abs{\nabla\lambda_n(A_0,k)}+\abs{\det D^2\lambda_n(A_0,k)}$ has a positive minimum on $K$, and by the uniform convergence the same function for $A$ is positive on $K$ when $A$ is close to $A_0$; hence $\cN_{n,K}$ is open.
\end{proof}

\subsection{Away from the time-reversal-invariant points}

The heart of the matter is the following density statement. We assume that the compact set stays away from $\pi\Z^d$, the set of quasimomenta congruent to points of $\TTR$, because \cref{prop:transversal} requires it.

\begin{proposition}\label{prop:morse-away}
Let $n\ge1$ and let $K'\subset\R^d$ be compact with $K'\cap\pi\Z^d=\emptyset$. Then $\cN_{n,K'}$ is dense in $\cU_{n,K'}$.
\end{proposition}

The proof is by contradiction. If density fails, there is a nonempty open set $\cO\subset\cU_{n,K'}$ of coefficients each of which has a degenerate critical point in $K'$. Such a critical point need not be isolated, nor need it persist under the large perturbation $A\mapsto A^U$ of \cref{sec:smoothing}. The transfer principle (\cref{prop:transfer}), applied to the analytic defect of \cref{lem:defect-morse}, nevertheless produces a coefficient $A_0$ and a fixed polydisk $D$ such that every coefficient $A_0^U+\sum_js_jB_j$ with small $s$ has a degenerate critical point in $D$, whatever the directions $B_j$. At $A_0^U$, however, \cref{prop:transversal} provides finitely many directions $B_j$ in which the band gradient moves transversally, and Sard's theorem then shows that degenerate critical points are absent for almost every small $s$. This is the application of the projection argument discussed in \cref{sec:transfer-motivation} to the degenerate critical point problem considered in the discrete setting by Do, Kuchment and Sottile \cite[Theorem~12]{DKS20}.

\begin{proof}[Proof of \cref{prop:morse-away}]
Suppose the contrary. Then there is a nonempty open set $\cO\subset\cU_{n,K'}$ such that, for every $A\in\cO$, the band $\lambda_n(A,\cdot)$ has a degenerate critical point in $K'$. Let $\rho_0=\frac13\dist(K',\pi\Z^d)>0$ and $N=\{k\in\C^d:\dist(k,K')<\rho_0\}$, an open set that does not meet $\pi\Z^d$.

\emph{Step 1: transfer.} Let $J$ be the countable set of circles with rational centre and rational radius such that $0$ lies outside the circle, and consider the analytic defects $(\mathcal D_\Gamma,F_\Gamma^{-1}(0),\varrho_\Gamma)$, $\Gamma\in J$, of \cref{lem:defect-morse}. Let $A\in\cO$, and let $k_0\in K'$ be a degenerate critical point of $\lambda_n(A,\cdot)$. Since $k_0\notin2\pi\Z^d$, we have $\lambda_n(A,k_0)>0$ by \cref{lem:bands}\ref{it:b-b}, so there is $\Gamma\in J$ enclosing $\lambda_n(A,k_0)$ and no other eigenvalue of $L_A(k_0)$. Then $(A,k_0)\in\mathcal D_\Gamma$, the function $\lambda_\Gamma(A,\cdot)$ coincides with $\lambda_n(A,\cdot)$ near $k_0$ on $\R^d$ by \cref{lem:simple}\ref{it:s-c}, and its complex gradient and Hessian at the real point $k_0$ are the real ones; hence $F_\Gamma(A,k_0)=0$. \Cref{prop:transfer} therefore applies, and provides $\Gamma\in J$, $A_0\in\cO$, a compact set $Q\subset N$, a polydisk $D$ with $\overline D\subset\operatorname{int}Q$, and $\delta>0$ as stated there. We write $\lambda_\Gamma$ for the eigenvalue inside $\Gamma$.

\emph{Step 2: transversal directions at the smoothed coefficient.} Let $U$ be given by \cref{lem:Ueps} with $\abs{U\cap Y}<\delta$, and put $A_\eps=A_0^U$. By \cref{prop:transfer} with $m=0$ and $t=1$, $(A_\eps,k)\in\mathcal D_\Gamma$ for $k\in Q$, so $\lambda_\eps=\lambda_\Gamma(A_\eps,\cdot)$ is holomorphic on a neighbourhood of $Q$. Let $Z_0=\{k\in Q:\nabla\lambda_\eps(k)=0\}$, a compact set. At each $k\in Z_0$ the hypotheses of \cref{prop:transversal} hold: $A_\eps=I$ on $U$, $k\notin\pi\Z^d$ because $Q\subset N$, and $\lambda_\eps(k)$ is algebraically simple and nonzero because $0$ lies outside $\Gamma$; moreover $\lambda_\eps$ coincides near $k$ with the continuation of \cref{lem:simple}, both being the eigenvalue inside $\Gamma$. Hence there are $B_1,\dots,B_d\in\X$ of norm at most one such that the vectors $D_A\nabla_k\lambda(A_\eps,k)[B_j]$ form a basis of $\C^d$. Their determinant depends continuously on $k$, so the same $B_j$ work on a neighbourhood of $k$. Covering $Z_0$ by finitely many such neighbourhoods and collecting the directions, and adding one arbitrary direction if $Z_0=\emptyset$, we obtain $m\ge1$ and $B_1,\dots,B_m\in\X$ with $\norm{B_j}\le1$ such that
\begin{equation}\label{eq:span}
\operatorname{span}_\C\{D_A\nabla_k\lambda(A_\eps,k)[B_j]:1\le j\le m\}=\C^d\qquad(k\in Z_0).
\end{equation}

\emph{Step 3: degenerate critical points at all nearby parameters.} With these $U$ and $B_j$, let $A(w)$ and $W$ be as in \cref{prop:transfer}, and put $\rho_2=\delta/(2m)$. By that proposition, for every $s\in\C^m$ with $\max_j\abs{s_j}<\rho_2$ the coefficient $A((1,s))=A_\eps+\sum_js_jB_j$ satisfies $(A((1,s)),k)\in\mathcal D_\Gamma$ for $k\in Q$, and the function $\Lambda_s=\lambda_\Gamma(A((1,s)),\cdot)$ has a degenerate critical point in $D$.

\emph{Step 4: contradiction by Sard's theorem.} We first shrink the parameter radius. The set of pairs $(A((1,s)),k)$ with $\max_j\abs{s_j}\le\rho_2/2$ and $k\in Q$ is compact, being the continuous image of a closed polydisk times $Q$, and it lies in the open set $\mathcal D_\Gamma$ by Step~3. Hence there is an open neighbourhood $Q'$ of $Q$ such that $(A((1,s)),k)\in\mathcal D_\Gamma$ whenever $\max_j\abs{s_j}<\rho_2/2$ and $k\in Q'$. Put $G(s,k)=\nabla_k\lambda_\Gamma(A((1,s)),k)$ for such $(s,k)$; it is holomorphic in $(s,k)$, and
\[
D_sG(0,k)\sigma=\sum_j\sigma_j\,D_A\nabla_k\lambda(A_\eps,k)[B_j].
\] By \eqref{eq:span}, $D_sG(0,k)$ is onto $\C^d$ for $k\in Z_0$. We claim that there is $\rho_3\in(0,\rho_2/2]$ such that $D_sG(s,k)$ is onto whenever $\max_j\abs{s_j}<\rho_3$, $k\in Q$ and $G(s,k)=0$. Otherwise there are $s_i\to0$ and $k_i\in Q$ with $G(s_i,k_i)=0$ and $D_sG(s_i,k_i)$ not onto; passing to a subsequence, $k_i\to k\in Z_0$, and since surjectivity means that some $d\times d$ minor does not vanish, an open condition, we reach a contradiction. Consequently
\[
Z_G=\{(s,k):\max_j\abs{s_j}<\rho_3,\ k\in\operatorname{int}Q,\ G(s,k)=0\}
\]
is a complex submanifold of dimension $m$, by the holomorphic implicit function theorem, and its tangent space at $(s,k)$ is $T=\{(\sigma,\kappa):D_sG\,\sigma+D^2_k\Lambda_s\,\kappa=0\}$. If $k$ is a degenerate critical point of $\Lambda_s$, choose $\kappa\ne0$ with $D_k^2\Lambda_s\,\kappa=0$; then $(0,\kappa)\in T$, so the differential of the projection $\pi_G(s,k)=s$ on $T$ has a nontrivial kernel and, since $\dim_\C T=m$, is not onto. Thus $s$ is a critical value of the smooth map $\pi_G$ between manifolds of real dimension $2m$, and by Sard's theorem \cite{Sar42}, see also \cite[\S3]{Mil65}, the set of such $s$ has measure zero. By Step~3, however, every $s$ with $\max_j\abs{s_j}<\rho_3$ has this property, since $D\subset\operatorname{int}Q$. This contradiction proves the proposition.
\end{proof}

\subsection{Near the time-reversal-invariant points}

At a point of $\pi\Z^d$, every band that is simple there has a critical point, for every coefficient, by time-reversal symmetry and periodicity (at a crossing a band need not be differentiable: for $A=I$ and $k_*=\pi e_1$ one has $\lambda_1(k_*+he_1)=(\pi-\abs h)^2$); and \cref{prop:transversal}, on which the proof of \cref{prop:morse-away} rests, does not apply there. Instead we use \cref{prop:TR}: once the Hessian at such a point is invertible, there are no other critical points nearby, for every nearby coefficient.

\begin{theorem}\label{thm:morse}
For every $n\ge1$ and every compact $K\subset\R^d$, the set $\cN_{n,K}$ is open and dense in $\cU_{n,K}$. Consequently, the set $\cG_3$ of $A\in\E$ with the following property contains a dense $G_\delta$ subset of $\E$: whenever $k_0\in\R^d$, $\lambda_n(A,k_0)$ is a simple eigenvalue of $L_A(k_0)$ and $\nabla_k\lambda_n(A,k_0)=0$, the Hessian $D_k^2\lambda_n(A,k_0)$ is invertible.
\end{theorem}

\begin{proof}
Openness is \cref{lem:UNopen}. Let $A_0\in\cU_{n,K}$ and let $\cW_0\subset\cU_{n,K}$ be an open neighbourhood of $A_0$. By \cref{prop:TR} there is $A_1\in\cW_0\cap\cT_n$. The set $K_*=K\cap\pi\Z^d$ is finite. For $k_*\in K_*$ the band $\lambda_n(A_1,\cdot)$ is simple at $k_*$, and it is even about $k_*$ because it is even and $2\pi\Z^d$-periodic and $2k_*\in2\pi\Z^d$; hence $\nabla\lambda_n(A_1,k_*)=0$, and the Hessian $H_*=D^2\lambda_n(A_1,k_*)$ is invertible because $A_1\in\cT_n$ and the Hessian is $2\pi\Z^d$-periodic. By the same evenness, $\nabla\lambda_n(A,k_*)=0$ for every $A$ for which $\lambda_n(A,k_*)$ is simple.

Choose $r>0$ such that $A_1\in\cU_{n,K_r}$ for $K_r=K\cup\bigcup_{k_*\in K_*}\overline B(k_*,r)$, and, by \cref{lem:UNopen}, an open neighbourhood $\cW_1\subset\cW_0\cap\cU_{n,K_r}$ of $A_1$, such that $\norm{D^2\lambda_n(A,k)-H_*}\le(2\norm{H_*^{-1}})^{-1}$ for all $A\in\cW_1$, $k_*\in K_*$ and $k\in\overline B(k_*,r)$; here we may have to shrink $r$ first, by continuity of the Hessian at $(A_1,k_*)$. For $A\in\cW_1$ and distinct $k,k'\in\overline B(k_*,r)$,
\[
\abs{\nabla\lambda_n(A,k)-\nabla\lambda_n(A,k')-H_*(k-k')}\le\frac{\abs{k-k'}}{2\norm{H_*^{-1}}}<\abs{H_*(k-k')},
\]
so $\nabla\lambda_n(A,\cdot)$ is injective on $\overline B(k_*,r)$. Hence $k_*$ is the only critical point of $\lambda_n(A,\cdot)$ in $\overline B(k_*,r)$, and it is nondegenerate because $D^2\lambda_n(A,k_*)$ is within $(2\norm{H_*^{-1}})^{-1}$ of $H_*$.

The compact set $K'=K\setminus\bigcup_{k_*\in K_*}B(k_*,r)$ does not meet $\pi\Z^d$, and $A_1\in\cU_{n,K'}$. By \cref{prop:morse-away} there is $A_2\in\cW_1\cap\cN_{n,K'}$. Every critical point of $\lambda_n(A_2,\cdot)$ in $K$ lies in $K'$ or in one of the balls $B(k_*,r)$, and in both cases it is nondegenerate. Thus $A_2\in\cN_{n,K}\cap\cW_0$, which proves density.

For the last statement, apply \cref{lem:baire} to the countable family $(\cU_{n,K},\cN_{n,K})$, where $n\ge1$ and $K$ ranges over closed cubes with rational vertices. If $A$ belongs to the resulting dense $G_\delta$ set and $\lambda_n(A,k_0)$ is simple, then by \cref{lem:bands}\ref{it:b-e} it is simple on a rational closed cube $K$ containing $k_0$, so $A\in\cU_{n,K}$, hence $A\in\cN_{n,K}$, and a critical point at $k_0$ is nondegenerate.
\end{proof}

\section{Extremal sets of the edge bands}\label{sec:extremal}

In this section we show that, generically, each edge of each bounded gap is attained on a single orbit $\{k_0,-k_0\}$. By \cref{prop:simple-generic,thm:morse} we may already assume that the edge is simple and that its extremal points are nondegenerate; there are then finitely many extremal orbits, and the extremal values on different orbits are values of analytic functions of the coefficient. The task is to show that two such functions cannot coincide on an open set of coefficients. Their derivatives are given by the energy tensors of the corresponding Bloch waves, and \cref{prop:energy} distinguishes these tensors, but only at a coefficient that equals the identity on a connected dense open set. We therefore continue the identity analytically along the segment from a given coefficient $A_1$ to $A_1^U$, as announced in the introduction.

Recall from \cref{lem:Vpq} the open sets $\cV_{p,q}$, for rational $0<p<q$, and the index $m=m(A)$, locally constant on $\cV_{p,q}$, for which $b(A)=\min_k\lambda_{m+1}(A,k)>q$ and $a(A)=\max_k\lambda_m(A,k)<p$ are the edges of the gap containing $[p,q]$. We treat the upper edge $b(A)$; the lower edge is handled in the same way, with minima replaced by maxima. Let $\cS^+_{p,q}$ be the set of $A\in\cV_{p,q}$ such that the upper edge is simple and every minimum point of $\lambda_{m+1}(A,\cdot)$ is a nondegenerate critical point. Let $\cP^+_{p,q}$ be the set of $A\in\cS^+_{p,q}$ for which the minimum points of $\lambda_{m+1}(A,\cdot)$ form a single orbit $\{k_0,-k_0\}+2\pi\Z^d$.

If $A\in\cS^+_{p,q}$ and $\lambda_{m+1}(A,k_0)=b(A)$, then $\lambda_m(A,k_0)<p<b(A)$ and, by simplicity of the edge, $\lambda_{m+2}(A,k_0)\ge\min_k\lambda_{m+2}(A,k)>b(A)$; so the eigenvalue $\lambda_{m+1}(A,k_0)$ is simple, the minimum points are isolated, and modulo $2\pi\Z^d$ there are finitely many of them.

\begin{lemma}\label{lem:Sopen}
The sets $\cS^+_{p,q}$ and $\cP^+_{p,q}$ are open, and $\cS^+_{p,q}$ is dense in $\cV_{p,q}$.
\end{lemma}

\begin{proof}
Let $A_0\in\cS^+_{p,q}$, with minimum points $\mu_1,\dots,\mu_L$ modulo $2\pi\Z^d$ and Hessians $H_l>0$. By \cref{lem:simple} there is $r>0$ such that, for $A$ in a neighbourhood of $A_0$, the band $\lambda_{m+1}(A,\cdot)$ extends holomorphically to the complex balls $\{k\in\C^d:\abs{k-\mu_l}<2r\}$, and by the argument of \cref{lem:UNopen} these extensions converge to those of $A_0$, with derivatives up to order two, uniformly on the closed balls of radius $r$. Shrinking $r$ so that $f_0=\lambda_{m+1}(A_0,\cdot)$ satisfies the hypotheses of \cref{lem:IFT} on $\overline B(\mu_l,r)$, and applying that lemma with $m=0$ for each fixed $A$, together with the symmetry $\lambda(A,\overline k)=\overline{\lambda(A,k)}$ of \cref{lem:simple}\ref{it:s-d}, we obtain a neighbourhood $\cW$ of $A_0$ in $\cV_{p,q}$ such that, for $A\in\cW$, $\lambda_{m+1}(A,\cdot)$ has exactly one critical point $\kappa_l(A)$ in the complex ball of radius $r$ about $\mu_l$; it is real and nondegenerate, and, since its Hessian is close to $H_l$, it is a strict local minimum. We may also assume that the upper edge is simple on $\cW$ (\cref{prop:simple-generic}). Since $\lambda_{m+1}(A,\cdot)\to\lambda_{m+1}(A_0,\cdot)$ uniformly on $\R^d$ as $A\to A_0$, by \cref{lem:bands}\ref{it:b-c},\ref{it:b-e} and periodicity, every minimum point of $\lambda_{m+1}(A,\cdot)$ lies in $\bigcup_lB(\mu_l,r)+2\pi\Z^d$ when $A$ is close to $A_0$, and is then one of the points $\kappa_l(A)$. Hence such $A$ lie in $\cS^+_{p,q}$. If moreover $A_0\in\cP^+_{p,q}$, the minimum points of $A_0$ are $\pm\mu_1$ modulo $2\pi\Z^d$; by evenness the critical point in the ball about $-\mu_1$ is $-\kappa_1(A)$, so the minimum points of $A$ form the single orbit of $\kappa_1(A)$. This proves openness.

For density, \cref{prop:simple-generic} shows that the open set of $A\in\cV_{p,q}$ with simple upper edge is dense in $\cV_{p,q}$, and $\cG_3$ of \cref{thm:morse} contains a dense $G_\delta$ subset of $\E$. Their intersection is therefore dense in $\cV_{p,q}$. If $A$ lies in it, every minimum point $k_0$ of $\lambda_{m+1}(A,\cdot)$ is a critical point at which the eigenvalue is simple, hence nondegenerate, and $A\in\cS^+_{p,q}$.
\end{proof}

\begin{proposition}\label{prop:orbit}
The set $\cP^+_{p,q}$ is dense in $\cS^+_{p,q}$.
\end{proposition}

\begin{proof}
Suppose not. Then there is a nonempty open set $\cO\subset\cS^+_{p,q}$ disjoint from $\cP^+_{p,q}$. Fix $A_0\in\cO$, with minimum orbits represented by $\mu_1,\dots,\mu_N$, where $N\ge2$, so that the minimum points are $\pm\mu_i$ modulo $2\pi\Z^d$. Choose $r>0$ such that the balls $B(\mu,r)$, for $\mu$ in the discrete set $\{\pm\mu_i\}+2\pi\Z^d$, are pairwise disjoint.

\emph{Step 1: two critical values coincide on an open set.} By the proof of \cref{lem:Sopen}, after shrinking $r$, there is an open neighbourhood $\cW\subset\cO$ of $A_0$ such that, for $A\in\cW$ and each $i$, $\lambda_{m+1}(A,\cdot)$ has exactly one critical point $\kappa_i(A)$ in $B(\mu_i,r)$, and the minimum points of $\lambda_{m+1}(A,\cdot)$ lie in $\bigcup_iB(\pm\mu_i,r)+2\pi\Z^d$. The functions $E_i(A)=\lambda_{m+1}(A,\kappa_i(A))$ are continuous on $\cW$, and $b(A)=\min_iE_i(A)$. Since $A\notin\cP^+_{p,q}$ and the critical point in $B(-\mu_i,r)$ is $-\kappa_i(A)$, the minimum is attained by at least two indices. Hence $\cW=\bigcup_{i<j}\cC_{ij}$ with $\cC_{ij}=\{A\in\cW:E_i(A)=E_j(A)=b(A)\}$, which is relatively closed in $\cW$ because $E_i$, $E_j$ and $b$ are continuous. By \cref{lem:locclosed}, some $\cC_{ij}$ contains a nonempty open set $\cV$. Fix such $i\ne j$ and $A_1\in\cV$, and write $\kappa_l=\kappa_l(A_1)$ and $E=E_i(A_1)=E_j(A_1)=b(A_1)>0$.

\emph{Step 2: holomorphic continuation along the segment.} Let $\Gamma$ be a circle with real centre $E$ and radius less than $E$ such that, for $l\in\{i,j\}$, $\Gamma$ encloses no eigenvalue of $L_{A_1}(\kappa_l)$ other than $E$. By \cref{lem:simple} there is $r_1>0$ such that, on the closed complex balls $\{k\in\C^d:\abs{k-\kappa_l}\le4r_1\}$, $l\in\{i,j\}$, the circle $\Gamma$ isolates an algebraically simple eigenvalue $\lambda_\Gamma(k)$ of $L_{A_1}(k)$, and we choose $r_1$ so small that, in addition, $\overline B(\kappa_l,r_1)\subset B(\mu_l,r)$ and the function $f_0=\lambda_\Gamma$ satisfies the hypotheses of \cref{lem:IFT} on $\overline B(\kappa_l,r_1)$, with $H_0=D^2\lambda_{m+1}(A_1,\kappa_l)$; let $\tau$ be the smaller of the two tolerances of \cref{lem:IFT} for $l=i$ and $l=j$. Let $\Omega$ and $\Omega'$ be the unions over $l\in\{i,j\}$ of the open complex balls of radii $3r_1$ and $2r_1$ about $\kappa_l$; since $\overline\Omega$ lies in the union of the closed balls of radius $4r_1$, the hypotheses of \cref{cor:persist} hold on $\overline\Omega$. Let $\alpha,\beta,\mathcal P$ be associated with $A_1$ by \eqref{eq:segment-constants}, let $\delta>0$ be given by \cref{cor:persist} for $A_1,\Omega,\Omega',\Gamma$, the tolerance $\eps=\tau$ and the constants $\alpha/2$ and $\beta+1$, and assume $\delta\le\alpha/2$. Let $U$ be given by \cref{lem:Ueps} with $\abs{U\cap Y}<\delta$, and put $A_\eps=A_1^U$. The set $U$, and hence $A_\eps$, is fixed from now on, before any perturbation direction is chosen. Only the direction $B$ varies below, so all the directional derivatives in Step 3 concern the same two continued critical points and the same two energy tensors.

Fix $B\in\X$ with $\norm B\le1$, and for $w=(t,s)$ in the connected open set $W=\mathcal P\times\{s\in\C:\abs s<\delta/2\}$ put $A(w)=A_1+t(A_\eps-A_1)+sB$. Since $\norm{sB}<\delta/2\le\alpha/4$, \cref{lem:segment} shows that $A(w)$ satisfies the hypotheses of \cref{cor:persist} with the constants $\alpha/2$ and $\beta+1$, and that corollary yields a holomorphic function $\Lambda(w,k)$ on $W\times\Omega$, the eigenvalue of $L_{A(w)}(k)$ inside $\Gamma$, whose derivatives up to order two differ from those of $\lambda_\Gamma$ by less than $\tau$ on $\Omega'$. Since $A(\overline w)=\overline{A(w)}$, \cref{lem:simple}\ref{it:s-d} gives $\Lambda(\overline w,\overline k)=\overline{\Lambda(w,k)}$, and $W$ and $\Omega$ are invariant under conjugation. Hence \cref{lem:IFT}, applied on $\overline B(\kappa_l,r_1)$, provides holomorphic maps $\kappa_l(w)$, $l\in\{i,j\}$, with $\nabla_k\Lambda(w,\kappa_l(w))=0$, real for real $w$. The functions
\[
E_l(w)=\Lambda(w,\kappa_l(w)),\qquad l\in\{i,j\},
\]
are holomorphic on $W$. For real $w$ near $0$ the coefficient $A(w)$ lies in $\cV$, and $\kappa_l(w)$ is a real critical point of $\lambda_{m+1}(A(w),\cdot)$ in $B(\kappa_l,r_1)\subset B(\mu_l,r)$, so it equals $\kappa_l(A(w))$ by uniqueness, and $E_l(w)=E_l(A(w))$. Since $\cV\subset\cC_{ij}$, the holomorphic function $E_i-E_j$ vanishes on a nonempty open subset of $\R^2\cap W$, hence on the connected set $W$.

\emph{Step 3: equal energy tensors at $A_\eps$.} At $w=(1,s)$ we obtain $E_i(1,s)=E_j(1,s)$ for $\abs s<\delta/2$. The points $k_l=\kappa_l(1,0)$ are real, they do not depend on $B$, and $\lambda=E_l(1,0)$ is a real eigenvalue of $L_{A_\eps}(k_l)$ inside $\Gamma$, hence positive, and the same for $l=i,j$. Differentiating in $s$ at $s=0$, and using $\nabla_k\Lambda((1,0),k_l)=0$ and \cref{lem:bloch}\ref{it:bl-b}, we obtain
\[
\int_YB:\Re(\nabla\psi_i\otimes\overline{\nabla\psi_i})\dd x=\int_YB:\Re(\nabla\psi_j\otimes\overline{\nabla\psi_j})\dd x,
\]
where $\psi_l=e^{ik_l\cdot x}u_l$ and $u_l$ is a normalized eigenfunction of $L_{A_\eps}(k_l)$ for $\lambda$. Since $B\in\X$ with $\norm B\le1$ was arbitrary, the two energy tensors coincide almost everywhere.

\emph{Step 4: conclusion.} By \cref{prop:energy}, applied to $A_\eps$, which equals the identity on $U$, we get $k_j\equiv k_i$ or $k_j\equiv-k_i$ modulo $2\pi\Z^d$. But $k_i\in B(\mu_i,r)$ and $k_j\in B(\mu_j,r)$, while $\pm B(\mu_j,r)+2\pi\Z^d$ is disjoint from $B(\mu_i,r)$ because $\mu_i$ and $\mu_j$ represent different orbits. This contradiction proves the proposition.
\end{proof}

\begin{corollary}\label{cor:orbit}
The set $\cG_4$ of $A\in\E$ such that every edge of every bounded spectral gap of $A$ is attained on a single orbit $\{k_0,-k_0\}+2\pi\Z^d$, at which the attaining eigenvalue is simple and the attaining band has an invertible Hessian, contains a dense $G_\delta$ subset of $\E$.
\end{corollary}

\begin{proof}
By \cref{lem:Sopen,prop:orbit}, $\cP^+_{p,q}$ is open and dense in $\cV_{p,q}$, and the same holds for the analogous set $\cP^-_{p,q}$ for the lower edge. Apply \cref{lem:baire} to the countable family $(\cV_{p,q},\cP^+_{p,q}\cap\cP^-_{p,q})$, $p<q$ rational. Every bounded gap of $A$ contains some $[p,q]$ with $A\in\cV_{p,q}$, and the definitions of $\cP^\pm_{p,q}$ give the conclusion.
\end{proof}

\section{Proof of Theorem A}\label{sec:proof}

We collect the residual sets constructed above. Let $\cG_1$ be the set of \cref{prop:simple-generic}, $\cG_2=\bigcap_N\cT_N$ the set of \cref{prop:TR}, $\cG_3$ the set of \cref{thm:morse}, and $\cG_4$ the set of \cref{cor:orbit}. Each contains a dense $G_\delta$ subset of the Baire space $\E$, and a countable intersection of dense $G_\delta$ sets is again a dense $G_\delta$ set. Hence $\cG_1\cap\cG_2\cap\cG_3\cap\cG_4$ contains a dense $G_\delta$ set $\cG$, and we verify the five conclusions for $A\in\cG$.

Conclusion \ref{it:A-morse} is the defining property of $\cG_3$, and \ref{it:A-TR} is that of $\cG_2$. Conclusion \ref{it:A-simple} is the defining property of $\cG_1$, together with the observation, made at the beginning of \cref{sec:extremal}, that a simple edge is attained only at quasimomenta where the fiber eigenvalue is simple. For \ref{it:A-definite}, let $b=\min_k\lambda_{m+1}(A,k)$ be an upper edge, attained at $k_0$. Then $\lambda_{m+1}(A,\cdot)$ is real-analytic near $k_0$ by \ref{it:A-simple} and \cref{lem:simple}, so $k_0$ is a critical point and the Hessian there is positive semidefinite; by \ref{it:A-morse} it is invertible, hence positive definite. Lower edges are treated in the same way. Finally, \ref{it:A-orbit} is the defining property of $\cG_4$; the orbit $\{k_0,-k_0\}$ modulo $2\pi\Z^d$ consists of one point exactly when $2k_0\in2\pi\Z^d$, that is, when $k_0$ represents a point of $\TTR$. This completes the proof. \qed

\begin{remark}\label{rem:stability}
Some of the conclusions are stable under perturbation, and others are only generic. For a fixed bounded gap, the properties of its two edges, namely simplicity, definiteness of the Hessians and attainment on a single orbit, persist on an $L^\infty$-neighbourhood of $A$, by \cref{lem:Sopen}; so do simplicity and nondegeneracy of finitely many eigenvalues at the points of $\TTR$, by \cref{prop:TR}. This openness is what makes the generic edges usable in perturbative arguments, for instance in homogenization at internal edges \cite{Bir04,SGT20}. By contrast, the Morse property for all bands and simplicity of all eigenvalues at the points of $\TTR$ involve infinitely many conditions, and the proof establishes residuality, not openness. Finally, the set of coefficients that satisfy the conclusions of Theorem~A is invariant under translations $A\mapsto A(\cdot+a)$ and under the substitutions of \cref{rem:lattice} with $G\in GL_d(\Z)$. The dense $G_\delta$ set $\cG$ produced by the proof need not be invariant; but the intersection of its images under a countable group of such maps, for instance the rational translations, is a dense $G_\delta$ set invariant under that group.
\end{remark}

\section{Generic spectral unique continuation}\label{sec:ucp}

The smoothing device of \cref{sec:smoothing} was introduced to replace unique continuation in the proofs of Theorem~A. In this section we show that the same device recovers unique continuation itself, generically and in a form that is uniform over the Bloch decomposition. For an individual coefficient this cannot be expected when $d\ge3$: there are periodic divergence-form operators with compactly supported eigenfunctions \cite{Fil01}; see also the discussion in \cite{FH26}.

Two observations organize the section. First, unique continuation for the eigenfunctions of a fiber operator extends, by finite-dimensional linear algebra and the locality of the operator, to all functions in a finite-dimensional invariant subspace, and to their twisted gradients when the eigenvalue $0$ is excluded (\cref{lem:invariant}). Second, the failure of unique continuation on such a subspace is an analytic defect in the sense of \cref{def:defect}, and it is excluded outright at the smoothed coefficient $A_0^U$ by \cref{lem:UCPsmooth}. The transfer principle (\cref{prop:transfer}) therefore applies directly, with a single complex parameter along the segment from $A_0$ to $A_0^U$, and no transversality or Sard argument is needed.

In dimension two, solutions of a single equation $-\operatorname{div}(A\nabla u)=\lambda u$ with bounded measurable $A$ and real $\lambda$ have the strong unique continuation property \cite{Ale12}. Since the equation has real coefficients, this applies to the real and imaginary parts of a Bloch wave separately whenever the eigenvalue is real, also at complex quasimomenta. Combined with the first observation, it gives the conclusions below for every coefficient when $d=2$, for combinations of generalized eigenfunctions with real eigenvalues, in particular at all real quasimomenta (\cref{cor:2D}). For nonreal eigenvalues the real and imaginary parts are coupled, and the statements remain generic.

\subsection{Statements}

A \emph{contour} is a finite union of positively oriented circles in $\C$ that bound pairwise disjoint closed disks; it is \emph{rational} if all centres lie in $\Q+i\Q$ and all radii are rational. If a contour $\Gamma$ does not meet $\spec L_A(k)$, the Riesz projection $P_\Gamma(A,k)$ is the sum of the Riesz projections of its circles; since the disks are disjoint, these projections are mutually annihilating, and $P_\Gamma(A,k)$ is the projection onto the sum of the generalized eigenspaces of the eigenvalues inside $\Gamma$. All statements of \cref{lem:resolvent} remain valid for contours, since their proofs only use that $\Gamma$ is compact. For a contour, the estimates in the proof of \cref{cor:persist} for the spectral projection and its first moment follow by summing the corresponding integrals over the circles. The conclusions of that corollary about a single holomorphic eigenvalue and its derivatives require the total projection to have rank one; for higher rank we use only the projection estimate (\cref{lem:cluster-persist} below). A \emph{generalized eigenfunction} of $L_A(k)$ is a nonzero element of the range of the Riesz projection of a circle that encloses exactly one eigenvalue.

\begin{maintheoremB}
Let $d\ge2$. There is a dense $G_\delta$ subset $\cG_5$ of $\E$ such that, for every $A\in\cG_5$ and every $k\in\C^d$, the following holds for every function $u$ that is a finite linear combination of generalized eigenfunctions of $L_A(k)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:B-ucp} If $u$ vanishes almost everywhere on a nonempty open subset of $\R^d$, then $u=0$.
\item\label{it:B-grad} If the generalized eigenfunctions in the combination belong to nonzero eigenvalues and $D_ku=0$ almost everywhere on a nonempty open subset of $\R^d$, then $u=0$.
\end{enumerate}
\end{maintheoremB}

Here $u\in H^1(\T)$ is regarded as a $\Z^d$-periodic function on $\R^d$. The exclusion of the eigenvalue $0$ in \ref{it:B-grad} is necessary: for $k=0$ the constant function $u=1$ satisfies $L_A(0)u=0$ and $D_0u=0$. The qualitative statements of Theorem~B become quantitative after a compactness argument in the real quasimomentum, and the Floquet--Bloch transform turns them into spectral inequalities for the operator \eqref{eq:LA} on the whole space. For an open set $B\subset\R^d$ we write $\cO_B=B+\Z^d$.

\begin{maintheoremC}
Let $d\ge2$ and $A\in\cG_5$. Let $B\subset\R^d$ be a nonempty bounded open set, and let $E>0$ and $0<E_-\le E_+$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:C-fiber} There is $c>0$ such that, for every $k\in\R^d$,
\begin{align*}
\norm u_{L^2(B)}&\ge c\norm u_{L^2(Y)}&&\text{for }u\in\Ran\mathbf 1_{[0,E]}(L_A(k)),\\
\norm{D_ku}_{L^2(B)}&\ge c\norm u_{L^2(Y)}&&\text{for }u\in\Ran\mathbf 1_{[E_-,E_+]}(L_A(k)).
\end{align*}
\item\label{it:C-space} With the same $c$,
\begin{align*}
\norm f_{L^2(\cO_B)}&\ge c\norm f_{L^2(\R^d)}&&\text{for }f\in\Ran\mathbf 1_{[0,E]}(L_A),\\
\norm{\nabla f}_{L^2(\cO_B)}&\ge c\norm f_{L^2(\R^d)}&&\text{for }f\in\Ran\mathbf 1_{[E_-,E_+]}(L_A).
\end{align*}
\end{enumerate}
\end{maintheoremC}

Since $\cO_B$ increases with $B$, the inequalities \ref{it:C-space} hold for every nonempty open set $B$, with the constant of any bounded open subset. They concern infinite-dimensional spectral subspaces of the operator on $\R^d$: every nonzero spectral subspace of $L_A$ is invariant under the lattice translations, and if it were finite-dimensional, the translates of a unit vector, which tend weakly to zero, would tend to zero in norm. The gradient inequality is the form relevant for perturbations of the principal coefficient, since the first variation of an eigenvalue under such a perturbation is an integral of the gradient of the eigenfunction; compare the scale-free quantitative estimates for gradients of eigenfunctions in \cite{DV23}. Its restriction to energies bounded away from zero is necessary, in \ref{it:C-fiber} by the example after Theorem~B, and in \ref{it:C-space} for the following reason. The bottom of $\spec L_A$ is $0$, as one sees by testing the form with dilates of a smooth cutoff function; hence for every $\eps>0$ there is a unit vector $f_\eps\in\Ran\mathbf 1_{[0,\eps]}(L_A)$, and $\norm{\nabla f_\eps}^2\le\alpha_A^{-1}\ip{L_Af_\eps}{f_\eps}\le\eps/\alpha_A$, which excludes a positive constant on an interval $[0,E]$.

For periodic Schr\"odinger operators that satisfy unique continuation, uncertainty principles for spectral projectors on bounded energy intervals and periodic observation sets were obtained by Floquet theory in \cite{CHK03,CHK07}, and quantitative, scale-free versions for Schr\"odinger operators with bounded, not necessarily periodic, potentials were proved in \cite{NTTV18}; see \cite{NTTV20} for unbounded domains and the lifting of band edges. For divergence-form operators with bounded measurable coefficients in dimension $d\ge3$, Stollmann and Stolz proved uncertainty principles for every coefficient and every relatively dense observation set, but only on an energy window near the bottom of the spectrum \cite{SS21}. Theorem~C reaches all bounded energies, at the price of genericity when $d\ge3$; its constant $c$ is not quantified, and the observation set is periodic.

\begin{corollary}\label{cor:2D}
Let $d=2$ and $A\in\E$. For every $k\in\C^2$, the conclusions of Theorem~B hold for combinations of generalized eigenfunctions of $L_A(k)$ whose eigenvalues are real, with the eigenvalue $0$ excluded in \ref{it:B-grad}; in particular they hold for all combinations when $k\in\R^2$. The conclusions of Theorem~C hold.
\end{corollary}

\begin{remark}\label{rem:Filonov}
Genericity cannot be dropped from Theorem~C in high dimensions, for either inequality. Filonov \cite{Fil01} constructed, in some dimension $d_0\ge3$, a real symmetric, uniformly positive definite and H\"older continuous coefficient $g$ and a nonzero $v_0\in C_c^\infty(\R^{d_0})$ with $-\operatorname{div}(g\nabla v_0)=\lambda_0v_0$; see also \cite{Pli63,Mil74} for earlier non-uniqueness examples. Necessarily $\lambda_0>0$, since a compactly supported solution with $\lambda_0=0$ is constant, hence zero. We make the periodization explicit, so as not to rely on the lattice of periods of $g$. Fix $x_c=(\frac12,\dots,\frac12)$ and choose $N$ so large that $v(x)=v_0(N(x-x_c))$ is supported in the ball of radius $\frac18$ about $x_c$. Choose a smooth cutoff $\chi$ with $\chi=1$ on the ball of radius $\frac14$ about $x_c$ and $\chi=0$ outside the ball of radius $\frac38$, and put
\[
A_1(x)=\chi(x)\,g(N(x-x_c))+(1-\chi(x))I\qquad(x\in Y),
\]
extended $\Z^{d_0}$-periodically. Pointwise convex combinations of uniformly positive definite matrices are uniformly positive definite, and $A_1$ is H\"older continuous. Since $\chi=1$ on $\supp v$ and $\nabla v=0$ elsewhere, the fluxes agree, $A_1\nabla v=g(N(\cdot-x_c))\nabla v$, so $-\operatorname{div}(A_1\nabla v)=\lambda v$ with $\lambda=N^2\lambda_0$. Moreover $\supp v+\Z^{d_0}$ misses a nonempty open set $B_0$. For $d\ge d_0$ put $A=\diag(A_1,I_{d-d_0})$, choose $0\ne g\in L^2(\R^{d-d_0})$ whose Fourier transform is supported in $\{\abs\xi\le1\}$ (for $d=d_0$, $g=1$ on $\R^0$), and put $f(x',x'')=v(x')g(x'')$. Separation of variables shows that $f\in\Ran\mathbf 1_{[\lambda,\lambda+1]}(L_A)$. If $B=B_0'\times B''$ with a small ball $B_0'\subset B_0$ and any small ball $B''$, then $f$ and $\nabla f$ vanish on $\cO_B$. Hence both inequalities of Theorem~C\ref{it:C-space} fail for this coefficient, the first with $E=\lambda+1$ and the second with $[E_-,E_+]=[\lambda,\lambda+1]$.
\end{remark}

\subsection{From eigenfunctions to invariant subspaces}

We call an open set $W\subset\R^d$ \emph{small} if it is contained in a translate of the open unit cube $(0,1)^d$. Then $W$ projects injectively into $\T$, and $\norm v_{L^2(W)}\le\norm v_{L^2(Y)}$ for every periodic $v$. Every nonempty open set contains a small ball with rational centre and radius.

\begin{lemma}\label{lem:invariant}
Let $A\in\E$, $k\in\C^d$, let $V\subset H^1$ be a finite-dimensional subspace with $L_A(k)V\subset V$, and let $W\subset\R^d$ be a nonempty small open set. Suppose that every eigenfunction of $L_A(k)$ that lies in $V$ and vanishes almost everywhere on $W$ is zero.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:inv-a} Every $u\in V$ that vanishes almost everywhere on $W$ is zero.
\item\label{it:inv-b} If $0$ is not an eigenvalue of $L_A(k)|_V$, every $u\in V$ with $D_ku=0$ almost everywhere on $W$ is zero.
\end{enumerate}
\end{lemma}

\begin{proof}
We first record that $L_A(k)$ is local: if $u\in V$ and $D_ku=0$ almost everywhere on $W$, then $L_A(k)u=0$ almost everywhere on $W$. Indeed, for $\varphi\in C_c^\infty(W)$, regarded as a function on $\T$ through the injective projection, the definition of $L_A(k)$ gives
\[
\int_YL_A(k)u\,\overline\varphi\dd x=a_{A,k}[u,\varphi]=\int_YA\,D_ku\cdot\overline{D_{\overline k}\varphi}\dd x=0,
\]
because the integrand vanishes outside $W$ and $D_ku=0$ on $W$.

\ref{it:inv-a} Let $V_W=\{u\in V:u=0\text{ a.e. on }W\}$. If $u\in V_W$, then $\nabla u=0$ almost everywhere on $W$, since the weak gradient of a Sobolev function vanishes almost everywhere on the set where the function vanishes; hence $D_ku=0$ there, and by locality $L_A(k)u\in V_W$. Thus $V_W$ is a finite-dimensional subspace invariant under $L_A(k)$. If it were nonzero, it would contain an eigenvector of $L_A(k)|_{V_W}$, that is, an eigenfunction of $L_A(k)$ in $V$ vanishing on $W$, which is excluded. Hence $V_W=\{0\}$.

\ref{it:inv-b} If $D_ku=0$ almost everywhere on $W$, then $L_A(k)u\in V$ vanishes almost everywhere on $W$ by locality, so $L_A(k)u=0$ by \ref{it:inv-a}. Since $L_A(k)|_V$ is invertible, $u=0$.
\end{proof}

\begin{lemma}\label{lem:vector-ucp}
Let $A\in\E$ with $A=I$ almost everywhere on a $\Z^d$-invariant, connected, dense open set $U\subset\R^d$, and let $k\in\C^d$. Every eigenfunction of $L_A(k)$ that vanishes almost everywhere on a nonempty open set is zero. Consequently, the conclusions of \cref{lem:invariant} hold for every finite-dimensional subspace $V$ invariant under $L_A(k)$ and every nonempty small open set $W$.
\end{lemma}

\begin{proof}
If $L_A(k)u=\lambda u$, then $\psi=e^{ik\cdot x}u$ is a weak solution of $-\operatorname{div}(A\nabla\psi)=\lambda\psi$ on $\R^d$ by \cref{lem:bloch}\ref{it:bl-a}, and it vanishes on an open set when $u$ does. By \cref{lem:UCPsmooth}\ref{it:uc-c}, $\psi=0$, hence $u=0$.
\end{proof}

\begin{proof}[Proof of \cref{cor:2D}]
Let $k\in\C^2$ and let $u$ be an eigenfunction of $L_A(k)$ with real eigenvalue $\lambda$. By \cref{lem:bloch}\ref{it:bl-a}, $\psi=e^{ik\cdot x}u$ solves $-\operatorname{div}(A\nabla\psi)=\lambda\psi$ on $\R^2$; since $A$ and $\lambda$ are real, so do $\Re\psi$ and $\Im\psi$. If $u$ vanishes on a nonempty open set, both have a zero of infinite order there, so they vanish identically by the strong unique continuation theorem \cite[Theorem~1.1]{Ale12}. To meet the global integrability hypothesis (1.4) of that theorem, we apply it on each bounded ball $\Omega$ centred in that open set, with lower-order coefficients $B=C=0$ and $d=-\lambda\mathbf 1_\Omega$ on $\R^2$. This $d$ agrees with $-\lambda$ in $\Omega$ and lies in every $L^{q/2}(\R^2)$, and since $\Omega$ is arbitrary, $\Re\psi$ and $\Im\psi$ vanish on $\R^2$. The argument needs $\lambda$ real: for complex $\lambda$ the real and imaginary parts of $\psi$ satisfy a coupled system, to which the scalar theorem does not apply. Given a combination as in the statement, let $V$ be the sum of the generalized eigenspaces of the eigenvalues involved, a finite-dimensional subspace invariant under $L_A(k)$. Every eigenvector of $L_A(k)|_V$ has a real eigenvalue, so the hypothesis of \cref{lem:invariant} holds for every small $W$, and that lemma gives the conclusions of Theorem~B, with $0$ excluded in \ref{it:B-grad}. For real $k$ the fiber operator is self-adjoint and all its eigenvalues are real. The proof of Theorem~C given below uses Theorem~B only at real quasimomenta, so it applies to every $A\in\E$ when $d=2$.
\end{proof}

\subsection{The defect as an analytic set}

Fix a nonempty small open set $B$. For $(A,k)$ such that a contour $\Gamma$ avoids $\spec L_A(k)$, define the finite-rank operator
\[
T(A,k)u=\big(P_\Gamma(A,k)u\big)\big|_B\in L^2(B)\qquad(u\in H).
\]
If $P_\Gamma(A,k)$ has rank $r$, then $\rank T(A,k)\le r$, with equality exactly when restriction to $B$ is injective on $\Ran P_\Gamma(A,k)$. We measure the defect by the $r$-th singular value $\sigma_r(T)$ of a compact operator $T$, the $r$-th largest eigenvalue of $(T^*T)^{1/2}$ counted with multiplicity. Then $\rank T<r$ if and only if $\sigma_r(T)=0$, and $\abs{\sigma_r(T)-\sigma_r(T')}\le\norm{T-T'}$ by the min--max characterization of singular values. Since $B$ is small, $\norm{T(A,k)-T(A',k')}\le\norm{P_\Gamma(A,k)-P_\Gamma(A',k')}_{H\to H}$.

\begin{lemma}\label{lem:rank-analytic}
Let $W\subset\C^m$ and $\Omega\subset\C^d$ be open, let $w\mapsto A(w)\in\XC$ be holomorphic, and suppose that the real parts $A(w)'$ are bounded below by a common positive multiple of $I$ and that, for $(w,k)\in W\times\Omega$, the contour $\Gamma$ avoids $\spec L_{A(w)}(k)$ and $P_\Gamma(A(w),k)$ has rank $r$. Then $\{(w,k)\in W\times\Omega:\rank T(A(w),k)<r\}$ is a complex analytic subset of $W\times\Omega$.
\end{lemma}

\begin{proof}
By \cref{lem:resolvent}, $P(w,k)=P_\Gamma(A(w),k)$ is holomorphic on $W\times\Omega$ with values in $B(H,H^1)$. Near a point $(w_0,k_0)$ choose $f_1,\dots,f_r\in H$ such that the vectors $P(w_0,k_0)f_j$ form a basis of $\Ran P(w_0,k_0)$; their linear independence persists nearby, so the holomorphic vectors $v_j(w,k)=P(w,k)f_j$ form a basis of $\Ran P(w,k)$ on a neighbourhood. Let $(g_i)$ be an orthonormal basis of $L^2(B)$. The rank of $T$ is less than $r$ exactly when the restrictions $v_j|_B$, $1\le j\le r$, are linearly dependent, that is, when all the $r\times r$ minors of the matrix $\big(\ip{v_j|_B}{g_i}\big)_{i,j}$ vanish. Each minor is holomorphic in $(w,k)$, because $\ip{\cdot}{g_i}$ is linear in its first argument. The common zero set of any family of holomorphic functions is a complex analytic set \cite{Chi89}.
\end{proof}

We also need the persistence of spectral clusters, not only of simple eigenvalues, along the segment from $A_0$ to $A_0^U$.

\begin{lemma}\label{lem:cluster-persist}
Let $A_0\in\E$, let $\Omega\subset\C^d$ be a bounded open set and $\Gamma$ a contour such that, for every $k\in\overline\Omega$, $\Gamma$ avoids $\spec L_{A_0}(k)$ and $P_\Gamma(A_0,k)$ has rank $r$. Let $\alpha,\beta>0$ with $\alpha_{A_0}\ge\alpha$ and $\norm{A_0}\le\beta$, and let $\eps>0$. There is $\delta>0$ such that, for $U$, $G$, $B'$ and $A=A_0+G+B'$ as in \cref{cor:persist}, the contour $\Gamma$ avoids $\spec L_A(k)$, $P_\Gamma(A,k)$ has rank $r$, and $\norm{P_\Gamma(A,k)-P_\Gamma(A_0,k)}_{H\to H^1}<\eps$ for all $k\in\overline\Omega$.
\end{lemma}

\begin{proof}
The first part of the proof of \cref{cor:persist} shows that $\Gamma$ avoids $\spec L_A(k)$ and that $P_\Gamma(A,k)$ is uniformly close to $P_\Gamma(A_0,k)$ in $B(H,H^1)$; it does not use that the rank is one. Choosing $\delta$ so that this distance is less than $\min\{\eps,1\}$, the ranks agree, because two projections at distance less than one in $B(H)$ have the same rank \cite[\S I.4.6]{Kat95}.
\end{proof}

The operator $T=R_BP_\Gamma$ itself is never injective, since it annihilates the infinite-dimensional space $\ker P_\Gamma$. Together, the last two lemmas show that the failure of injectivity of restriction to $B$ on $\Ran P_\Gamma(A,k)$, equivalently $\rank T(A,k)<r$, is an analytic defect in the sense of \cref{def:defect}.

\begin{lemma}\label{lem:defect-ucp}
Let $\Gamma$ be a contour, $r\ge1$, and $B$ a nonempty small open set. Let $\mathcal D$ be the set of $(A,k)\in\mathfrak V$ such that $\Gamma$ avoids $\spec L_A(k)$ and $P_\Gamma(A,k)$ has rank $r$, and let $\varrho(A,k)=\sigma_r(T(A,k))$. Then $(\mathcal D,\varrho^{-1}(0),\varrho)$ is an analytic defect.
\end{lemma}

\begin{proof}
The set $\mathcal D$ is open by \cref{lem:resolvent}, and $\varrho$ is continuous because $P_\Gamma$ is continuous and $\abs{\sigma_r(T)-\sigma_r(T')}\le\norm{T-T'}$. Property \ref{it:D1} is \cref{lem:rank-analytic}, whose proof applies verbatim to $(A(w),\kappa(w))$ in place of $(A(w),k)$. Property \ref{it:D2} follows from \cref{lem:cluster-persist}, applied with a bounded open set $\Omega\supset Q$ on whose closure the hypotheses hold for $A_0$, and the bound $\norm{T(A,k)-T(A_0,k)}\le\norm{P_\Gamma(A,k)-P_\Gamma(A_0,k)}_{H\to H^1}$.
\end{proof}

\subsection{Density}

\begin{proposition}\label{prop:ucp-dense}
Let $B$ be a nonempty small open set, $K\subset\C^d$ compact, $\Gamma$ a contour and $r\ge1$. Let $\cS$ be the set of $A\in\E$ such that, for every $k\in K$, $\Gamma$ avoids $\spec L_A(k)$ and $P_\Gamma(A,k)$ has rank $r$, and let $\cN=\{A\in\cS:\sigma_r(T(A,k))>0\text{ for all }k\in K\}$. Then $\cS$ is open in $\E$, and $\cN$ is open and dense in $\cS$.
\end{proposition}

\begin{proof}
Openness of $\cS$ follows from \cref{lem:resolvent} and the compactness of $K\times\Gamma$. The operators $T(A,k)$ depend continuously on $(A,k)$ in operator norm, so $\sigma_r(T(A,k))$ is continuous, and its minimum over the compact set $K$ is a continuous function of $A$; hence $\cN$ is open.

Suppose that $\cN$ is not dense in $\cS$. Then there is a nonempty open set $\cO\subset\cS$ such that, for every $A\in\cO$, there is $k_0\in K$ with $\sigma_r(T(A,k_0))=0$, and $(A,k_0)$ lies in the set $\mathcal D$ of \cref{lem:defect-ucp}. \Cref{prop:transfer}, applied to this single analytic defect with $N=\C^d$, provides $A_0\in\cO$, a polydisk $D$, a compact set $Q$ and $\delta>0$. Let $U$ be given by \cref{lem:Ueps} with $\abs{U\cap Y}<\delta$, and put $A_\eps=A_0^U$. By \cref{prop:transfer} with $m=0$ and $t=1$, there is $k\in D$ such that $(A_\eps,k)\in\mathcal D$ and $T(A_\eps,k)$ has rank less than $r$.

This contradicts \cref{lem:vector-ucp}: the space $V=\Ran P_\Gamma(A_\eps,k)$ is an $r$-dimensional subspace of $H^1$ invariant under $L_{A_\eps}(k)$, and $A_\eps=I$ on $U$, so restriction to $B$ is injective on $V$, and $T(A_\eps,k)$ has rank $r$.
\end{proof}

\subsection{Proofs of Theorems B and C}

\begin{proof}[Proof of Theorem~B]
Consider the countable family of tuples $(B,K,\Gamma,r)$ in which $B$ is a small ball with rational centre and radius, $K$ is a closed polydisk in $\C^d$ with centre in $(\Q+i\Q)^d$ and rational radius, $\Gamma$ is a rational contour, and $r\ge1$. By \cref{prop:ucp-dense} and \cref{lem:baire}, the set of $A\in\E$ that belong to $\cN$ whenever they belong to $\cS$, for every tuple, contains a dense $G_\delta$ subset $\cG_5$ of $\E$.

Let $A\in\cG_5$, $k_0\in\C^d$, and let $u$ be a linear combination of generalized eigenfunctions of $L_A(k_0)$ for eigenvalues $\mu_1,\dots,\mu_q$. Since $\spec L_A(k_0)$ is discrete, there is a rational contour $\Gamma$, consisting of one small circle around each $\mu_j$, whose interior contains $\mu_1,\dots,\mu_q$ and no other point of $\spec L_A(k_0)$; in case \ref{it:B-grad}, where all $\mu_j\ne0$, the circles can be chosen so that $0$ lies outside $\Gamma$. Then $u\in V=\Ran P_\Gamma(A,k_0)$, and $V$ is a finite-dimensional subspace invariant under $L_A(k_0)$. By \cref{lem:resolvent}, $\Gamma$ avoids $\spec L_A(k)$ and the rank $r$ of $P_\Gamma(A,k)$ is constant for $k$ in a closed rational polydisk $K$ containing $k_0$, so $A\in\cS$ for the tuple $(B,K,\Gamma,r)$ and every small rational ball $B$. Hence $A\in\cN$, and restriction to $B$ is injective on $V$. Every nonempty open subset of $\R^d$ contains such a ball, which proves \ref{it:B-ucp}. In case \ref{it:B-grad}, $0$ is not an eigenvalue of $L_A(k_0)|_V$, and \cref{lem:invariant}\ref{it:inv-b}, whose hypothesis holds by \ref{it:B-ucp}, gives $u=0$.
\end{proof}

\begin{proof}[Proof of Theorem~C]
Since both observation norms increase with the observation set, it suffices to establish the inequalities for a small ball contained in $B$, and we may assume that $B$ is such a ball; then the translates $B+\gamma$, $\gamma\in\Z^d$, are pairwise disjoint.

\ref{it:C-fiber} We prove the gradient inequality; the first one is proved in the same way, with $D_k$ omitted, $[E_-,E_+]$ replaced by $[0,E]$, Theorem~B\ref{it:B-ucp} in place of \ref{it:B-grad}, and $\Gamma$ the circle with diameter $[-\eta,E+\eta]$. Fix $k_0\in\R^d$. Choose $\eta\in(0,E_-)$ such that $E_--\eta$ and $E_++\eta$ are not eigenvalues of $L_A(k_0)$, and let $\Gamma$ be the circle with diameter $[E_--\eta,E_++\eta]$; it need not be rational, and $0$ lies outside it. By \cref{lem:resolvent}\ref{it:res-c} and continuity, there is a neighbourhood $O$ of $k_0$ in $\R^d$ such that, for $k\in O$, $\Gamma$ avoids $\spec L_A(k)$, the orthogonal projection $P_k=P_\Gamma(A,k)$ satisfies $\norm{P_k-P_{k_0}}_{H\to H^1}\le\delta$, and $\Ran\mathbf 1_{[E_-,E_+]}(L_A(k))\subset\Ran P_k$, where $\delta>0$ is to be chosen. If $P_{k_0}=0$, then $P_k=0$ on a neighbourhood of $k_0$, because the rank is locally constant, and the inequality holds trivially there with any constant; so assume $P_{k_0}\ne0$. By Theorem~B\ref{it:B-grad}, the map $v\mapsto(D_{k_0}v)|_B$ is injective on the finite-dimensional space $\Ran P_{k_0}$, so
\[
c_0=\min\{\norm{D_{k_0}v}_{L^2(B)}:v\in\Ran P_{k_0},\ \norm v=1\}>0.
\]
For $u\in\Ran P_k$ with $\norm u=1$ we have $u=P_ku$, and
\[
D_ku=D_{k_0}P_{k_0}u+D_k(P_k-P_{k_0})u+i(k-k_0)P_{k_0}u,
\]
so $\norm{D_ku}_{L^2(B)}\ge c_0\norm{P_{k_0}u}-(1+\abs k)\delta-\abs{k-k_0}\ge c_0(1-\delta)-(1+\abs k)\delta-\abs{k-k_0}$. Shrinking $O$ and choosing $\delta$ small, this is at least $c_0/2$ on $O$. The inequality is invariant under $k\mapsto k+2\pi m$, $m\in\Z^d$, because multiplication by $e^{-2\pi im\cdot x}$ intertwines $D_k$ with $D_{k+2\pi m}$, preserves moduli, and conjugates the fiber operators. Covering $[-\pi,\pi]^d$ by finitely many neighbourhoods $O$ and taking the smallest constant proves \ref{it:C-fiber}.

\ref{it:C-space} Let $(\mathcal Uf)(k,x)=\sum_{\gamma\in\Z^d}e^{-ik\cdot(x+\gamma)}f(x+\gamma)$ be the Floquet--Bloch transform, for which $(2\pi)^{-d/2}\mathcal U$ is unitary from $L^2(\R^d)$ onto $L^2([-\pi,\pi]^d;L^2(\T))$, $\mathcal U(\nabla f)(k)=D_k\mathcal Uf(k)$ for $f\in H^1(\R^d)$, and $\mathcal U\,\mathbf 1_I(L_A)=\int^\oplus\mathbf 1_I(L_A(k))\,\dd k\ \mathcal U$ for every interval $I$ \cite[\S XIII.16]{RS78}, \cite{Kuc16}. Multiplication by the periodic function $\mathbf 1_{\cO_B}$ commutes with $\mathcal U$, and since the translates of $B$ are disjoint, $\norm{\mathbf 1_{\cO_B}\mathcal Uf(k)}_{L^2(Y)}=\norm{\mathcal Uf(k)}_{L^2(B)}$. Hence, for $f\in\Ran\mathbf 1_{[E_-,E_+]}(L_A)$, which lies in $H^1(\R^d)$, we have $\mathcal Uf(k)\in\Ran\mathbf 1_{[E_-,E_+]}(L_A(k))$ for almost every $k$, and by \ref{it:C-fiber}
\begin{align*}
\norm{\nabla f}_{L^2(\cO_B)}^2&=(2\pi)^{-d}\int_{[-\pi,\pi]^d}\norm{D_k\mathcal Uf(k)}_{L^2(B)}^2\dd k\\
&\ge c^2(2\pi)^{-d}\int_{[-\pi,\pi]^d}\norm{\mathcal Uf(k)}_{L^2(Y)}^2\dd k=c^2\norm f_{L^2(\R^d)}^2.
\end{align*}
The inequality for $f\in\Ran\mathbf 1_{[0,E]}(L_A)$ follows in the same way.
\end{proof}


\begin{thebibliography}{NTTV18}

\bibitem[AKS23]{AKS23}
S.~Armstrong, T.~Kuusi, and C.~Smart, \emph{Large-scale analyticity and unique continuation for periodic elliptic equations}, Comm. Pure Appl. Math. \textbf{76} (2023), no.~1, 73--113.

\bibitem[Alb75]{Alb75}
J.~H. Albert, \emph{Genericity of simple eigenvalues for elliptic {PDE}'s}, Proc. Amer. Math. Soc. \textbf{48} (1975), 413--418. \doi{10.1090/S0002-9939-1975-0385934-4}.

\bibitem[Ale12]{Ale12}
G.~Alessandrini, \emph{Strong unique continuation for general elliptic equations in 2{D}}, J. Math. Anal. Appl. \textbf{386} (2012), 669--676. \doi{10.1016/j.jmaa.2011.08.029}.

\bibitem[Bar98]{Bar98}
G.~Barbatis, \emph{Stability and regularity of higher order elliptic operators with measurable coefficients}, J. London Math. Soc. (2) \textbf{58} (1998), 342--352.

\bibitem[BES13]{BES13}
B.~M. Brown, M.~S.~P. Eastham, and K.~M. Schmidt, \emph{Periodic Differential Operators}, Operator Theory: Advances and Applications, vol.~230, Birkh\"auser/Springer, Basel, 2013. \doi{10.1007/978-3-0348-0528-5}.

\bibitem[Bir04]{Bir04}
M.~Sh. Birman, \emph{On the homogenization procedure for periodic operators in a neighborhood of an edge of an internal gap}, St. Petersburg Math. J. \textbf{15} (2004), no.~4, 507--513.

\bibitem[BS04]{BS04}
M.~Sh. Birman and T.~A. Suslina, \emph{Second order periodic differential operators. {T}hreshold properties and homogenization}, St. Petersburg Math. J. \textbf{15} (2004), no.~5, 639--714.

\bibitem[CdV91]{CdV91}
Y.~Colin de Verdi\`ere, \emph{Sur les singularit\'es de van {H}ove g\'en\'eriques}, M\'em. Soc. Math. France (N.S.) \textbf{46} (1991), 99--109. \doi{10.24033/msmf.356}.

\bibitem[Chi89]{Chi89}
E.~M. Chirka, \emph{Complex Analytic Sets}, Mathematics and its Applications (Soviet Series), vol.~46, Kluwer, Dordrecht, 1989. \doi{10.1007/978-94-009-2366-9}.

\bibitem[CHK03]{CHK03}
J.-M. Combes, P.~D. Hislop, and F.~Klopp, \emph{H\"older continuity of the integrated density of states for some random operators at all energies}, Int. Math. Res. Not. \textbf{2003} (2003), no.~4, 179--209. \doi{10.1155/S1073792803202099}.

\bibitem[CHK07]{CHK07}
J.-M. Combes, P.~D. Hislop, and F.~Klopp, \emph{An optimal {W}egner estimate and its application to the global continuity of the integrated density of states for random {S}chr\"odinger operators}, Duke Math. J. \textbf{140} (2007), no.~3, 469--498. \doi{10.1215/S0012-7094-07-14032-8}.

\bibitem[CV97]{CV97}
C.~Conca and M.~Vanninathan, \emph{Homogenization of periodic structures via {B}loch decomposition}, SIAM J. Appl. Math. \textbf{57} (1997), no.~6, 1639--1659.

\bibitem[Dem]{Dem}
J.-P. Demailly, \emph{Complex Analytic and Differential Geometry}, online monograph, Institut Fourier, Grenoble, Chapter~II.

\bibitem[DG25]{DG25}
M.~Duerinckx and A.~Gloria, \emph{Large-scale dispersive estimates for acoustic operators: homogenization meets localization}, preprint (2023), arXiv:2304.14046.

\bibitem[DKS20]{DKS20}
N.~Do, P.~Kuchment, and F.~Sottile, \emph{Generic properties of dispersion relations for discrete periodic operators}, J. Math. Phys. \textbf{61} (2020), 103502. \doi{10.1063/5.0018562}.

\bibitem[DV23]{DV23}
A.~Dicke and I.~Veseli\'c, \emph{Unique continuation for the gradient of eigenfunctions and {W}egner estimates for random divergence-type operators}, J. Funct. Anal. \textbf{285} (2023), no.~7, 110040. \doi{10.1016/j.jfa.2023.110040}.

\bibitem[Eas73]{Eas73}
M.~S.~P. Eastham, \emph{The Spectral Theory of Periodic Differential Equations}, Scottish Academic Press, Edinburgh, 1973.

\bibitem[FH26]{FH26}
X.~Fu and Z.~Huang, \emph{Absence of flat bands for generic periodic tensors}, preprint (2026), arXiv:2612.10563.

\bibitem[Fil01]{Fil01}
N.~Filonov, \emph{Second-order elliptic equation of divergence form having a compactly supported solution}, J. Math. Sci. (N.Y.) \textbf{106} (2001), no.~3, 3078--3086.

\bibitem[FK18]{FK18}
N.~Filonov and I.~Kachkovskiy, \emph{On the structure of band edges of 2-dimensional periodic elliptic operators}, Acta Math. \textbf{221} (2018), 59--80. \doi{10.4310/acta.2018.v221.n1.a2}.

\bibitem[FS24]{FS24}
M.~Faust and F.~Sottile, \emph{Critical points of discrete periodic operators}, J. Spectr. Theory \textbf{14} (2024), no.~1, 1--35. \doi{10.4171/JST/503}.

\bibitem[FS25]{FS25}
M.~Faust and F.~Sottile, \emph{The spectral edges conjecture via corners}, preprint (2025), arXiv:2510.10143.

\bibitem[FS25e]{FS25e}
M.~Faust and F.~Sottile, \emph{Erratum to ``{C}ritical points of discrete periodic operators''}, J. Spectr. Theory \textbf{15} (2025), no.~2, 961. \doi{10.4171/JST/565}.

\bibitem[GR84]{GR84}
H.~Grauert and R.~Remmert, \emph{Coherent Analytic Sheaves}, Grundlehren der mathematischen Wissenschaften, vol.~265, Springer, Berlin, 1984. \doi{10.1007/978-3-642-69582-7}.

\bibitem[GT01]{GT01}
D.~Gilbarg and N.~S. Trudinger, \emph{Elliptic Partial Differential Equations of Second Order}, Classics in Mathematics, Springer, Berlin, 2001 (reprint of the 1998 edition).

\bibitem[HJ07]{HJ07}
L.~Hillairet and C.~Judge, \emph{Generic spectral simplicity of polygons}, preprint (2007), arXiv:math/0703616.

\bibitem[HJ11]{HJ11}
L.~Hillairet and C.~Judge, \emph{Spectral simplicity and asymptotic separation of variables}, Comm. Math. Phys. \textbf{302} (2011), 291--344. \doi{10.1007/s00220-010-1185-6}.

\bibitem[HJ24]{HJ24}
L.~Hillairet and C.~Judge, \emph{Generic simplicity of ellipses}, preprint (2024), arXiv:2403.07377.

\bibitem[JKO94]{JKO94}
V.~V. Jikov, S.~M. Kozlov, and O.~A. Oleinik, \emph{Homogenization of Differential Operators and Integral Functionals}, Springer, Berlin, 1994.

\bibitem[Kat95]{Kat95}
T.~Kato, \emph{Perturbation Theory for Linear Operators}, Classics in Mathematics, Springer, Berlin, 1995 (reprint of the 1980 edition). \doi{10.1007/978-3-642-66282-9}.

\bibitem[KR00]{KR00}
F.~Klopp and J.~Ralston, \emph{Endpoints of the spectrum of periodic operators are generically simple}, Methods Appl. Anal. \textbf{7} (2000), 459--464. \doi{10.4310/MAA.2000.v7.n3.a2}.

\bibitem[KR12]{KR12}
P.~Kuchment and A.~Raich, \emph{Green's function asymptotics near the internal edges of spectra of periodic elliptic operators. {S}pectral edge case}, Math. Nachr. \textbf{285} (2012), 1880--1894.

\bibitem[Kuc16]{Kuc16}
P.~Kuchment, \emph{An overview of periodic elliptic operators}, Bull. Amer. Math. Soc. (N.S.) \textbf{53} (2016), 343--414. \doi{10.1090/bull/1528}.

\bibitem[Kuc23]{Kuc23}
P.~Kuchment, \emph{Analytic and algebraic properties of dispersion relations ({B}loch varieties) and {F}ermi surfaces: what is known and unknown}, J. Math. Phys. \textbf{64} (2023), 113504.

\bibitem[Mil65]{Mil65}
J.~W. Milnor, \emph{Topology from the Differentiable Viewpoint}, University Press of Virginia, Charlottesville, 1965.

\bibitem[Mil74]{Mil74}
K.~Miller, \emph{Nonunique continuation for uniformly parabolic and elliptic equations in self-adjoint divergence form with {H}\"older continuous coefficients}, Arch. Rational Mech. Anal. \textbf{54} (1974), 105--117.

\bibitem[NFB26]{NFB26}
\emph{Proved no-flat-band classes}, research notes (file \texttt{NO\_FLAT\_BAND\_CLASSES.md}) in the GitHub repository \texttt{zhongganpage/lean-formalization-generic-no-flat-band-conjecture}, revision \texttt{99acb69}, 2026. \url{https://github.com/zhongganpage/lean-formalization-generic-no-flat-band-conjecture/blob/99acb699f55121f688a3d9727d39c4f1723b4a83/NO_FLAT_BAND_CLASSES.md}. Written notes; Class~185 is not formally verified.

\bibitem[NTTV18]{NTTV18}
I.~Naki\'c, M.~T\"aufer, M.~Tautenhahn, and I.~Veseli\'c, \emph{Scale-free unique continuation principle for spectral projectors, eigenvalue-lifting and {W}egner estimates for random {S}chr\"odinger operators}, Anal. PDE \textbf{11} (2018), no.~4, 1049--1081. \doi{10.2140/apde.2018.11.1049}.

\bibitem[NTTV20]{NTTV20}
I.~Naki\'c, M.~T\"aufer, M.~Tautenhahn, and I.~Veseli\'c, \emph{Unique continuation and lifting of spectral band edges of {S}chr\"odinger operators on unbounded domains}, J. Spectr. Theory \textbf{10} (2020), no.~3, 843--885. \doi{10.4171/JST/314}.

\bibitem[Pli63]{Pli63}
A.~Pli\'s, \emph{On non-uniqueness in {C}auchy problem for an elliptic second order differential equation}, Bull. Acad. Polon. Sci. S\'er. Sci. Math. Astronom. Phys. \textbf{11} (1963), 95--100.

\bibitem[PS17]{PS17}
L.~Parnovski and R.~Shterenberg, \emph{Perturbation theory for spectral gap edges of 2{D} periodic {S}chr\"odinger operators}, J. Funct. Anal. \textbf{273} (2017), 444--470. \doi{10.1016/j.jfa.2017.02.030}.

\bibitem[Rem56]{Rem56}
R.~Remmert, \emph{Projektionen analytischer {M}engen}, Math. Ann. \textbf{130} (1956), 410--441. \doi{10.1007/BF01343236}.

\bibitem[RS78]{RS78}
M.~Reed and B.~Simon, \emph{Methods of Modern Mathematical Physics. {IV}. {A}nalysis of Operators}, Academic Press, New York, 1978.

\bibitem[Sar42]{Sar42}
A.~Sard, \emph{The measure of the critical values of differentiable maps}, Bull. Amer. Math. Soc. \textbf{48} (1942), 883--890. \doi{10.1090/S0002-9904-1942-07811-6}.

\bibitem[SGT20]{SGT20}
S.~Sivaji Ganesh and V.~Tewary, \emph{Generic simplicity of spectral edges and applications to homogenization}, Asymptot. Anal. \textbf{116} (2020), 219--248. \doi{10.3233/ASY-191542}; arXiv:1807.00917.

\bibitem[SS21]{SS21}
P.~Stollmann and G.~Stolz, \emph{Lower bounds for {D}irichlet {L}aplacians and uncertainty principles}, J. Eur. Math. Soc. \textbf{23} (2021), no.~7, 2337--2360. \doi{10.4171/JEMS/1055}.

\bibitem[Tew26]{Tew26}
V.~Tewary, \emph{Generic {M}orse property of {B}loch bands and nondegenerate spectral gap edges for periodic divergence-form operators}, Hexagon preprint hexagon:2612.00925v1, 2026. \url{https://hexagonmath.org/2612.00925v1}. Contributor credit: V.~Tewary; text origin: primarily AI-generated.

\bibitem[TY26]{TY26}
Z.~Tao and M.~Yang, \emph{Band edges of periodic {S}chr\"odinger operators are generically isolated and nondegenerate}, preprint (2026), arXiv:2608.30189.

\bibitem[Uhl76]{Uhl76}
K.~Uhlenbeck, \emph{Generic properties of eigenfunctions}, Amer. J. Math. \textbf{98} (1976), no.~4, 1059--1078. \doi{10.2307/2374041}.

\end{thebibliography}
\end{document}